\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Energy-Minimizing Griffith Cracks Are Regular Almost Everywhere in Every Dimension, Solving Labourie and Lemenant's (2023) Open Problem},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\HH}{\mathcal{H}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\spt}{\operatorname{spt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\skewm}{\mathrm{skew}}
\newcommand{\bil}{\mathrm{bil}}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\fint}{\mathop{\int\mkern-19.5mu\text{--}}\nolimits}

\title[Griffith cracks are regular almost everywhere]{Energy-Minimizing Griffith Cracks Are Regular Almost Everywhere in Every Dimension, Solving Labourie and Lemenant's (2023) Open Problem}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25738413}{December 29, 2026, 04:55 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/GGDCJ.JMFXV}{mathpreprints.org/GGDCJ.JMFXV}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
In the variational theory of brittle fracture, a crack $K$ and the displacement $u$ of a linearly elastic body minimize the Griffith energy, which is the elastic energy of $u$ outside $K$ plus the surface area $\mathcal{H}^{N-1}(K)$ of the crack. We prove that in every dimension $N\ge 2$, and for every constant symmetric positive-definite elasticity tensor, the crack of a local minimizer is a $C^{1,1/2}$ hypersurface outside a relatively closed set of $\mathcal{H}^{N-1}$-measure zero. Labourie and Lemenant (2023) proved regularity in every dimension at places where the crack is flat and separates the two sides of a ball, and they named it a difficult open problem to show that this separation holds almost everywhere. We remove the separation assumption. In the plane this was done by Friedrich, Labourie and Stinson with a piecewise Korn inequality that is known, to our knowledge, only for $N=2$. Our main result is an $\varepsilon$-regularity theorem for local almost-minimizers with gauge $h(t)=h(1)t^\alpha$, $0<\alpha<1$: if, in a ball centered on the crack, the crack is flat enough, the normalized jump of the displacement across it is large enough and the gauge is small enough, then in a smaller concentric ball the crack is a $C^{1,\alpha/2}$ graph, and a $C^{1,1/2}$ hypersurface if $h\equiv 0$. The new step is a quantitative separation theorem in every dimension, which uses no piecewise Korn inequality and does not assume that the crack is rectifiable: if a flat crack in a ball has nearly minimal area, the elastic energy is small, and the displacement has a definite and nearly constant jump across the crack, then a smaller concentric ball is separated by a Lipschitz graph that lies in the crack up to a set of small area. The proof integrates the symmetric gradient along lines in an open cone of directions, and combines the Besicovitch--Federer projection theorem with the Hardy--Littlewood maximal inequality.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/GGDCJ.JMFXV}{mathpreprints.org/GGDCJ.JMFXV} and \href{https://github.com/david44hello/paper_griffith_crack_regularity/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-29, 04:55 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25738413}{doi:10.5281/zenodo.25738413} (latest \href{https://doi.org/10.5281/zenodo.25738412}{25738412}) \textperiodcentered{} \href{https://github.com/david44hello/paper_griffith_crack_regularity/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_griffith_crack_regularity/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

How smooth is the crack in a brittle body? In the variational theory of Francfort and Marigo~\cite{FM98} the crack and the displacement together minimize the Griffith energy, the elastic energy of the body plus the surface area of the crack. We prove that in every space dimension $N\ge2$ the crack of a local minimizer is a $C^{1,1/2}$ hypersurface, except for a relatively closed set of zero area (Corollary~\ref{cor:partial-reg}). Labourie and Lemenant~\cite{LL23} had proved regularity in every dimension at places where the crack is flat and also separates the two sides of a ball, and had left open whether this separation holds almost everywhere. For $N=2$ the separation assumption was removed by Friedrich, Labourie, and Stinson~\cite{FLS25reg}. Here it is removed in every dimension.

In this theory a linearly elastic body occupies an open domain $\Omega \subset \R^N$ ($N \ge 2$), and its crack set $K \subset \Omega$ and its elastic displacement $u \in W^{1,2}_{\mathrm{loc}}(\Omega \setminus K; \R^N)$ minimize the Griffith energy
\begin{equation}\label{eq:griffith-energy}
\mathcal{G}(u, K; U) := \int_{U \setminus K} \C e(u) : e(u)\,dx + \HH^{N-1}(K \cap U),
\end{equation}
for open sets $U\subset\Omega$. Here $\HH^{N-1}$ is the $(N-1)$-dimensional Hausdorff measure, that is, the surface area, $e(u) := \frac{1}{2}(\nabla u + \nabla u^T)$ is the linearized strain tensor and $\C$ is a constant symmetric positive-definite fourth-order elasticity tensor. The function space $GSBD(\Omega)$ and its slicing, trace, and jump-rectifiability theory were introduced by Dal Maso~\cite{DM13}, while unconstrained $GSBD^2$ compactness and weak existence for Griffith minimization were established by Chambolle and Crismale~\cite{CC21}; existence of strong minimizers $(u, K)$ with relatively closed crack set $K = \overline{J_u} \cap \Omega$ and $\HH^{N-1}(K \setminus J_u) = 0$, where $J_u$ is the jump set of $u$, together with local two-sided Ahlfors $(N-1)$-regularity of $K$, was proved by Conti--Focardi--Iurlano~\cite{CFI19} (with an approximation result from~\cite{CFI16}) in dimension $N = 2$ and by Chambolle--Conti--Iurlano~\cite{CCI19}, Chambolle--Crismale~\cite{CC19}, and Friedrich--Labourie--Stinson~\cite{FLS25} in arbitrary dimension $N \ge 2$.

Unlike the scalar Mumford--Shah functional, where classical partial regularity in all dimensions was proved by Ambrosio--Fusco--Pallara~\cite{AFP97} (see also Lemenant~\cite{Lem09,Lem11}, and David~\cite{Dav09,Dav10} for related methods for almost-minimal sets), the vectorial Griffith energy controls only the symmetric gradient $e(u)$, preventing truncation, coarea slicing on scalar level sets, and standard tilt-excess competitors. In dimension $N = 2$, $C^{1,\gamma}$ partial regularity was first obtained under a connectedness assumption on $K$ by Babadjian--Iurlano--Lemenant~\cite{BI23}. In arbitrary dimension $N \ge 2$, Labourie and Lemenant~\cite{LL23} proved $C^{1,\gamma}$ $\eps$-regularity under an \emph{a priori} topological separating condition: if $K$ is sufficiently flat in $B(x_0, r_0)$ \emph{and} topologically separates the two polar caps of $B(x_0, r_0)$, then $K$ is a $C^{1,\gamma}$ hypersurface in a smaller ball. They point out that their result therefore does not give regularity $\HH^{N-1}$-almost everywhere, and that proving the separating condition almost everywhere is ``a difficult open problem because of the lack of co-area formula for the symmetrized gradient''~\cite[Section~1]{LL23}.

In dimension $N = 2$, this obstruction was overcome by Friedrich, Labourie, and Stinson~\cite{FLS25reg}. They introduced the normalized hole area $\eta_K(x_0, r_0)$, that is, $r_0^{1-N}$ times the smallest area that must be added to $K$ so that it separates the ball, and a normalized jump $J_u(x_0, r_0)$ of the displacement across the crack. They showed that flat balls with large jump have small hole area, and they obtained partial regularity in $\R^2$ without a topological assumption, with the exponents $\alpha/2$ for almost-minimizers and $1/2$ for minimizers. Their proof uses planar curves and Friedrich's piecewise Korn inequality~\cite{Fri18}. To our knowledge, this inequality is not known in dimensions $N\ge3$ (see also~\cite[Section~1]{Lab26}).

In this paper, we prove $\eps$-regularity of Griffith local almost-minimizers and $\HH^{N-1}$-almost everywhere partial regularity of strong Griffith minimizers without a separating condition in \emph{all dimensions $N \ge 2$}. For $N=2$ these are the results of~\cite{FLS25reg}, here with a proof that does not use the piecewise Korn inequality; for $N\ge 3$ they are new.

\subsection{Main results}

Let $\Omega \subset \R^N$ ($N \ge 2$) be open, and let $\C : \R^{N \times N} \to \R^{N \times N}_{\sym}$ be a constant linear map satisfying minor symmetry $\C(\xi - \xi^T) = 0$, major symmetry $\C \xi : \eta = \xi : \C \eta$ for all $\xi, \eta \in \R^{N \times N}$, and coercivity
\begin{equation}\label{eq:ellipticity}
c_0 |\xi_{\sym}|^2 \le \C \xi : \xi \le C_0 |\xi_{\sym}|^2 \qquad \forall \xi \in \R^{N \times N},
\end{equation}
for constants $0 < c_0 \le C_0 < \infty$, where $\xi_{\sym} := \frac{1}{2}(\xi + \xi^T)$.

We now explain the notions in Theorem~\ref{thm:main}; Section~\ref{sec:prelim} gives them again with all details. An \emph{admissible pair} $(u,K)$ in $\Omega$ consists of a relatively closed set $K\subset\Omega$ and a displacement $u\in W^{1,2}_{\mathrm{loc}}(\Omega\setminus K;\R^N)$. It is \emph{coral} if $\HH^{N-1}(K\cap B(x,r))>0$ for all $x\in K$ and $r>0$. A \emph{gauge} is a non-decreasing function $h:(0,\infty)\to[0,\infty]$ with $h(t)\to0$ as $t\to0^+$. A coral admissible pair with locally finite energy is a \emph{Griffith local almost-minimizer with gauge $h$} if, for every ball $B(x,r)\Subset\Omega$, replacing $(u,K)$ by another admissible pair that agrees with it outside $B(x,r)$ lowers the energy in $B(x,r)$ by at most $h(r)r^{N-1}$ (see~\eqref{eq:almost-min}). It is a \emph{local Griffith minimizer} if $h\equiv0$.

Let $x_0\in K$ and $B(x_0,r_0)\subset\Omega$. The \emph{flatness} of $K$ in this ball is
\[
\beta_K(x_0,r_0):=r_0^{-1}\inf_P\ \sup_{y\in K\cap B(x_0,r_0)}\dist(y,P),
\]
where $P$ runs over all hyperplanes through $x_0$. If $\beta_K(x_0,r_0)\le 1/2$, fix a hyperplane $P$ that attains the infimum, and let $a^+$ and $a^-$ be the mean infinitesimal rigid motions of $u$ in the two parts of $B(x_0,r_0)$ that lie on either side of $P$ at distance more than $\beta_K(x_0,r_0)r_0$ from it; that is, $a^\pm(y)=A^\pm y+b^\pm$, where $A^\pm$ is the mean of the skew part of $\nabla u$ and $b^\pm$ is the mean of $u(x)-A^\pm x$. These means exist if the energy in the ball is finite, in particular if $h(r_0)$ is small, and if several hyperplanes attain the infimum, any of them may be chosen (Section~\ref{sec:prelim}). The \emph{normalized jump} of $u$ in this ball is
\[
J_u(x_0,r_0):=r_0^{-1/2}\inf_{y\in K\cap B(x_0,r_0)}|a^+(y)-a^-(y)|.
\]
Thus $J_u(x_0,r_0)^{-1}$ is small when the displacements on the two sides of the crack differ by much more than $r_0^{1/2}$ along the whole crack in the ball. The number $J_u(x_0,r_0)$ is not to be confused with the jump set of $u$, which is also denoted by $J_u$.

\begin{theorem}[$\eps$-regularity in all dimensions without a separating condition]\label{thm:main}
Let $N \ge 2$, $\alpha \in (0, 1)$, and let $\C$ satisfy~\eqref{eq:ellipticity}. There exist constants $\eps_0 = \eps_0(N, \C, \alpha) \in (0, 1/2]$ and $c = c(N, \C, \alpha) \in (0, 1)$ such that the following holds. Let $(u, K)$ be a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h(t) = h(1)t^\alpha$, and let $x_0 \in K$, $r_0 > 0$ satisfy $B(x_0, r_0) \subset \Omega$ and
\begin{equation}\label{eq:main-hyp}
\beta_K(x_0, r_0) + J_u(x_0, r_0)^{-1} + h(r_0) \le \eps_0.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $K \cap B(x_0, c r_0)$ is an embedded $C^{1,\alpha/2}$ hypersurface (in fact, a $C^{1,\alpha/2}$ graph over a hyperplane through $x_0$).
\item If $(u, K)$ is a local Griffith minimizer ($h \equiv 0$), then $K \cap B(x_0, c r_0)$ is an embedded $C^{1,1/2}$ hypersurface.
\end{enumerate}
\end{theorem}

In the following corollary, $GSBD^2(\Omega)$ is the space of generalized special functions of bounded deformation of Dal Maso~\cite{DM13} with $e(u)\in L^2(\Omega)$ and $\HH^{N-1}(J_u)<\infty$, where $e(u)$ is now the approximate symmetric gradient and $J_u$ is the jump set of $u$, and the Griffith energy of such a function $u$ is~\eqref{eq:griffith-energy} with $J_u$ in place of $K$. We call $u$ a \emph{local minimizer} if, for every ball $B\Subset\Omega$ and every $v\in GSBD^2(\Omega)$ that equals $u$ almost everywhere outside a compact subset of $B$, the energy of $u$ in $B$ is at most the energy of $v$ in $B$. By~\cite{CCI19,CC19,FLS25}, the set $K:=\overline{J_u}\cap\Omega$ then satisfies $\HH^{N-1}(K\setminus J_u)=0$, and the pair $(u,K)$, the \emph{strong representative} of $u$, is a coral local Griffith minimizer in the sense above.

\begin{corollary}[Partial regularity of Griffith minimizers in $\R^N$]\label{cor:partial-reg}
Let $N \ge 2$, let $\C$ satisfy~\eqref{eq:ellipticity}, and let $u \in GSBD^2(\Omega)$ be a local minimizer of the Griffith energy~\eqref{eq:griffith-energy} in an open set $\Omega \subset \R^N$. Let $(u, K)$ be its strong representative with $K = \overline{J_u} \cap \Omega$ and $\HH^{N-1}(K \setminus J_u) = 0$ (\cite{CCI19,CC19,FLS25}). Then there exists a relatively closed singular set $K_{\mathrm{sing}} \subset K$ with $\HH^{N-1}(K_{\mathrm{sing}}) = 0$ such that $K \setminus K_{\mathrm{sing}}$ is locally a $C^{1,1/2}$ embedded hypersurface.
\end{corollary}

Near each point of $K\setminus K_{\mathrm{sing}}$ the crack is a $C^{1,1/2}$ hypersurface, so it separates every sufficiently small ball centered at this point. Hence the separating condition of~\cite{LL23} holds $\HH^{N-1}$-almost everywhere on the crack of a Griffith minimizer.

\subsection{Overview of the proof}

Our approach follows the strategy of~\cite{LL23,FLS25reg}. From~\cite{FLS25reg} we take the normalized jump $J_u(x_0,r_0)$, the normalized hole area $\eta_K(x_0,r_0)$, and the plan to show that six quantities stay small together at all scales once they are small at one scale (Lemma~\ref{lem:joint-small}). These are the flatness $\beta_K$, the normalized elastic energy $\omega_u(x_0,r_0)=r_0^{1-N}\int_{B(x_0,r_0)\setminus K}|e(u)|^2\,dx$, the inverse $J_u(x_0,r_0)^{-1}$ of the normalized jump, the hole area $\eta_K$, the gauge $h$, and the bad mass $m_K$, which is the normalized area of the crack near the points where flatness or separation fails at some smaller scale (Section~\ref{sec:stopping}). From~\cite{LL23} we take the extension lemma, the stopping-time argument, and the compactness lemma for quasiminimizers. Two things are needed to pass from $N=2$ to all dimensions: a substitute for the piecewise Korn inequality, which is the main new part, and new arguments at several places where the geometry for $N\ge3$ differs from that of the plane. The three parts of the proof are as follows.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Quantitative local separation without a piecewise Korn inequality (Sections~\ref{sec:local-sep} and~\ref{sec:hole-filling}).}
Proposition~\ref{prop:hole-filling} says that the hole area $\eta_K$ is small if the crack is flat, the jump is large and the gauge is small. We argue by contradiction and pass to a limit with the compactness theorem of Chambolle and Crismale~\cite{CC21}. The limit interface is the boundary, inside the ball, of the region where the normalized displacements converge to the limit of the rigid motions on the upper side. Near almost every point of this interface the cracks are flat and have almost the area of a flat disk. We show this by comparison, with a reflection of Nitsche's type (Lemma~\ref{lem:nitsche}, cf.~\cite{Nit81}) that needs only the symmetric gradient. After a normalization in each small ball, the jump is in the limit a nonzero infinitesimal rigid motion. It may vanish at some points, but it is bounded from below away from a neighborhood of one explicit hyperplane of $\R^{N-1}$, and there we apply Theorem~\ref{thm:local-sep}. This theorem holds in all dimensions $N\ge2$. It uses neither a piecewise Korn inequality nor rectifiability of $K$. In the proof of Proposition~\ref{prop:hole-filling}, the standard Korn--Poincar\'e inequality is used only in parts of the ball that contain no crack.

The proof of Theorem~\ref{thm:local-sep} integrates the symmetric gradient along lines with directions $(w,1)$, where $w$ runs through a small ball $W\subset\R^{N-1}$ such that the jump has a definite component along both $(w,1)$ and $(-w,1)$. A line that misses $K$ carries a definite amount of energy, so all but a small set of lines meet $K$ (cf.~\cite[Lemma~4.4]{LL25}). By the Besicovitch--Federer projection theorem~\cite{Mat95}, the purely unrectifiable part of $K$ has null projection for almost every $w$. The identity
\[
\tfrac12\big(|\nu\cdot(w,1)|+|\nu\cdot(-w,1)|\big)=\max\big(|\nu_N|,|\nu'\cdot w|\big)\le1
\]
for unit normals $\nu=(\nu',\nu_N)$ and $|w|\le 1/4$ (Lemma~\ref{lem:antipodal}) compares the area of $K$ with its projections in the two directions. Since the area of $K$ is nearly minimal, it follows, whatever the direction of the jump is, that up to a set of small area the tangent planes of $K$ make an angle of at most $60^\circ$ with the horizontal plane, that the unrectifiable part of $K$ is small, and that most lines meet $K$ only once. The Hardy--Littlewood maximal inequality on $\R^{N-1}$ then gives a subset $S$ of $K$ whose projection covers the disk up to a small set. If two points of $S$ lay too steeply above one another, there would be a point $q$ between them with one line free of cracks to the lower side and one to the upper side, while most other lines through $q$ meet $K$ at most once. By a lemma on affine functions (Lemma~\ref{lem:affine-ac}), for some $w\in W$ the component of the displacement at $q$ along $(w,1)$ would then be close to its values on both sides of the crack at once. This contradicts the choice of $W$. So $S$ lies on a Lipschitz graph. We extend this graph to the whole disk; the extension separates a smaller ball, and only a small part of it lies outside $K$.

\item \emph{Minimal separating extensions (Section~\ref{sec:ext}).}
In the plane, a smallest separating set that contains $K$ can be studied with curves. Here we obtain it from sets that minimize the perimeter in $B(x_0,r_0)\setminus K$ among all sets that contain the part of the ball above the slab around an optimal hyperplane and do not meet the part below it. We prove that minimizers exist, that they correspond exactly to the smallest closed separating sets, and that they satisfy a lower density bound (Theorem~\ref{thm:min-sep}). If $K$ is the crack of an almost-minimizer and the gauge is small, this bound and a comparison argument show that minimal separating extensions are Ahlfors regular, that is, their area in a ball of radius $r$ centered on them is comparable to $r^{N-1}$ (Lemma~\ref{lem:ext-ahlfors}).

\item \emph{Higher dimensions, and the regularity of the crack (Sections~\ref{sec:scaling}--\ref{sec:main}).}
The following five steps replace or adapt arguments from the plane.
(a) To compare $\eta_K$ at different scales we use an explicit flattening lemma for sets of finite perimeter (Lemma~\ref{lem:radial-flat}) and distinguish two cases for the angle between optimal hyperplanes (Lemma~\ref{lem:eta-scale}).
(b) Between comparable scales, the mean rigid motions $a^\pm$ change by at most a constant times $r_0^{1/2}\omega_u^{1/2}$. Over many scales these bounds need not have a bounded sum, because $\omega_u(x_0,r)$ may be as large as $(r/r_0)^{1-N}\omega_u(x_0,r_0)$. We therefore use the smaller power $\omega_u^{1/(4(N-1))}$, for which the sum is bounded (Lemma~\ref{lem:jump-stab}).
(c) For most radii $\rho$, we bound the total size of the bad balls that meet the sphere $\partial B(x_0,\rho)$, that is, the sum of the $(N-1)$-th powers of their radii, by a constant times $(\beta_Km_K+\eta_K)r_0^{N-1}$ (Lemma~\ref{lem:good-radii}). As in~\cite{FLS25reg}, we treat the balls where flatness fails and the balls where separation fails separately; this avoids an additional term of order $\eta_K^{1/(N-1)}m_K$.
(d) Competitors for $K$ and for its separating extension $E$ are compared by gluing along a sphere that meets $E$ in a set of zero area (Lemma~\ref{lem:comp-transfer}).
(e) In the plane, the flatness is bounded by the square root of the minimality defect, that is, of the area that a deformation of the crack can save. This fails for $N\ge3$, where minimal surfaces such as the catenoid are not flat. We use Proposition~\ref{prop:defect} together with the compactness lemma~\cite[Lemma~4.1]{LL23} instead.

We apply this around every point of $K$ near $x_0$. Once the six quantities are small at all scales around all these points, we have $m_K=\eta_K=0$ and power decay of $\omega_u$ there. We then prove, by smooth approximation and the extension lemma~\cite[Lemma~3.1]{LL23}, that the region on one side of $K$ is an almost-minimizer of the perimeter with gauge $\Lambda r^\alpha$. Quantitative decay of the tilt excess and height bounds~\cite{GNR22} (cf.\ Tamanini~\cite{Tam82}) give $C^{1,\alpha/2}$ graph regularity in all dimensions. For $h\equiv0$, elliptic regularity up to the boundary on straightened half-balls improves $\alpha$ to $1$, and a comparison of Campanato's type with constant coefficients gives $C^{1,1/2}$ regularity in the same ball.
\end{enumerate}

One step in the proof of Theorem~\ref{thm:local-sep} has a close precedent. Labourie and Lemenant~\cite[Lemma~4.4]{LL25} bound the size of the holes that a flat crack leaves in a projection, by integrating the symmetric gradient along segments that pass through the holes. Labourie~\cite{Lab26} shows with this method, in every dimension, that in flat balls with small energy the projections of the crack onto all nearby hyperplanes miss only a small area, and deduces that cracks are locally contained in uniformly rectifiable sets with big pieces of Lipschitz graphs. The estimate~\eqref{eq:shadow-gap} below is of the same kind. Neither paper shows that the crack is a $C^1$ hypersurface near almost all of its points. What Theorem~\ref{thm:local-sep} adds is the step from projections to separation: a single Lipschitz graph, which lies in the crack up to a set of small area, separates the ball. For $N=2$, Friedrich, Labourie, and Stinson~\cite{FLS26} prove in addition that the singular set has Hausdorff dimension less than one; for $N\ge3$ we prove only that its area is zero.

\section{Preliminaries and Notation}\label{sec:prelim}

Throughout the paper, $N \ge 2$ is a fixed integer and $\Omega \subset \R^N$ is an open set. We write $\omega_d := \LL^d(B^d(0,1))$ for the volume of the unit ball in $\R^d$ (with $\omega_0 := 1$) and $\sigma_N := \HH^{N-1}(\partial B^N(0,1)) = N \omega_N$. For $x \in \R^N$ and $r > 0$, $B(x,r)$ is the open Euclidean ball, $B_r := B(0,r)$, and $D_r := B^{N-1}(0,r) \subset \R^{N-1}$. When writing coordinates $x = (y, z) \in \R^{N-1} \times \R$, we denote the $N$-th standard basis vector by $e_N$. For a set $E$ of finite perimeter in an open set $U$, $P(E;U)$ is its perimeter in $U$, and $\partial^*E$ is its reduced boundary.

\begin{definition}[Admissible pairs and Griffith almost-minimizers]
An \emph{admissible pair} in $\Omega$ is a pair $(u, K)$ where $K \subset \Omega$ is relatively closed and $u \in W^{1,2}_{\mathrm{loc}}(\Omega \setminus K; \R^N)$. It is \emph{coral} if $\HH^{N-1}(K \cap B(x,r)) > 0$ for all $x \in K$ and $r > 0$. For an open set $U \subset \R^N$, we set
\[
LD(U) := \left\{ u \in W^{1,2}_{\mathrm{loc}}(U; \R^N) : \int_U |e(u)|^2\,dx < \infty \right\}.
\]
A \emph{gauge} is a non-decreasing function $h : (0,\infty) \to [0,\infty]$ with $\lim_{t \to 0^+} h(t) = 0$. A coral admissible pair $(u, K)$ is a \emph{Griffith local almost-minimizer with gauge $h$ and elasticity tensor $\C$} in $\Omega$ if it has locally finite energy, i.e., $\int_{U \setminus K} |e(u)|^2\,dx + \HH^{N-1}(K \cap U) < \infty$ for every open $U \Subset \Omega$, and for every ball $B(x,r) \Subset \Omega$ and every admissible pair $(v, L)$ satisfying $L \setminus B(x,r) = K \setminus B(x,r)$ and $v = u$ a.e.\ in $\Omega \setminus (K \cup B(x,r))$, we have
\begin{equation}\label{eq:almost-min}
\begin{aligned}
\int_{B(x,r)\setminus K} \C e(u) : e(u)\,dx + \HH^{N-1}(K \cap B(x,r))
&\le \int_{B(x,r)\setminus L} \C e(v) : e(v)\,dx \\
&\quad + \HH^{N-1}(L \cap B(x,r)) + h(r) r^{N-1}.
\end{aligned}
\end{equation}
\end{definition}

By~\cite{CCI19,CC19} and~\cite[(2.6) and Theorem~2.3(2)]{FLS25} (see also~\cite[Remark~2.2]{LL23}), there exist constants $C_{\mathrm{Ahlf}} \ge 1$, $\bar{C}_{\mathrm{Ahlf}} \ge 1$, and $\eps_{\mathrm{Ahlf}} \in (0,1)$, depending only on $N$ and the ellipticity constants $c_0, C_0$ of $\C$, such that for every Griffith local almost-minimizer $(u, K)$ in $\Omega$ and every ball $B(x,r) \subset \Omega$ with $h(r) \le \eps_{\mathrm{Ahlf}}$,
\begin{equation}\label{eq:energy-ahlf}
\int_{B(x,r)\setminus K} |e(u)|^2\,dx \le \bar{C}_{\mathrm{Ahlf}} r^{N-1}, \qquad \HH^{N-1}(K \cap B(x,r)) \le C_{\mathrm{Ahlf}} r^{N-1},
\end{equation}
and whenever $x \in K$,
\begin{equation}\label{eq:lower-ahlf}
C_{\mathrm{Ahlf}}^{-1} r^{N-1} \le \HH^{N-1}(K \cap B(x,r)) \le C_{\mathrm{Ahlf}} r^{N-1}.
\end{equation}

For $x_0 \in K$ and $B(x_0, r_0) \subset \Omega$, we define the following scale-invariant quantities:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Normalized elastic energy:}
\[
\omega_u(x_0, r_0) := r_0^{1-N} \int_{B(x_0, r_0)\setminus K} |e(u)|^2\,dx.
\]
\item \emph{Unilateral and bilateral flatness:}
\begin{align*}
\beta_K(x_0, r_0) &:= r_0^{-1} \inf_P \sup_{y \in K \cap B(x_0, r_0)} \dist(y, P), \\
\beta^{\bil}_K(x_0, r_0) &:= r_0^{-1} \inf_P \max\!\left(\sup_{y \in K \cap B(x_0, r_0)} \dist(y, P),\; \sup_{y \in P \cap B(x_0, r_0)} \dist(y, K)\right),
\end{align*}
where the infimum runs over all affine hyperplanes $P$ passing through $x_0$. By compactness, the sets of optimal hyperplanes are nonempty and compact; we write $\mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$ for the compact set of hyperplanes $P$ through $x_0$ attaining $\beta_K(x_0, r_0)$. For any hyperplane $P = x_0 + \nu^\perp$ through $x_0$ (with unit normal $\nu \in S^{N-1}$), we define the polar caps
\[
D^\pm_t(x_0, r_0; P) := \big\{x \in B(x_0, r_0) : \pm (x - x_0)\cdot \nu > t\big\} \qquad (t \ge 0).
\]
When a single optimal hyperplane $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$ with unit normal $\nu(x_0, r_0)$ is fixed, we abbreviate $D^\pm_t(x_0, r_0) := D^\pm_t(x_0, r_0; P)$.
\item \emph{Separation:} We say that a relatively closed set $E \subset B(x_0, r_0)$ \emph{separates} $B(x_0, r_0)$ (with respect to $P \in \mathcal{P}_{\mathrm{opt}}(E; x_0, r_0)$) if $\beta_E(x_0, r_0) \le 1/2$ and $D^+_{\beta_E r_0}(x_0, r_0; P)$, $D^-_{\beta_E r_0}(x_0, r_0; P)$ lie in distinct connected components of $B(x_0, r_0) \setminus E$. (For a fixed set $E$, this property is independent of the choice of optimal hyperplane $P \in \mathcal{P}_{\mathrm{opt}}(E; x_0, r_0)$; see~\cite[Remark~2.8]{LL23}.)
\item \emph{Normalized jump:} When $\beta_K(x_0, r_0) \le 1/2$ and $\int_{B(x_0, r_0) \setminus K} |e(u)|^2\,dx < \infty$ (in particular whenever $h(r_0) \le \eps_{\mathrm{Ahlf}}$ or $B(x_0, r_0) \Subset \Omega$), fixing an optimal hyperplane $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$ (all overlap estimates in Section~\ref{sec:scaling} accommodate any choice of optimal hyperplane), Korn--Poincar\'e on the Lipschitz caps $D^\pm_{\beta_K(x_0, r_0) r_0}(x_0, r_0; P)$ gives $u \in W^{1,2}(D^\pm_{\beta_K r_0}; \R^N)$, so we define the mean rigid motions $a^\pm_{x_0, r_0}(y) := A^\pm(x_0, r_0) y + b^\pm(x_0, r_0)$ by
\begin{align*}
A^\pm(x_0, r_0) &:= \fint_{D^\pm_{\beta_K r_0}} \frac{\nabla u - \nabla u^T}{2}\,dx, \\
b^\pm(x_0, r_0) &:= \fint_{D^\pm_{\beta_K r_0}} \big(u(x) - A^\pm(x_0, r_0) x\big)\,dx,
\end{align*}
and set
\[
J_u(x_0, r_0) := r_0^{-1/2} \inf_{y \in K \cap B(x_0, r_0)} \big|a^+_{x_0, r_0}(y) - a^-_{x_0, r_0}(y)\big|
\]
(following~\cite{FLS25reg}).
\item \emph{Normalized hole area:} Whenever $K \subset \Omega$ is relatively closed and coral with $x_0 \in K$, $\beta_K(x_0, r_0) \le 1/2$, and $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$, and $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$ is an optimal hyperplane, let $\mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0); P)$ denote the collection of relatively closed, coral sets $E \subset B(x_0, r_0)$ containing $K \cap B(x_0, r_0)$, lying in the slab $\{x \in B(x_0, r_0) : \dist(x, P) \le \beta_K(x_0, r_0) r_0\}$ (whence $\beta_E(x_0, r_0) = \beta_K(x_0, r_0)$ and $P \in \mathcal{P}_{\mathrm{opt}}(E; x_0, r_0)$), and separating $D^+_{\beta_K r_0}(x_0, r_0; P)$ from $D^-_{\beta_K r_0}(x_0, r_0; P)$ in $B(x_0, r_0)$. Put
\[
\mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0)) := \bigcup_{P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)} \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0); P),
\]
and define
\begin{equation}\label{eq:eta-def}
\eta_K(x_0, r_0) := r_0^{1-N} \min_{E \in \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0))} \HH^{N-1}(E \setminus K)
\end{equation}
(following~\cite{FLS25reg}). Existence of minimizers (called \emph{minimal separating extensions} of $K$ in $B(x_0, r_0)$) under these exact hypotheses is proved in Theorem~\ref{thm:min-sep}.
\end{enumerate}

Under the blow-up rescaling $\tilde{u}(x) := r_0^{-1/2} u(x_0 + r_0 x)$ and $\tilde{K} := r_0^{-1}(K - x_0)$ in $B_1$ (transporting the chosen optimal hyperplanes and, for $m_K$, the selected minimal separating extension $E$, with the two cap labels interchangeable), the pair $(\tilde{u}, \tilde{K})$ is a Griffith local almost-minimizer with gauge $\tilde{h}(t) = h(r_0 t)$, and all of $\omega_u$, $\beta_K$, $\beta^{\bil}_K$, $J_u$, $\eta_K$ (and the bad mass $m_K$ introduced in Section~\ref{sec:stopping}) are invariant.

We also record the elementary radial-cone $BV$ flattening lemma used both in the hole-filling proof (Section~\ref{sec:hole-filling}) and in scaling $\eta_K$ (Section~\ref{sec:scaling}).

\begin{lemma}[Explicit radial-cone $BV$ flattening]\label{lem:radial-flat}
Let $\beta \in [0, 1/8]$, let $K \subset B_1 \cap \{|x_N| \le \beta\}$ be relatively closed, and let $Q \subset B_1$ be a set of finite perimeter in $B_1$. Suppose there exist $s \in [1/2, 3/4]$ and $c \in (0, 1/4]$ with $s + c \le 1$ such that $B(p_+, c) \subset Q \cap D^+_\beta$ and $B(p_-, c) \subset (B_1 \setminus Q) \cap D^-_\beta$, where $p_\pm := \pm s e_N$. Define
\[
\widetilde{Q} := (Q \cup D^+_\beta) \setminus D^-_\beta.
\]
Then $D^+_\beta \subset \widetilde{Q} \subset B_1 \setminus D^-_\beta$ and
\begin{equation}\label{eq:radial-flat}
P(\widetilde{Q}; B_1 \setminus K) \le C_{\mathrm{cone}}(N, c, s)\, P(Q; B_1 \setminus K), \qquad C_{\mathrm{cone}}(N, c, s) := 1 + \frac{4 (4/c)^{N-1}}{s - 1/8}.
\end{equation}
\end{lemma}

\begin{proof}
The set $\widetilde{Q}$ coincides with $Q$ on $B_1 \setminus (\overline{D^+_\beta} \cup \overline{D^-_\beta})$ and has zero perimeter inside $D^+_\beta \cup D^-_\beta$. Its only new reduced boundary inside $B_1$ lies on the flat disks $F^\pm := B_1 \cap \{x_N = \pm \beta\}$.
\begin{itemize}
\item If $\beta > 0$, $F^+$ and $F^-$ are disjoint: at $\HH^{N-1}$-a.e.\ $x \in (\partial^* \widetilde{Q} \setminus \partial^* Q) \cap F^+$, the lower trace satisfies $\Tr_{F^+}^{(-)}(\chi_Q)(x) = 0$ and the upper trace must also vanish (else $x \in \partial^* Q \cap F^+$), so $\Tr_{F^+}^{(+)}(\chi_{D^+_\beta \setminus Q})(x) = 1$; symmetrically on $F^-$, $\Tr_{F^-}^{(-)}(\chi_{Q \cap D^-_\beta})(x) = 1$.
\item If $\beta = 0$, $F^+ = F^- = F := B_1 \cap \{x_N = 0\}$ coincide and $\widetilde{Q} = D^+_0$ up to an $\LL^N$-null set: at $\HH^{N-1}$-a.e.\ $x \in (\partial^* \widetilde{Q} \setminus \partial^* Q) \cap F$, the two one-sided traces of $\chi_Q$ across $F$ must agree (either both $0$, giving $\Tr_F^{(+)}(\chi_{D^+_0 \setminus Q})(x) = 1$, or both $1$, giving $\Tr_F^{(-)}(\chi_{Q \cap D^-_0})(x) = 1$).
\end{itemize}
In both cases ($\beta > 0$ and $\beta = 0$),
\[
\HH^{N-1}\big((\partial^* \widetilde{Q} \setminus \partial^* Q) \cap (F^+ \cup F^-)\big) \le \int_{F^+} \Tr_{F^+}^{(+)}(\chi_{D^+_\beta \setminus Q})\,d\HH^{N-1} + \int_{F^-} \Tr_{F^-}^{(-)}(\chi_{Q \cap D^-_\beta})\,d\HH^{N-1}.
\]

Set $u := \chi_{D^+_\beta \setminus Q} \in BV(D^+_\beta)$, which vanishes a.e.\ on $B(p_+, c) \subset D^+_\beta$. Define the affine cone map $\Phi : F^+ \times [0, t_0] \to \overline{D^+_\beta}$ by
\[
\Phi(y', t) := (1 - t)(y', \beta) + t p_+, \qquad t_0 := 1 - \frac{c}{4}.
\]
Because $D^+_\beta$ is convex, $\Phi(F^+ \times (0, t_0]) \subset D^+_\beta$. Since $|(y', \beta) - p_+| \le 2$, we have $|\partial_t \Phi| \le 2$ and $|\Phi(y', t_0) - p_+| = \frac{c}{4}|(y', \beta) - p_+| \le \frac{c}{2} < \frac{3c}{4}$, while $\det D\Phi(y', t) = (1 - t)^{N-1}(s - \beta) \ge (c/4)^{N-1}(s - \beta) > 0$ on $F^+ \times [0, t_0]$. Let $(u_j) \subset C^\infty(D^+_\beta) \cap W^{1,1}(D^+_\beta)$ approximate $u$ strictly in $BV(D^+_\beta)$ (constructed via partition-of-unity mollification as in~\cite[Theorem~3.9]{AFP00} with mollification radii $< c/4$ so that $u_j \equiv 0$ on $B(p_+, 3c/4)$ for large $j$). Then $u_j(\Phi(y', t_0)) = 0$ for every $y' \in F^+$, so the fundamental theorem of calculus along $t \in (0, t_0]$ gives, for $\HH^{N-1}$-a.e.\ $y' \in F^+$,
\[
|\Tr_{F^+}(u_j)(y')| \le \int_0^{t_0} |\nabla u_j(\Phi(y', t))|\,|\partial_t \Phi(y', t)|\,dt \le 2 \int_0^{t_0} |\nabla u_j(\Phi(y', t))|\,dt.
\]
Integrating over $y' \in F^+$ and changing variables via $\Phi$ yields
\[
\int_{F^+} |\Tr_{F^+}(u_j)(y')|\,d\HH^{N-1}(y') \le \frac{2 (4/c)^{N-1}}{s - \beta} \int_{D^+_\beta} |\nabla u_j(x)|\,dx.
\]
Passing to $j \to \infty$ by continuity of the $BV$ trace under strict convergence~\cite[Theorem~3.88]{AFP00} yields $\int_{F^+} \Tr_{F^+}^{(+)}(\chi_{D^+_\beta \setminus Q})\,d\HH^{N-1} \le \frac{2 (4/c)^{N-1}}{s - \beta} P(Q; D^+_\beta)$. The symmetric argument on $D^-_\beta$ with $p_- = -s e_N$ bounds $\int_{F^-} \Tr_{F^-}^{(-)}(\chi_{Q \cap D^-_\beta})\,d\HH^{N-1}$ by $\frac{2(4/c)^{N-1}}{s - \beta} P(Q; D^-_\beta)$. Since $K \cap (D^+_\beta \cup D^-_\beta) = \emptyset$, $\beta \le 1/8$ (so $s - \beta \ge s - 1/8 > 0$), and the part of $\partial^* Q \cap (F^+ \cup F^-)$ outside $K$ is already counted in $P(Q; B_1 \setminus K)$, adding the boundary contributions gives~\eqref{eq:radial-flat}.
\end{proof}

\section{Minimal Separating Extensions via Caccioppoli Obstacle Minimization}\label{sec:ext}

In this section we establish existence, exact perimeter equivalence, and two-sided Ahlfors regularity of minimal separating extensions in arbitrary dimension $N \ge 2$.

\begin{theorem}[Minimal separating extensions in $\R^N$]\label{thm:min-sep}
Let $x_0 \in \R^N$, $r_0 > 0$, and let $K \subset B(x_0, r_0)$ be relatively closed and coral with $x_0 \in K$, $\beta_K(x_0, r_0) \le 1/2$, and $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$. For each optimal hyperplane $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$, let $D^\pm(P) := D^\pm_{\beta_K(x_0, r_0) r_0}(x_0, r_0; P)$ and define the obstacle class (up to $\LL^N$-null sets)
\[
\mathcal{O}(K; B(x_0, r_0); P) := \big\{\Omega \subset B(x_0, r_0) \text{ measurable} : |D^+(P) \setminus \Omega| = |\Omega \cap D^-(P)| = 0\big\},
\]
and set
\[
\mathcal{O}(K; B(x_0, r_0)) := \big\{(P, \Omega) : P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0),\, \Omega \in \mathcal{O}(K; B(x_0, r_0); P)\big\}.
\]
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Existence)} There exists $(P_*, \Omega_*) \in \mathcal{O}(K; B(x_0, r_0))$ attaining
\[
\mathfrak{m} := \inf_{(P, \Omega) \in \mathcal{O}} P(\Omega; B(x_0, r_0) \setminus K)
\]
(and likewise, for each fixed $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$, a minimizer exists in $\mathcal{O}(K; B(x_0, r_0); P)$).
\item \emph{(Flat-obstacle lower density)} There exists a universal constant $c_{\mathrm{ext}, N} > 0$ depending only on $N$ such that for any fixed $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$, any minimizer $\Omega_*$ of $P(\cdot; B(x_0, r_0) \setminus K)$ in $\mathcal{O}(K; B(x_0, r_0); P)$, every $x \in \spt(\|D\chi_{\Omega_*}\|) \cap (B(x_0, r_0) \setminus K)$, and every ball $B(x, r) \subset B(x_0, r_0) \setminus K$,
\begin{equation}\label{eq:ext-lower-dens}
P(\Omega_*; B(x, r)) = \HH^{N-1}(\partial^* \Omega_* \cap B(x, r)) \ge c_{\mathrm{ext}, N} r^{N-1}.
\end{equation}
\item \emph{(Equivalence with $\mathcal{C}_{\mathrm{sep}}$)} For any global minimizer $(P_*, \Omega_*)$ of~\textup{(1)}, setting $E_* := K \cup \big(\spt(\|D\chi_{\Omega_*}\|) \cap B(x_0, r_0)\big)$, we have $E_* \in \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0); P_*) \subset \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0))$ and
\begin{equation}\label{eq:ext-equiv}
\HH^{N-1}(E_* \setminus K) = P(\Omega_*; B(x_0, r_0) \setminus K) = \mathfrak{m} = \min_{E \in \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0))} \HH^{N-1}(E \setminus K).
\end{equation}
Moreover, for every minimizer $E \in \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0))$, choosing an optimal hyperplane $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$ with $E \in \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0); P)$, the connected component $\Omega^E_+$ of $B(x_0, r_0) \setminus E$ containing $D^+(P)$ satisfies $(P, \Omega^E_+) \in \mathcal{O}(K; B(x_0, r_0))$, minimizes~\textup{(1)}, and satisfies $\HH^{N-1}((E \setminus K) \setminus \partial^* \Omega^E_+) = 0$ and $E \setminus K \subset \spt(\|D\chi_{\Omega^E_+}\|)$.
\end{enumerate}
\end{theorem}

\begin{proof}
By scaling and translation, assume $B(x_0, r_0) = B_1$ and $\beta := \beta_K(0, 1) \le 1/2$.

\emph{Proof of \textup{(1)}.} Fixing any $P_0 \in \mathcal{P}_{\mathrm{opt}}(K; 0, 1)$ and testing with a half-ball $\Omega_0$ bounded by $P_0$ shows $\mathfrak{m} \le \omega_{N-1} < \infty$. Let $(P_j, \Omega_j) \in \mathcal{O}(K; B_1)$ satisfy $P(\Omega_j; B_1 \setminus K) \to \mathfrak{m}$. For each $j$, the measure-theoretic essential boundary satisfies $\partial^e \Omega_j \cap B_1 \subset (\partial^e \Omega_j \cap (B_1 \setminus K)) \cup K$; since $\Omega_j$ has finite perimeter in $B_1 \setminus K$, $\HH^{N-1}(\partial^e \Omega_j \cap (B_1 \setminus K)) = P(\Omega_j; B_1 \setminus K) < \infty$ by~\cite[Theorem~3.61]{AFP00}, whence $\HH^{N-1}(\partial^e \Omega_j \cap B_1) \le P(\Omega_j; B_1 \setminus K) + \HH^{N-1}(K \cap B_1) < \infty$. By Federer's criterion~\cite[4.5.11]{Fed69} (see also~\cite[Theorem~3.61 and Proposition~3.62]{AFP00}), each $\Omega_j$ has finite perimeter in $B_1$ with
\[
P(\Omega_j; B_1) \le P(\Omega_j; B_1 \setminus K) + \HH^{N-1}(K \cap B_1) \le \omega_{N-1} + 1 + \HH^{N-1}(K \cap B_1) < \infty.
\]
By compactness of the oriented optimal-hyperplane set (equipping each $P \in \mathcal{P}_{\mathrm{opt}}(K; 0, 1)$ with a unit normal $\nu_P \in S^{N-1}$ labeling $D^+(P)$; reversing $\nu_P$ replaces $\Omega$ by $B_1 \setminus \Omega$ without changing $P(\Omega; B_1 \setminus K)$) and $BV(B_1)$ compactness~\cite[Theorem~12.26]{Mag12}, a subsequence satisfies $P_j \to P_* \in \mathcal{P}_{\mathrm{opt}}(K; 0, 1)$ with unit normals $\nu_j \to \nu_*$ and $\chi_{\Omega_j} \to \chi_{\Omega_*}$ in $L^1(B_1)$. Every compact subset $F \Subset D^\pm(P_*)$ is contained in $D^\pm(P_j)$ for all sufficiently large $j$, so $|F \setminus \Omega_*| = 0$ (for $F \Subset D^+(P_*)$) and $|F \cap \Omega_*| = 0$ (for $F \Subset D^-(P_*)$); exhausting $D^\pm(P_*)$ by compact subsets gives $(P_*, \Omega_*) \in \mathcal{O}(K; B_1)$ (choosing the precise representative matching $D^\pm(P_*)$ pointwise). Lower semicontinuity of perimeter in the open set $B_1 \setminus K$ yields $P(\Omega_*; B_1 \setminus K) \le \liminf_j P(\Omega_j; B_1 \setminus K) = \mathfrak{m}$. The identical argument with $P_j \equiv P$ gives existence for each fixed $P$.

\emph{Proof of \textup{(2)}.} Rotate so $P = \{x_N = 0\}$, with $D^\pm = D^\pm(P)$. Fix $x \in \spt(\|D\chi_{\Omega_*}\|) \cap (B_1 \setminus K)$ and $r > 0$ with $B(x, r) \subset B_1 \setminus K$. Since $\|D\chi_{\Omega_*}\|(D^+ \cup D^-) = 0$, we have $|x_N| \le \beta$. If $\beta = 0$, then $\Omega_* = \{x_N > 0\} \cap B_1$ a.e.\ and $P(\Omega_*; B(x, r)) = \omega_{N-1} r^{N-1}$. Assume now $\beta > 0$ and consider three exhaustive regimes.

\emph{Regime A ($r \ge 4\beta$).} The balls $B(x \pm \frac{5r}{8} e_N, \frac{r}{8})$ lie inside $B(x, r)$ (since $\frac{5}{8} + \frac{1}{8} = \frac{3}{4} < 1$) and inside $D^\pm$ respectively (since $\pm(x_N \pm \frac{5r}{8}) - \frac{r}{8} \ge \frac{r}{2} - \beta \ge \beta$). Thus $\min(|\Omega_* \cap B(x, r)|, |B(x, r) \setminus \Omega_*|) \ge \omega_N (r/8)^N$, and the relative isoperimetric inequality on $B(x, r)$~\cite[Proposition~12.37]{Mag12} gives $P(\Omega_*; B(x, r)) \ge c_1(N) r^{N-1}$.

\emph{Regime B ($0 < r < \beta$).} Since $\diam(B(x, r)) = 2r < 2\beta = \dist(D^+, D^-)$, $B(x, r)$ meets at most one of $D^+, D^-$; by symmetry assume $B(x, r) \cap D^- = \emptyset$. Set $m(t) := |B(x, t) \setminus \Omega_*|$ for $t \in (0, r]$. Because $x \in \spt(\|D\chi_{\Omega_*}\|)$, $m(t) > 0$ for all $t > 0$. For every $t \in (0, r)$, the inward competitor $\Omega_* \cup B(x, t)$ belongs to $\mathcal{O}(K; B_1; P)$ (as $B(x, t) \cap D^- = \emptyset$ and $B(x, t) \Subset B_1 \setminus K$). By minimality of $\Omega_*$, for a.e.\ $t \in (0, r)$ (where $P(\Omega_*; \partial B(x, t)) = 0$),
\[
P(\Omega_*; B(x, t)) \le \HH^{N-1}(\partial B(x, t) \setminus \Omega_*) = m'(t).
\]
Let $t_* := \sup\{t \in (0, r] : m(t) > \frac{1}{2}|B(x, t)|\}$ (setting $t_* := 0$ if the set is empty). On $(t_*, r]$, $0 < m(t) \le \frac{1}{2}|B(x, t)|$, so the relative isoperimetric inequality on $B(x, t)$ gives $c_{\mathrm{iso}}(N) m(t)^{(N-1)/N} \le P(\Omega_*; B(x, t)) \le m'(t)$ a.e., i.e., $\frac{d}{dt}(m(t)^{1/N}) \ge c_{\mathrm{iso}}(N)/N$. Integrating from $t_*$ to $r$ and using $m(t_*) \ge \frac{1}{2}\omega_N t_*^N$ yields
\[
m(r)^{1/N} \ge \Big(\frac{\omega_N}{2}\Big)^{1/N} t_* + \frac{c_{\mathrm{iso}}(N)}{N} (r - t_*) \ge c_2(N) r \implies |B(x, r) \setminus \Omega_*| \ge c_2(N)^N r^N.
\]
Next we bound $v(r) := |\Omega_* \cap B(x, r)|$ from below. Set $d := \beta - x_N \ge 0$.
\begin{itemize}
\item If $d \le r/2$, then $B(x + \frac{3r}{4} e_N, \frac{r}{8}) \subset B(x, r) \cap D^+ \subset \Omega_* \cap B(x, r)$ (as $x_N + \frac{3r}{4} - \frac{r}{8} = \beta - d + \frac{5r}{8} \ge \beta + \frac{r}{8} > \beta$), so $v(r) \ge \omega_N (r/8)^N$.
\item If $d > r/2$, then $B(x, r/2)$ is disjoint from both $D^+$ and $D^-$, so the outward competitor $\Omega_* \setminus B(x, t)$ lies in $\mathcal{O}(K; B_1; P)$ for every $t \in (0, r/2)$. Running the identical differential inequality on $v(t) = |\Omega_* \cap B(x, t)|$ over $(0, r/2)$ yields $v(r) \ge v(r/2) \ge c_2(N)^N (r/2)^N$.
\end{itemize}
Combining both volume lower bounds with the relative isoperimetric inequality on $B(x, r)$ gives $P(\Omega_*; B(x, r)) \ge c_3(N) r^{N-1}$.

\emph{Regime C ($\beta \le r < 4\beta$).} Applying Regime B to $B(x, \beta/2) \subset B(x, r)$ gives $P(\Omega_*; B(x, r)) \ge P(\Omega_*; B(x, \beta/2)) \ge c_3(N)(\beta/2)^{N-1} \ge c_3(N) 8^{1-N} r^{N-1}$.

Setting $c_{\mathrm{ext}, N} := \min(c_1(N), c_3(N) 8^{1-N}, \omega_{N-1})$ establishes~\eqref{eq:ext-lower-dens}.

\emph{Proof of \textup{(3)}.} Let $(P_*, \Omega_*)$ be a global minimizer of~(1), and put $\Sigma_* := \spt(\|D\chi_{\Omega_*}\|) \cap (B_1 \setminus K)$ and $E_* := K \cup \Sigma_*$. Clearly $E_*$ is relatively closed in $B_1$, $K \subset E_*$, and $\Sigma_* \cap (D^+(P_*) \cup D^-(P_*)) = \emptyset$, so $E_* \subset \{\dist(\cdot, P_*) \le \beta_K(0, 1)\}$ and $\beta_{E_*}(0, 1) = \beta_K(0, 1)$. Moreover, $E_*$ is coral (by corality of $K$ on $K$, and by~\eqref{eq:ext-lower-dens} on $\Sigma_*$, since every $x \in \Sigma_*$ satisfies $\dist(x, K) > 0$).

To show that taking the closure adds no area, let $Z := \Sigma_* \setminus \partial^* \Omega_*$. Since $\mu := \|D\chi_{\Omega_*}\| = \HH^{N-1}\llcorner \partial^* \Omega_*$ is a finite Radon measure on $B_1 \setminus K$ with $\mu(Z) = 0$, for any $\delta, \rho > 0$ choose an open set $U \subset B_1 \setminus K$ containing $Z$ with $\mu(U) < \delta$. By Vitali's covering theorem, select pairwise disjoint balls $B(x_j, r_j) \subset U$ ($x_j \in Z$, $r_j < \rho$) such that $Z \subset \bigcup_j B(x_j, 5 r_j)$. By~\eqref{eq:ext-lower-dens},
\[
\sum_j (5 r_j)^{N-1} \le 5^{N-1} c_{\mathrm{ext}, N}^{-1} \sum_j \mu(B(x_j, r_j)) \le 5^{N-1} c_{\mathrm{ext}, N}^{-1} \delta.
\]
Letting $\delta \to 0$ and $\rho \to 0$ gives $\HH^{N-1}(Z) = 0$, hence $\HH^{N-1}(E_* \setminus K) = \HH^{N-1}(\partial^* \Omega_* \cap (B_1 \setminus K)) = P(\Omega_*; B_1 \setminus K) = \mathfrak{m}$.

Next, $E_*$ separates $D^+(P_*)$ from $D^-(P_*)$ in $B_1$: if a continuous path $\gamma : [0,1] \to B_1 \setminus E_*$ joined $D^+(P_*)$ to $D^-(P_*)$, then $\gamma([0,1])$ would admit a connected open neighborhood $V \Subset B_1 \setminus E_*$ on which $D\chi_{\Omega_*} = 0$, forcing $\chi_{\Omega_*}$ to be a.e.\ constant on $V$, contradicting $\chi_{\Omega_*} = 1$ a.e.\ on $V \cap D^+(P_*)$ and $\chi_{\Omega_*} = 0$ a.e.\ on $V \cap D^-(P_*)$. Thus $E_* \in \mathcal{C}_{\mathrm{sep}}(K; B_1; P_*) \subset \mathcal{C}_{\mathrm{sep}}(K; B_1)$.

Conversely, let $E \in \mathcal{C}_{\mathrm{sep}}(K; B_1)$ with $\HH^{N-1}(E \setminus K) < \infty$. By definition of $\mathcal{C}_{\mathrm{sep}}(K; B_1)$, there exists an optimal hyperplane $P \in \mathcal{P}_{\mathrm{opt}}(K; 0, 1)$ such that $E \in \mathcal{C}_{\mathrm{sep}}(K; B_1; P)$. Let $\Omega^E_+$ be the connected component of $B_1 \setminus E$ containing $D^+(P)$. Because $E$ separates $D^+(P)$ from $D^-(P)$ in $B_1$, $\Omega^E_+ \in \mathcal{O}(K; B_1; P)$ and $(P, \Omega^E_+) \in \mathcal{O}(K; B_1)$. Since $\partial \Omega^E_+ \cap B_1 \subset E$ has finite $\HH^{N-1}$-measure, Federer's criterion~\cite[Proposition~3.62]{AFP00} implies that $\Omega^E_+$ has finite perimeter in $B_1$ with $\partial^* \Omega^E_+ \cap B_1 \subset E$, so
\[
\mathfrak{m} \le P(\Omega^E_+; B_1 \setminus K) = \HH^{N-1}\big((\partial^* \Omega^E_+ \cap B_1) \setminus K\big) \le \HH^{N-1}(E \setminus K).
\]
This proves~\eqref{eq:ext-equiv}. If $E \in \mathcal{C}_{\mathrm{sep}}(K; B_1)$ attains $\mathfrak{m}$, equality forces $(P, \Omega^E_+)$ to minimize~(1) (hence $\Omega^E_+$ minimizes in $\mathcal{O}(K; B_1; P)$) with $P(\Omega^E_+; B_1 \setminus K) = \mathfrak{m}$ and $\HH^{N-1}((E \setminus K) \setminus \partial^* \Omega^E_+) = 0$; corality of $E$ then yields $\|D\chi_{\Omega^E_+}\|(B(x, r)) = \HH^{N-1}(E \cap B(x, r)) > 0$ for all $x \in E \setminus K$ and $B(x, r) \subset B_1 \setminus K$, so $E \setminus K \subset \spt(\|D\chi_{\Omega^E_+}\|)$.
\end{proof}

\begin{lemma}[Ahlfors regularity of minimal separating extensions]\label{lem:ext-ahlfors}
Let $(u, K)$ be a Griffith local almost-minimizer in $\Omega \subset \R^N$ with $B(x_0, r_0) \subset \Omega$, $\beta_K(x_0, r_0) \le 1/2$, and $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and let $E$ be a minimal separating extension of $K$ in $B(x_0, r_0)$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For all $x \in E \setminus K$ and $r > 0$ with $B(x, r) \subset B(x_0, r_0) \setminus K$, $\HH^{N-1}(E \cap B(x, r)) \ge c_{\mathrm{ext}, N} r^{N-1}$.
\item There exists $C_{\mathrm{ext}} = C_{\mathrm{ext}}(N, \C) \ge 1$ such that for all $x \in E$ and $r > 0$ with $B(x, r) \subset B(x_0, r_0)$,
\begin{equation}\label{eq:ext-ahlf}
C_{\mathrm{ext}}^{-1} r^{N-1} \le \HH^{N-1}(E \cap B(x, r)) \le C_{\mathrm{ext}} r^{N-1}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows directly from Theorem~\ref{thm:min-sep}(2)--(3). For the lower bound in~(2), if $x \in K$ we apply~\eqref{eq:lower-ahlf}; if $x \in E \setminus K$ and $B(x, r/2) \cap K = \emptyset$ we apply~(1) on $B(x, r/2)$; otherwise there exists $y \in K \cap B(x, r/2)$, so $B(y, r/2) \subset B(x, r)$ and~\eqref{eq:lower-ahlf} gives $\HH^{N-1}(E \cap B(x, r)) \ge C_{\mathrm{Ahlf}}^{-1}(r/2)^{N-1}$.

For the upper bound in~(2), let $P \in \mathcal{P}_{\mathrm{opt}}(K; x_0, r_0)$ be an optimal hyperplane for which $E \in \mathcal{C}_{\mathrm{sep}}(K; B(x_0, r_0); P)$ and $(P, \Omega^E_+)$ minimizes Theorem~\ref{thm:min-sep}(1). Rescale $B(x_0, r_0)$ to $B_1$ and rotate so $P = \{x_N = 0\}$, and put $S := \{y \in B_1 : |y_N| \le \beta_K(0, 1)\}$. For any $B(x, r) \subset B_1$ and a.e.\ $r' \in (0, r)$ (where $P(\Omega^E_+; \partial B(x, r')) = 0$), the set $\widetilde{\Omega} := \Omega^E_+ \cup (B(x, r') \cap S)$ lies in $\mathcal{O}(K; B_1; P)$ because $S \cap D^-(P) = \emptyset$. Minimality of $\Omega^E_+$ in $\mathcal{O}(K; B_1; P)$ yields
\[
\HH^{N-1}\big((E \setminus K) \cap B(x, r')\big) = P(\Omega^E_+; B(x, r') \setminus K) \le \HH^{N-1}\big(\partial(B(x, r') \cap S)\big) \le (\sigma_N + 2\omega_{N-1})(r')^{N-1}.
\]
(If $\beta_K(0, 1) = 0$, then $E \setminus K$ lies in the hyperplane $P$ and this bound is immediate.) Letting $r' \nearrow r$ and adding $\HH^{N-1}(K \cap B(x, r)) \le C_{\mathrm{Ahlf}} r^{N-1}$ from~\eqref{eq:energy-ahlf} yields~\eqref{eq:ext-ahlf}.
\end{proof}

\section{A Quantitative Local Separation Theorem Without Piecewise Korn}\label{sec:local-sep}

This section contains the main new step. It replaces Friedrich's piecewise Korn inequality in the plane, and it does not assume that $K$ is rectifiable. In this section, $c_0$ and $\eps_0$ are new constants, not those of~\eqref{eq:ellipticity} and Theorem~\ref{thm:main}. For $w \in \R^{N-1}$, define the oblique projection $\pi_w : \R^{N-1} \times \R \to \R^{N-1}$ by $\pi_w(y, z) := y - z w$ and the line $L_{x', w} := \{(x' + z w, z) : z \in \R\}$. Notice that two points $(y_1, z_1)$ and $(y_2, z_2)$ with $z_1 \ne z_2$ lie on the same line $L_{x', w}$ if and only if $w = \frac{y_1 - y_2}{z_1 - z_2}$.

\begin{theorem}[Quantitative local separation in flat balls of nearly minimal crack area, all $N \ge 2$]\label{thm:local-sep}
Let $N \ge 2$, $c_0 > 0$, and $\theta > 0$. There exist constants $\eps_0 = \eps_0(N, c_0, \theta) \in (0, 1/64)$, $\eta_0 = \eta_0(N, c_0, \theta) > 0$, and $\delta_0 = \delta_0(N, c_0, \theta) > 0$ such that the following holds. Suppose:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $K \subset B_1 \subset \R^N$ is relatively closed and satisfies
\[
K \subset B_1 \cap \{|z| \le \eps_1\} \qquad \text{and} \qquad \HH^{N-1}(K \cap B_1) \le (1 + \eta_1)\omega_{N-1}
\]
with $0 < \eps_1 \le \eps_0$ and $0 \le \eta_1 \le \eta_0$.
\item $v \in LD(B_1 \setminus K)$ and $a^+ : \R^N \to \R^N$ is an affine rigid motion ($e(a^+) \equiv 0$) satisfying
\[
|a^+(0)| \ge c_0, \qquad |a^+(x) - a^+(0)| \le \frac{c_0}{200} \quad \forall x \in B_1,
\]
and
\[
\|e(v)\|_{L^2(B_1 \setminus K)} + \|v - a^+\|_{L^2(B_1 \cap \{z > 2\eps_1\})} + \|v\|_{L^2(B_1 \cap \{z < -2\eps_1\})} \le \delta_1
\]
for some $\delta_1 \in [0, \delta_0]$.
\end{enumerate}
Then there exist $w_* \in \R^{N-1}$ with $|w_*| \le 1/5$ and an $800$-Lipschitz function $\phi : \overline{D_{1/2}} \to [-\eps_1, \eps_1]$ such that the closed sheared hypersurface
\[
\Gamma := \big\{(\tilde{y} + \phi(\tilde{y}) w_*, \phi(\tilde{y})) : \tilde{y} \in \overline{D_{1/2}}\big\} \subset \{|z| \le \eps_1\}
\]
separates $B_{7/16} \cap \{z > \eps_1\}$ from $B_{7/16} \cap \{z < -\eps_1\}$ inside $B_{7/16}$; its epigraph $E^+ := \{(y,z) \in B_{7/16} : z > \phi(y - z w_*)\}$ has finite perimeter in $B_{7/16}$, agrees with $\{z > 0\}$ outside $\{|z| \le \eps_1\}$, and satisfies
\begin{equation}\label{eq:local-sep-bound}
P(E^+; B_{7/16} \setminus K) \le \HH^{N-1}(\Gamma \setminus K) \le \theta.
\end{equation}
\end{theorem}

We begin with three elementary lemmas.

\begin{lemma}[Affine anti-concentration on a ball]\label{lem:affine-ac}
Let $N \ge 2$, $\rho_0 > 0$, $W = B^{N-1}(w_*, \rho_0) \subset \R^{N-1}$, and $L(w) = \alpha \cdot w + \beta$ ($\alpha \in \R^{N-1}$, $\beta \in \R$). Suppose $A \subset W$ is measurable with $\LL^{N-1}(A) \ge \frac{1}{4}\LL^{N-1}(W)$ and $|L(w)| \le M_0$ for all $w \in A$. Then
\begin{equation}\label{eq:affine-ac}
|\alpha| \le \frac{C_{\mathrm{ac}}(N)}{\rho_0} M_0, \qquad \sup_{w \in W} |L(w)| \le \big(1 + 2 C_{\mathrm{ac}}(N)\big) M_0,
\end{equation}
where $C_{\mathrm{ac}}(2) := 4$ and $C_{\mathrm{ac}}(N) := \frac{8 \omega_{N-2}}{\omega_{N-1}}$ for $N \ge 3$.
\end{lemma}

\begin{proof}
Shift $\tilde{w} = w - w_* \in B^{N-1}(0, \rho_0)$ and write $\tilde{L}(\tilde{w}) = \alpha \cdot \tilde{w} + (\alpha \cdot w_* + \beta)$. If $\alpha = 0$, both bounds are immediate. If $\alpha \ne 0$, the set $\{\tilde{w} \in B^{N-1}(0, \rho_0) : |\tilde{L}(\tilde{w})| \le M_0\}$ lies in a slab perpendicular to $\alpha/|\alpha|$ of thickness $\frac{2 M_0}{|\alpha|}$ intersecting $B^{N-1}(0, \rho_0)$, so its $\LL^{N-1}$-measure is at most $\frac{2 M_0}{|\alpha|} \omega_{N-2} \rho_0^{N-2}$ (using $\omega_0 = 1$). Comparing with $\LL^{N-1}(A) \ge \frac{1}{4}\omega_{N-1}\rho_0^{N-1}$ gives $|\alpha| \le \frac{8\omega_{N-2}}{\omega_{N-1}\rho_0} M_0 = \frac{C_{\mathrm{ac}}(N)}{\rho_0} M_0$. Picking any $w_0 \in A$, for every $w \in W$ we have $|w - w_0| \le 2\rho_0$, whence $|L(w)| \le |L(w_0)| + |\alpha||w - w_0| \le (1 + 2 C_{\mathrm{ac}}(N)) M_0$.
\end{proof}

\begin{lemma}[Choice of good direction cone $W$]\label{lem:good-cone}
Under hypothesis~\textup{(2)} of Theorem~\ref{thm:local-sep}, set $\rho_0^{\mathrm{orig}} := \frac{1}{100}$ and $c_1 := \frac{c_0}{50}$. There exists $w_*^{(0)} \in \R^{N-1}$ with $|w_*^{(0)}| \le \frac{19}{100}$ such that on $W^{(0)} := B^{N-1}(w_*^{(0)}, \rho_0^{\mathrm{orig}}) \subset B^{N-1}(0, 1/4)$, for every $w \in W^{(0)}$ and every $x \in B_1$, both $+w$ and $-w$ satisfy
\begin{equation}\label{eq:good-cone}
\big|a^+(x) \cdot (w, 1)\big| \ge c_1 \qquad \text{and} \qquad \big|a^+(x) \cdot (-w, 1)\big| \ge c_1.
\end{equation}
\end{lemma}

\begin{proof}
Write $a^+(0) = (a', a_N) \in \R^{N-1} \times \R$ with $|a^+(0)| \ge c_0$.
If $|a_N| \ge \frac{1}{20}|a^+(0)|$, take $w_*^{(0)} := 0$; then for all $w \in W^{(0)} = B^{N-1}(0, 1/100)$ and $x \in B_1$,
\[
|a^+(x) \cdot (\pm w, 1)| \ge |a_N| - |a'||w| - |a^+(x) - a^+(0)|\sqrt{1 + |w|^2} \ge \left(\frac{1}{20} - \frac{1}{100} - \frac{1.01}{200}\right) c_0 > c_1.
\]
If $|a_N| < \frac{1}{20}|a^+(0)|$, then $|a'| > \frac{1}{2}|a^+(0)|$; take $w_*^{(0)} := \frac{19}{100} \frac{a'}{|a'|}$, so $|w| \le \frac{19}{100} + \frac{1}{100} = \frac{1}{5} < \frac{1}{4}$ for all $w \in W^{(0)}$. Then $|a' \cdot (\pm w)| \ge |a' \cdot w_*^{(0)}| - |a'||w - w_*^{(0)}| \ge \frac{18}{200}|a^+(0)|$, whence
\[
|a^+(x) \cdot (\pm w, 1)| \ge |a' \cdot (\pm w)| - |a_N| - |a^+(x) - a^+(0)|\sqrt{1 + |w|^2} \ge \left(\frac{18}{200} - \frac{1}{20} - \frac{1.04}{200}\right) c_0 > c_1. \qedhere
\]
\end{proof}

\begin{lemma}[Pointwise antipodal Jacobian bound]\label{lem:antipodal}
For every unit vector $\nu = (\nu', \nu_N) \in S^{N-1}$ and every $w \in B^{N-1}(0, 1/4)$,
\begin{equation}\label{eq:antipodal}
\frac{1}{2}\Big(\big|\nu \cdot (w, 1)\big| + \big|\nu \cdot (-w, 1)\big|\Big) = \max\big(|\nu_N|,\, |\nu' \cdot w|\big) \le 1 - \frac{1}{2}\mathbf{1}_{\{|\nu_N| < 1/2\}},
\end{equation}
and whenever $|\nu_N| \ge 1/2$, we have $|\nu \cdot (w, 1)| > 1/4$.
\end{lemma}

\begin{proof}
Using $\frac{1}{2}(|a + b| + |a - b|) = \max(|a|, |b|)$ with $a = \nu_N$, $b = \nu' \cdot w$ gives $\max(|\nu_N|, |\nu' \cdot w|) \le \max(|\nu_N|, 1/4) \le 1 - \frac{1}{2}\mathbf{1}_{\{|\nu_N| < 1/2\}}$. If $|\nu_N| \ge 1/2$, then $|\nu'| = \sqrt{1 - \nu_N^2} \le \sqrt{3}/2$, so $|\nu \cdot (w, 1)| \ge \frac{1}{2} - \frac{\sqrt{3}}{8} > \frac{1}{4}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local-sep}]
Decompose the Borel set $K \cap B_1 = K_{\mathrm{rect}} \sqcup K_{\mathrm{unrect}}$ into its countably $\HH^{N-1}$-rectifiable part $K_{\mathrm{rect}}$ and purely $\HH^{N-1}$-unrectifiable part $K_{\mathrm{unrect}}$ (\cite[Theorem~15.6]{Mat95}). Because $w \mapsto V_w := (w, 1)^\perp$ is a smooth diffeomorphism from $\R^{N-1}$ onto the open dense chart $\{V \in G(N, N - 1) : e_N \notin V\}$ and $\pi_w$ is linearly conjugate to orthogonal projection onto $V_w$, the Besicovitch--Federer projection theorem~\cite[Theorem~18.1(2)]{Mat95} ensures that
\[
W_{\mathrm{BF}} := \big\{w \in \R^{N-1} : \LL^{N-1}(\pi_w(K_{\mathrm{unrect}})) = \LL^{N-1}(\pi_{-w}(K_{\mathrm{unrect}})) = 0\big\}
\]
has full $\LL^{N-1}$-measure in $\R^{N-1}$. Let $w_*^{(0)}$, $\rho_0^{\mathrm{orig}} = \frac{1}{100}$, $W^{(0)}$, and $c_1 = c_0/50$ be given by Lemma~\ref{lem:good-cone}. Pick a generic direction $w_* \in B^{N-1}(w_*^{(0)}, \frac{1}{400}) \cap W_{\mathrm{BF}}$, set $\rho_0 := \frac{1}{200}$, and put $W := B^{N-1}(w_*, \rho_0) \subset W^{(0)} \subset B^{N-1}(0, 1/4)$; note that $|w_*| \le \frac{19}{100} + \frac{1}{400} < \frac{1}{5}$ and~\eqref{eq:good-cone} holds for every $w \in W$. Fix $\sigma \in (0, 1/16)$ (chosen in Step~5 below depending only on $N, c_0, \theta$) and assume $\eps_1 < \sigma/4$.

\medskip\noindent\textbf{Step 1: $LD$-smoothing and 1D badness function $F_w$.}
Define the crack-free target slabs
\[
T^+_\sigma := D_{1-\sigma} \times (\sigma/2, \sigma) \Subset B_1 \cap \{z > 2\eps_1\}, \qquad T^-_\sigma := D_{1-\sigma} \times (-\sigma, -\sigma/2) \Subset B_1 \cap \{z < -2\eps_1\}.
\]
Indeed, for $(y, z) \in T^\pm_\sigma$, $|y|^2 + z^2 \le (1 - \sigma)^2 + \sigma^2 = 1 - 2\sigma + 2\sigma^2 < 1$. Moreover, for every $x' \in D_{1 - 2\sigma}$, $z \in [-\sigma, \sigma]$, and $w \in W \cup (-W) \subset B^{N-1}(0, 1/4)$, we have $|x' + z w| \le 1 - 2\sigma + \frac{1}{4}\sigma < 1 - \sigma$, so every line $L_{x', w}$ passes through both $T^+_\sigma$ and $T^-_\sigma$ along vertical segments of length $\sigma/2$.

We approximate $v \in LD(U)$ on the open set $U := B_1 \setminus K$ by a smooth function $\hat{v} \in C^\infty(U; \R^N)$ as follows: if $\delta_1 = 0$, then $e(v) = 0$ a.e.\ on $U$, so $v$ is affine (hence $C^\infty$) on each connected component of $U$ and we simply set $\hat{v} := v$. If $\delta_1 > 0$, choose a locally finite open cover $(V_j)_{j \ge 1}$ of $U$ with $V_j \Subset U$ and a subordinate smooth partition of unity $(\psi_j)_{j \ge 1}$. Since $v \in W^{1,2}_{\mathrm{loc}}(U; \R^N)$, for each $j$ both $\psi_j e(v)$ and $\nabla\psi_j \odot v := \frac{1}{2}(\nabla\psi_j \otimes v + v \otimes \nabla\psi_j)$ lie in $L^2(U)$ with compact support in $V_j$. Choosing mollification radii $\rho_j \in (0, \min(2^{-j}, \frac{1}{2}\dist(\spt\psi_j, \partial V_j)))$ small enough that the $j$-th summand below (and the $L^2$-error on $T^\pm_\sigma$) has norm at most $2^{-j-1}\delta_1$, and setting $\hat{v} := \sum_{j \ge 1} \eta_{\rho_j} * (\psi_j v) \in C^\infty(U; \R^N)$ (locally finite on $U$), the identity $\sum_j \nabla\psi_j \equiv 0$ gives
\[
e(\hat{v}) - e(v) = \sum_{j \ge 1} \Big[\big(\eta_{\rho_j} * (\psi_j e(v)) - \psi_j e(v)\big) + \big(\eta_{\rho_j} * (\nabla\psi_j \odot v) - \nabla\psi_j \odot v\big)\Big],
\]
so summing the geometric series yields $\|e(\hat{v}) - e(v)\|_{L^2(U)} + \|\hat{v} - v\|_{L^2(T^+_\sigma \cup T^-_\sigma)} \le \delta_1$, whence
\[
\|e(\hat{v})\|_{L^2(B_1 \setminus K)} + \|\hat{v} - a^+\|_{L^2(T^+_\sigma)} + \|\hat{v}\|_{L^2(T^-_\sigma)} \le 4\delta_1.
\]
For every $w \in W \cup (-W)$ and $x' \in D_{1 - 2\sigma}$ (extended by $0$ outside $D_{1 - 2\sigma}$), define
\begin{align*}
F_w(x') &:= \int_{-\sigma}^{\sigma} |e(\hat{v})(x' + zw, z)|\,\mathbf{1}_{B_1 \setminus K}(x' + zw, z)\,dz \\
&\quad + \frac{2}{\sigma}\int_{\sigma/2}^{\sigma} |\hat{v} - a^+|(x' + zw, z)\,dz + \frac{2}{\sigma}\int_{-\sigma}^{-\sigma/2} |\hat{v}|(x' + zw, z)\,dz.
\end{align*}
By Fubini's theorem (with unimodular change of variables $(x', z) \mapsto (x' + zw, z)$) and Cauchy--Schwarz,
\begin{equation}\label{eq:Fw-L1}
\|F_w\|_{L^1(\R^{N-1})} = \int_{D_{1 - 2\sigma}} F_w(x')\,dx' \le \frac{C_0(N)}{\sigma^{1/2}} \delta_1 =: \delta_\sigma \qquad \forall w \in W \cup (-W).
\end{equation}
Let $q = (x' + z_q w, z_q) \in B_1 \setminus K$ with $x' \in D_{1 - 2\sigma}$, $z_q \in (-\sigma/2, \sigma/2)$, and $w \in W \cup (-W)$. Since $\hat{v} \in C^\infty(B_1 \setminus K)$, $e(a^+) \equiv 0$, and $|(w, 1)|^2 = 1 + |w|^2 \le 17/16 < 2$, the 1D fundamental theorem of calculus along $z \mapsto (\hat{v} - a^+)(x' + zw, z)\cdot(w, 1)$ (whose derivative is $e(\hat{v})(x' + zw, z)(w, 1)\cdot(w, 1)$) averaged over $z \in (\sigma/2, \sigma)$ yields:
\begin{align}
\big\{ (x' + zw, z) : z \in [z_q, \sigma] \big\} \cap K = \emptyset &\implies \big|(\hat{v}(q) - a^+(q)) \cdot (w, 1)\big| \le 2 F_w(x'), \label{eq:ftc-up}\\
\big\{ (x' + zw, z) : z \in [-\sigma, z_q] \big\} \cap K = \emptyset &\implies \big|\hat{v}(q) \cdot (w, 1)\big| \le 2 F_w(x'). \label{eq:ftc-down}
\end{align}
In particular, if $x' \in D_{1 - 2\sigma} \setminus \pi_w(K)$, then the entire segment $\{(x' + zw, z) : z \in [-\sigma, \sigma]\}$ avoids $K \subset \{|z| \le \eps_1\}$, so evaluating~\eqref{eq:ftc-up}--\eqref{eq:ftc-down} at $q = (x', 0)$ and using~\eqref{eq:good-cone} gives $c_1 \le |a^+(x', 0)\cdot(w, 1)| \le 4 F_w(x')$. By Markov's inequality and~\eqref{eq:Fw-L1} (compare~\cite[Lemma~4.4]{LL25}),
\begin{equation}\label{eq:shadow-gap}
\LL^{N-1}\big(D_{1 - 2\sigma} \setminus \pi_w(K)\big) \le \frac{4}{c_1}\delta_\sigma \qquad \forall w \in W \cup (-W).
\end{equation}
For every $w \in (W \cup (-W)) \cap W_{\mathrm{BF}}$ (in particular for $w = w_*$), $\LL^{N-1}(\pi_w(K_{\mathrm{unrect}})) = 0$, so~\eqref{eq:shadow-gap} also yields $\LL^{N-1}(D_{1 - 2\sigma} \setminus \pi_w(K_{\mathrm{rect}})) \le \frac{4}{c_1}\delta_\sigma$.

\medskip\noindent\textbf{Step 2: Tilt-excess, unrectifiable mass, and multiplicity-one overlap bounds.}
For $w \in W \cup (-W)$ and $x' \in \R^{N-1}$, let $N_w(x') := \HH^0(K \cap B_1 \cap \pi_w^{-1}(x'))$ (counting the full set $K$; $(x', w) \mapsto N_w(x')$ is jointly Borel measurable by exhausting the $\sigma$-compact set $K \cap B_1$ and testing for $m$ preimages at pairwise distance $\ge 1/j$). For every $w \in W \cap W_{\mathrm{BF}}$, we have $N_{\pm w}(x') = \HH^0(K_{\mathrm{rect}} \cap \pi_{\pm w}^{-1}(x'))$ for $\LL^{N-1}$-a.e.\ $x' \in \R^{N-1}$. Setting $K^{\hor} := K_{\mathrm{rect}} \cap \{|\nu_K \cdot e_N| \ge 1/2\}$, the area formula on $K_{\mathrm{rect}}$ (where $\pi_w$ has Jacobian $|\nu_K \cdot (w, 1)|$) and Lemma~\ref{lem:antipodal} yield, for every $w \in W \cap W_{\mathrm{BF}}$,
\begin{align*}
\frac{1}{2}\int_{\R^{N-1}} \big(N_w(x') + N_{-w}(x')\big)\,dx'
&= \int_{K_{\mathrm{rect}}} \frac{|\nu_K \cdot (w, 1)| + |\nu_K \cdot (-w, 1)|}{2}\,d\HH^{N-1} \\
&\le \HH^{N-1}(K_{\mathrm{rect}}) - \frac{1}{2}\HH^{N-1}(K_{\mathrm{rect}} \setminus K^{\hor}) \\
&= \HH^{N-1}(K \cap B_1) - \HH^{N-1}(K_{\mathrm{unrect}}) - \frac{1}{2}\HH^{N-1}(K_{\mathrm{rect}} \setminus K^{\hor}).
\end{align*}
Since $N_{\pm w}(x') \ge \mathbf{1}_{\pi_{\pm w}(K)}(x') + (N_{\pm w}(x') - 1)_+$ on $D_{1 - 2\sigma}$, using~\eqref{eq:shadow-gap} and $\HH^{N-1}(K \cap B_1) \le (1 + \eta_1)\omega_{N-1}$ gives
\begin{multline*}
\frac{1}{2}\int_{D_{1 - 2\sigma}} \Big((N_w - 1)_+ + (N_{-w} - 1)_+\Big)\,dx' + \HH^{N-1}(K_{\mathrm{unrect}}) + \frac{1}{2}\HH^{N-1}(K_{\mathrm{rect}} \setminus K^{\hor}) \\
\le \omega_{N-1}\big(1 + \eta_1 - (1 - 2\sigma)^{N-1}\big) + \frac{4}{c_1}\delta_\sigma.
\end{multline*}
Setting $\gamma := 2\omega_{N-1}(\eta_1 + 2(N - 1)\sigma) + \frac{8}{c_1}\delta_\sigma$, we obtain simultaneously:
\begin{equation}\label{eq:tilt-ov}
\HH^{N-1}(K_{\mathrm{rect}} \setminus K^{\hor}) \le \gamma, \quad \HH^{N-1}(K_{\mathrm{unrect}}) \le \gamma, \quad \int_{D_{1 - 2\sigma}} \big(N_w(x') - 1\big)_+\,dx' \le \gamma \quad \forall w \in W \cap W_{\mathrm{BF}}.
\end{equation}

\medskip\noindent\textbf{Step 3: The good set $S \subset K_{\mathrm{rect}}$ and its projection measure.}
Set $g_w(x') := (N_w(x') - 1)_+ \mathbf{1}_{D_{1 - 2\sigma}}(x')$, and let $M_{N-1}^{\mathrm{HL}}$ be the centered Hardy--Littlewood maximal operator on $\R^{N-1}$ (evaluated over rational radii, with Weak-$(1,1)$ constant $C_{\mathrm{HL}}(N)$). Fix the explicit positive constants (depending only on $N, c_1$):
\begin{gather}
\theta_0 := \frac{\rho_0 \omega_N}{1000 \cdot 8^N \omega_{N-1}}, \qquad \lambda := \frac{\omega_N \rho_0^{N-1}}{1000 \cdot 2 \omega_{N-1} 8^{N-1}}, \label{eq:params1}\\
\eps := \min\!\left\{\lambda^2,\; \left(\frac{c_1}{10\big(3 + 4 C_{\mathrm{ac}}(N)\big)}\right)^2\right\}. \label{eq:params2}
\end{gather}
For each $p \in K$, define three subsets of $W$ (using the full $K$-count $N_w$):
\begin{align*}
G(p) &:= \big\{w \in W \cap W_{\mathrm{BF}} : N_w(\pi_w(p)) = 1\big\}, \\
\mathcal{B}_\lambda(p) &:= \big\{w \in W : M_{N-1}^{\mathrm{HL}}(g_w)(\pi_w(p)) > \lambda\big\}, \\
\mathcal{E}_\eps(p) &:= \big\{w \in W : F_w(\pi_w(p)) > \eps \text{ or } M_{N-1}^{\mathrm{HL}}(F_w)(\pi_w(p)) > \eps\big\}.
\end{align*}
Put $K_0 := K^{\hor} \cap \pi_{w_*}^{-1}(D_{1/2}) \subset K_{\mathrm{rect}}$ and define the good set
\[
S := \Big\{p \in K_0 : |W \setminus G(p)| < \theta_0 |W|,\; |G(p) \cap \mathcal{B}_\lambda(p)| < \theta_0 |W|,\; |G(p) \cap \mathcal{E}_\eps(p)| < \theta_0 |W|\Big\}.
\]
Since $\sigma < 1/16$ and $\eps_1 < \sigma/4$, every $p \in K \cap \pi_{w_*}^{-1}(D_{1/2})$ satisfies $|\pi_w(p)| \le \frac{1}{2} + \eps_1(|w_*| + |w|) < \frac{5}{8} < 1 - 2\sigma$ for all $w \in W$. We bound the three bad subsets of $K_0$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each $w \in W \cap W_{\mathrm{BF}}$, the area formula on $K^{\hor}$ (where $|\nu_K \cdot (w,1)| > 1/4$ by Lemma~\ref{lem:antipodal}) shows $\HH^{N-1}(K^{\hor} \cap \pi_w^{-1}(\pi_w(K_{\mathrm{unrect}}))) = 0$. On the complement of $\pi_w(K_{\mathrm{unrect}})$, $N_w = \HH^0(K_{\mathrm{rect}} \cap \pi_w^{-1}(\cdot))$, so Fubini, the area formula, $m \le 2(m - 1)$ for integers $m \ge 2$, and~\eqref{eq:tilt-ov} give
\[
\int_{K_0} |W \setminus G(p)|\,d\HH^{N-1}(p) \le 4 \int_{W \cap W_{\mathrm{BF}}} \int_{D_{1-2\sigma}\cap\{N_w \ge 2\}} N_w(x')\,dx'\,dw \le 8 |W| \gamma.
\]
\item For each fixed $w \in W \cap W_{\mathrm{BF}}$, $\pi_w$ is injective on $\{p \in K_0 : w \in G(p)\}$ with Jacobian $> 1/4$. By Fubini, the Weak-$(1,1)$ Hardy--Littlewood inequality on $\R^{N-1}$, and~\eqref{eq:tilt-ov},
\begin{align*}
\int_{K_0} |G(p) \cap \mathcal{B}_\lambda(p)|\,d\HH^{N-1}(p)
&\le 4 \int_{W \cap W_{\mathrm{BF}}} \LL^{N-1}\big(\{x' : M_{N-1}^{\mathrm{HL}}(g_w)(x') > \lambda\}\big)\,dw \\
&\le \frac{4 C_{\mathrm{HL}}(N)}{\lambda} |W| \gamma.
\end{align*}
\item Identically, using Markov's inequality and Weak-$(1,1)$ on $F_w$ with~\eqref{eq:Fw-L1},
\[
\int_{K_0} |G(p) \cap \mathcal{E}_\eps(p)|\,d\HH^{N-1}(p) \le \frac{4(1 + C_{\mathrm{HL}}(N))}{\eps} |W| \delta_\sigma.
\]
\end{enumerate}
Applying Markov's inequality to (a)--(c), combining with~\eqref{eq:shadow-gap} for $w = w_* \in W_{\mathrm{BF}}$ (giving $\LL^{N-1}(\pi_{w_*}(K_{\mathrm{unrect}})) = 0$ and $\LL^{N-1}(D_{1/2} \setminus \pi_{w_*}(K_{\mathrm{rect}})) \le \frac{4}{c_1}\delta_\sigma$) and $\HH^{N-1}(K_{\mathrm{rect}} \setminus K^{\hor}) \le \gamma$, and noting that the tangential Jacobian of $\pi_{w_*}$ on $K_{\mathrm{rect}}$ satisfies $|\nu_K \cdot (w_*, 1)| \le \sqrt{1 + |w_*|^2} \le 2$ (yielding a single factor $2$ by the area formula), we obtain
\begin{equation}\label{eq:proj-S}
\LL^{N-1}\big(D_{1/2} \setminus \pi_{w_*}(S)\big) \le \frac{4}{c_1}\delta_\sigma + 2\left[\gamma + \frac{8\gamma}{\theta_0} + \frac{4 C_{\mathrm{HL}}(N)\gamma}{\lambda\theta_0} + \frac{4(1 + C_{\mathrm{HL}}(N))\delta_\sigma}{\eps\theta_0}\right].
\end{equation}

\medskip\noindent\textbf{Step 4: Sheared Lipschitz rigidity of $S$.}
We claim that every pair of distinct points $p_1 = (y_1, z_1), p_2 = (y_2, z_2) \in S$ satisfies
\begin{equation}\label{eq:cone-lip}
|z_1 - z_2| \le \frac{4}{\rho_0} \big|\pi_{w_*}(p_1) - \pi_{w_*}(p_2)\big| = \frac{4}{\rho_0}\big|(y_1 - z_1 w_*) - (y_2 - z_2 w_*)\big|.
\end{equation}
Suppose for contradiction that~\eqref{eq:cone-lip} fails for some $p_1, p_2 \in S$. Relabeling if needed, $h := z_1 - z_2 > 0$ and $|y_1 - y_2 - h w_*| < \frac{\rho_0}{4} h$. Put $q_* := \frac{p_1 + p_2}{2} = (y_*, z_*)$, $r := \frac{\rho_0}{8} h$, and $B_0' := B(q_*, r)$. Since $|z_1|, |z_2| \le \eps_1$, we have $h \le 2\eps_1 < \sigma/2$ and $B_0' \subset \{|z| < \sigma/2\}$.

For every $q = (y, z) \in B_0'$, we have $z_1 - z = \frac{h}{2} + (z_* - z) \in [\frac{3}{8} h, \frac{5}{8} h]$ and $z - z_2 \in [\frac{3}{8} h, \frac{5}{8} h]$. Define
\[
w_1(q) := \frac{y_1 - y}{z_1 - z}, \qquad w_2(q) := \frac{y - y_2}{z - z_2}.
\]
Because $y_1 - y - (z_1 - z) w_* = \frac{1}{2}(y_1 - y_2 - h w_*) + (y_* - y) - (z_* - z) w_*$ and $|w_*| \le 1/5$,
\[
|w_1(q) - w_*| \le \frac{\frac{1}{8}\rho_0 h + \frac{1}{8}\rho_0 h + \frac{1}{40}\rho_0 h}{\frac{3}{8} h} = \frac{11}{15}\rho_0 < \rho_0,
\]
so $w_1(q) \in W$, and identically $w_2(q) \in W$ for all $q \in B_0'$.

For any measurable $A \subset W$, changing variables on $B_0'$ to $t = z_1 - z \in [\frac{3}{8} h, \frac{5}{8} h]$ and $w = w_1(q)$ (so $y = y_1 - t w$ and $dy\,dz = t^{N-1}\,dw\,dt$) yields
\[
\frac{\LL^N(\{q \in B_0' : w_1(q) \in A\})}{\LL^N(B_0')} \le \frac{\frac{1}{4} h \cdot (\frac{5}{8} h)^{N-1} |A|}{\omega_N (\frac{\rho_0}{8} h)^N} \le \frac{8^N \omega_{N-1}}{\omega_N \rho_0} \frac{|A|}{|W|}.
\]
Applying this to $A_1 := (W \setminus G(p_1)) \cup (G(p_1) \cap \mathcal{E}_\eps(p_1))$ (which satisfies $|A_1| < 2\theta_0 |W|$ as $p_1 \in S$) and symmetrically to $w_2$ and $A_2 := (W \setminus G(p_2)) \cup (G(p_2) \cap \mathcal{E}_\eps(p_2))$, our choice of $\theta_0$ in~\eqref{eq:params1} yields
\begin{equation}\label{eq:bad-rays}
\frac{\LL^N\big(\{q \in B_0' : w_1(q) \in A_1 \text{ or } w_2(q) \in A_2\}\big)}{\LL^N(B_0')} \le \frac{4}{1000}.
\end{equation}

Next, for each $q \in B_0'$, define $W_{\mathrm{good}}(q) := \{w \in W : N_w(\pi_w(q)) \le 1 \text{ and } F_w(\pi_w(q)) \le \sqrt{\eps}\}$. For every $q \in B_0'$ and $w \in W$,
\[
|\pi_w(q) - \pi_w(p_1)| \le |y - y_1 - (z - z_1) w_*| + |z - z_1||w - w_*| \le \left(\frac{1}{8} + \frac{1}{8} + \frac{1}{40}\right)\rho_0 h + \frac{5}{8}\rho_0 h = \frac{9}{10}\rho_0 h < h,
\]
so $\pi_w(B_0') \subset B^{N-1}(\pi_w(p_1), h) \subset D_{1 - 2\sigma}$ (since $|\pi_w(p_1)| + h < \frac{1}{2} + 3\eps_1 < 1 - 2\sigma$). Split $W$ into $W_{\mathrm{bad}}(p_1) := (W \setminus G(p_1)) \cup (G(p_1) \cap \mathcal{B}_\lambda(p_1)) \cup (G(p_1) \cap \mathcal{E}_\eps(p_1))$ (measure $< 3\theta_0 |W|$) and $W_{\mathrm{ok}}(p_1) := W \setminus W_{\mathrm{bad}}(p_1)$. For every $w \in W_{\mathrm{ok}}(p_1)$, each line $L_{x', w}$ meets $B_0'$ in a segment of vertical length at most $2r$, so Fubini, Markov, and~\eqref{eq:params1}--\eqref{eq:params2} give
\begin{align*}
\frac{\LL^N(\{q \in B_0' : N_w(\pi_w(q)) \ge 2\})}{\LL^N(B_0')} &\le \frac{2r}{\omega_N r^N} \int_{B^{N-1}(\pi_w(p_1), h)} g_w(x')\,dx' \\
&\le \frac{2\omega_{N-1} 8^{N-1}}{\omega_N \rho_0^{N-1}} M_{N-1}^{\mathrm{HL}}(g_w)(\pi_w(p_1)) \le \frac{1}{1000}, \\
\frac{\LL^N(\{q \in B_0' : F_w(\pi_w(q)) > \sqrt{\eps}\})}{\LL^N(B_0')} &\le \frac{2\omega_{N-1} 8^{N-1}}{\omega_N \rho_0^{N-1}} \frac{M_{N-1}^{\mathrm{HL}}(F_w)(\pi_w(p_1))}{\sqrt{\eps}} \\
&\le \frac{2\omega_{N-1} 8^{N-1}}{\omega_N \rho_0^{N-1}} \sqrt{\eps} \le \frac{1}{1000}.
\end{align*}
Averaging over $w \in W$ and applying Fubini yields $\fint_{B_0'} \frac{|W \setminus W_{\mathrm{good}}(q)|}{|W|}\,dq \le 3\theta_0 + \frac{2}{1000} < \frac{1}{100}$, so by Markov's inequality at least $90\%$ of points $q \in B_0'$ satisfy $|W_{\mathrm{good}}(q)| \ge \frac{9}{10}|W|$.

Combining this with~\eqref{eq:bad-rays} and $\LL^N(K) = 0$, there exists $q \in B_0' \setminus K$ satisfying simultaneously:
\begin{itemize}
\item $w_1 := w_1(q) \in G(p_1) \setminus \mathcal{E}_\eps(p_1)$: since $L_{\pi_{w_1}(p_1), w_1} \cap K = \{p_1\}$ and $z(q) < z_1$, the downward segment from $q$ to $T^-_\sigma$ avoids $K$, so~\eqref{eq:ftc-down} gives $|\hat{v}(q) \cdot (w_1, 1)| \le 2 F_{w_1}(\pi_{w_1}(p_1)) \le 2\eps$;
\item $w_2 := w_2(q) \in G(p_2) \setminus \mathcal{E}_\eps(p_2)$: since $L_{\pi_{w_2}(p_2), w_2} \cap K = \{p_2\}$ and $z(q) > z_2$, the upward segment from $q$ to $T^+_\sigma$ avoids $K$, so~\eqref{eq:ftc-up} gives $|(\hat{v}(q) - a^+(q)) \cdot (w_2, 1)| \le 2 F_{w_2}(\pi_{w_2}(p_2)) \le 2\eps$;
\item $|W_{\mathrm{good}}(q)| \ge \frac{9}{10}|W|$: for every $w \in W_{\mathrm{good}}(q)$, $L_{\pi_w(q), w}$ meets $K$ in at most one point and $q \notin K$, so at least one of the upward segment to $T^+_\sigma$ or the downward segment to $T^-_\sigma$ avoids $K$. Partitioning $W_{\mathrm{good}}(q) = W^+(q) \cup W^-(q)$ accordingly (both sets are measurable since $K$ is closed and $[0, \sigma \mp z(q)]$ are compact), \eqref{eq:ftc-up}--\eqref{eq:ftc-down} give
\[
\big|(\hat{v}(q) - a^+(q)) \cdot (w, 1)\big| \le 2\sqrt{\eps} \quad \forall w \in W^+(q), \qquad \big|\hat{v}(q) \cdot (w, 1)\big| \le 2\sqrt{\eps} \quad \forall w \in W^-(q).
\]
\end{itemize}
Since $|W^+(q)| + |W^-(q)| \ge \frac{9}{10}|W|$, at least one of $W^+(q), W^-(q)$ has measure $\ge \frac{9}{20}|W| > \frac{1}{4}|W|$. Noting that $\sqrt{\eps} \le \lambda < \frac{1}{1000}$ implies $2\eps < \sqrt{\eps}$:
\begin{itemize}
\item If $|W^-(q)| \ge \frac{9}{20}|W|$, Lemma~\ref{lem:affine-ac} applied to $L_-(w) := \hat{v}(q)\cdot(w, 1)$ gives $|\hat{v}(q)\cdot(w_2, 1)| \le 2(1 + 2 C_{\mathrm{ac}}(N))\sqrt{\eps}$. Together with $|(\hat{v}(q) - a^+(q))\cdot(w_2, 1)| \le 2\eps$ and~\eqref{eq:good-cone},
\[
c_1 \le |a^+(q)\cdot(w_2, 1)| \le \big(2 + 4 C_{\mathrm{ac}}(N)\big)\sqrt{\eps} + 2\eps < \big(3 + 4 C_{\mathrm{ac}}(N)\big)\sqrt{\eps} \le \frac{c_1}{10},
\]
a contradiction.
\item If $|W^+(q)| \ge \frac{9}{20}|W|$, Lemma~\ref{lem:affine-ac} applied to $L_+(w) := (\hat{v}(q) - a^+(q))\cdot(w, 1)$ together with $|\hat{v}(q)\cdot(w_1, 1)| \le 2\eps$ yields the identical contradiction $c_1 < c_1/10$.
\end{itemize}
Hence~\eqref{eq:cone-lip} holds for all $p_1, p_2 \in S$.

\medskip\noindent\textbf{Step 5: Sheared McShane--Kirszbraun extension.}
By~\eqref{eq:cone-lip}, the image of $S$ under the unimodular shear $\Psi(y, z) := (y - z w_*, z)$ is the graph of a $(4/\rho_0)$-Lipschitz function $\phi_0 : \pi_{w_*}(S) \to [-\eps_1, \eps_1]$ (note $4/\rho_0 = 800$). By the McShane--Kirszbraun theorem (clamping values to $[-\eps_1, \eps_1]$), extend $\phi_0$ to an $800$-Lipschitz function $\phi : \overline{D_{1/2}} \to [-\eps_1, \eps_1]$ and set $\Gamma := \Psi^{-1}(\{(\tilde{y}, \phi(\tilde{y})) : \tilde{y} \in \overline{D_{1/2}}\})$.

For every $(y, z) \in \overline{B_{7/16}}$, $|y - z w_*| \le \sqrt{1 + |w_*|^2} \cdot \frac{7}{16} \le \frac{\sqrt{26}}{5}\cdot\frac{7}{16} < 0.45 < \frac{1}{2}$, so $\pi_{w_*}(\overline{B_{7/16}}) \Subset D_{1/2}$. Thus $(y, z) \mapsto z - \phi(y - z w_*)$ is continuous on $\overline{B_{7/16}}$, positive on $B_{7/16} \cap \{z > \eps_1\}$, negative on $B_{7/16} \cap \{z < -\eps_1\}$, and vanishes precisely on $\Gamma \cap \overline{B_{7/16}}$, proving separation. Moreover, the map $\tilde{y} \mapsto (\tilde{y} + \phi(\tilde{y}) w_*, \phi(\tilde{y}))$ has Lipschitz constant at most $1 + (1 + |w_*|)\frac{4}{\rho_0} \le \frac{6}{\rho_0}$ and sends $\pi_{w_*}(S)$ into $S \subset K$, so
\[
\HH^{N-1}(\Gamma \setminus K) \le \left(\frac{6}{\rho_0}\right)^{N-1} \LL^{N-1}\big(D_{1/2} \setminus \pi_{w_*}(S)\big).
\]
By~\eqref{eq:proj-S}, fixing $\sigma \in (0, 1/16)$ small enough first (depending only on $N, c_0, \theta$) and then choosing $\eps_0 \in (0, \sigma/4)$, $\eta_0 > 0$, and $\delta_0 > 0$ sufficiently small yields $\HH^{N-1}(\Gamma \setminus K) \le \theta$. Finally, since $\partial E^+ \cap B_{7/16} \subset \Gamma$ and $\Gamma$ is a Lipschitz image of $\overline{D_{1/2}}$ with $\HH^{N-1}(\Gamma) < \infty$, Federer's criterion~\cite[Proposition~3.62]{AFP00} implies that $E^+$ has finite perimeter in $B_{7/16}$ with $\partial^* E^+ \cap B_{7/16} \subset \Gamma$, yielding~\eqref{eq:local-sep-bound}.
\end{proof}

\section{Filling the Holes in All Dimensions}\label{sec:hole-filling}

We now prove the $N$-dimensional hole-filling theorem, replacing the argument of~\cite{FLS25reg}, which uses Friedrich's piecewise Korn inequality~\cite{Fri18}, by a self-contained Nitsche-type pointwise symmetric-gradient reflection (cf.~\cite{Nit81}), Chambolle--Crismale $GSBD^2$ compactness~\cite{CC21}, and Theorem~\ref{thm:local-sep}.

\begin{lemma}[Nitsche-type pointwise symmetric-gradient reflection, cf.~{\cite{Nit81}}]\label{lem:nitsche}
Let $D \subset \R^{N-1}$ be open, $a \in \R$, $h > 0$, and $u \in W^{1,2}(D \times (a, a + 2h); \R^N)$. Define $\tilde{u} : D \times (a - h, a) \to \R^N$ for $x' \in D$ and $y \in (0, h)$ by
\begin{align*}
\tilde{u}_j(x', a - y) &:= 3 u_j(x', a + y) - 2 u_j(x', a + 2y) \qquad (1 \le j \le N - 1), \\
\tilde{u}_N(x', a - y) &:= -3 u_N(x', a + y) + 4 u_N(x', a + 2y).
\end{align*}
Then $\tilde{u} \in W^{1,2}(D \times (a - h, a); \R^N)$, its trace at $x_N = a^-$ equals the trace of $u$ at $x_N = a^+$, and
\begin{equation}\label{eq:nitsche}
\int_{D \times (a - h, a)} |e(\tilde{u})|^2\,dx \le 82 \int_{D \times (a, a + 2h)} |e(u)|^2\,dx.
\end{equation}
\end{lemma}

\begin{proof}
At $y = 0^+$, $\tilde{u}_j(x', a^-) = (3 - 2)u_j(x', a^+) = u_j(x', a^+)$ ($j < N$) and $\tilde{u}_N(x', a^-) = (-3 + 4)u_N(x', a^+) = u_N(x', a^+)$, so the traces agree. Writing $x_+ := (x', a + y)$ and $x_{++} := (x', a + 2y)$, direct weak differentiation gives, for $1 \le i, j \le N - 1$,
\begin{align*}
e(\tilde{u})_{ij}(x', a - y) &= 3 e(u)_{ij}(x_+) - 2 e(u)_{ij}(x_{++}), \\
e(\tilde{u})_{iN}(x', a - y) &= -3 e(u)_{iN}(x_+) + 4 e(u)_{iN}(x_{++}), \\
e(\tilde{u})_{NN}(x', a - y) &= 3 e(u)_{NN}(x_+) - 8 e(u)_{NN}(x_{++}),
\end{align*}
since $\partial_i \tilde{u}_N = -3\partial_i u_N(x_+) + 4\partial_i u_N(x_{++})$ and $\partial_N \tilde{u}_i = -\partial_y \tilde{u}_i = -3\partial_N u_i(x_+) + 4\partial_N u_i(x_{++})$. Applying $(p + q)^2 \le 2p^2 + 2q^2$ componentwise gives $|e(\tilde{u})(x', a - y)|^2 \le 18 |e(u)(x_+)|^2 + 128 |e(u)(x_{++})|^2$ pointwise. Integrating over $y \in (0, h)$ and substituting $z = 2y$ in the second term gives
\begin{align*}
\int_0^h |e(\tilde{u})(x', a - y)|^2\,dy
&\le 18\int_0^h |e(u)(x', a + y)|^2\,dy + 64\int_0^{2h} |e(u)(x', a + z)|^2\,dz \\
&\le 82\int_0^{2h} |e(u)(x', a + z)|^2\,dz.
\end{align*}
Integrating over $x' \in D$ yields~\eqref{eq:nitsche}. Replacing $x_N$ by $-x_N$ gives the symmetric reflection across $x_N = -a$ from $D \times (-a - 2h, -a)$ to $D \times (-a, -a + h)$ with the identical constant $82$.
\end{proof}

We also record a standard norm-equivalence lemma on affine maps (used in Proposition~\ref{prop:hole-filling} and Section~\ref{sec:scaling}).

\begin{lemma}[Norm equivalence on affine maps]\label{lem:affine-norm}
For any affine map $a(x) = A x + b$ on $\R^N$ and any measurable $U \subset B(x_0, R)$ with $|U| \ge \vartheta |B(x_0, R)|$ ($\vartheta > 0$),
\[
\|a\|_{L^\infty(B(x_0, R))} \le c_{\mathrm{aff}}(N, \vartheta) R^{-N/2} \|a\|_{L^2(U)}, \qquad |A| \le c_{\mathrm{aff}}(N, \vartheta) R^{-1 - N/2} \|a\|_{L^2(U)}.
\]
\end{lemma}

\begin{proof}
Rescale to $B_1$ and argue by contradiction on the compact unit sphere $\{a : \|a\|_{L^\infty(B_1)} = 1\}$ of affine maps: if $\|a_j\|_{L^2(U_j)} \to 0$ with $U_j \subset B_1$ and $|U_j| \ge \vartheta |B_1|$, passing to a limit $a_j \to a_\infty \not\equiv 0$ uniformly on $\overline{B_1}$ contradicts $\LL^N(\{x \in B_1 : |a_\infty(x)| < \delta\}) \to 0$ as $\delta \to 0^+$ (since $\{a_\infty = 0\}$ is either empty or a proper affine subspace of $\R^N$, hence $\LL^N$-null).
\end{proof}

\begin{proposition}[Filling the holes in $\R^N$]\label{prop:hole-filling}
Let $N \ge 2$, $\gamma \in (0, 1]$, and $\kappa \in (0, 1]$. There exist $\eps_{\mathrm{hole}} = \eps_{\mathrm{hole}}(N, \gamma) \in (0, 1/100)$ and $\delta_{\mathrm{hole}} = \delta_{\mathrm{hole}}(N, \C, \kappa) \in (0, \eps_{\mathrm{Ahlf}}]$ such that for every Griffith local almost-minimizer $(u, K)$ with gauge $h$ in $\Omega \subset \R^N$ and every $x_0 \in K$, $r_0 > 0$ with $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and $\beta_K(x_0, r_0) \le \eps_{\mathrm{hole}}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $h(r_0) + J_u(x_0, r_0)^{-1} \le \delta_{\mathrm{hole}}$, then $\eta_K(x_0, r_0) \le \kappa$.
\item For every $b \in [\gamma, 1]$, $\eta_K(x_0, b r_0) \le C_{\mathrm{flat}, N} b^{1-N} \eta_K(x_0, r_0)$, where $C_{\mathrm{flat}, N} \ge 2$ depends only on $N$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(2) is an immediate special case of Lemma~\ref{lem:eta-scale} once $\eps_{\mathrm{hole}} \le \min(1/100, \gamma/8)$. We prove Part~(1) by contradiction in five steps.

\medskip\noindent\textbf{Step 1: Contradiction sequence, $L_k$-normalization, and Caccioppoli partition.}
Suppose Part~(1) fails for some $\kappa \in (0, 1]$. Rescaling each contradicting ball to $B_1$ and rotating by $Q_k \in O(N)$ so that the optimal hyperplane for $\beta_{K_k}(0, 1)$ is $\{x_N = 0\}$ (the rotated elasticity tensors $\C_k(\xi) := Q_k^T \C(Q_k \xi Q_k^T) Q_k$ preserve the ellipticity constants $c_0, C_0$), we obtain Griffith local almost-minimizers $(u_k, K_k)$ in $B_1$ with gauges $h_k$ such that
\begin{gather*}
0 \in K_k, \qquad \beta_k := \beta_{K_k}(0, 1) \le \eps_{\mathrm{hole}} \le \frac{1}{100}, \qquad h_k(1) \to 0, \\
J_k := J_{u_k}(0, 1) \to +\infty, \qquad \eta_{K_k}(0, 1) > \kappa.
\end{gather*}
For all large $k$ ($h_k(1) \le \eps_{\mathrm{Ahlf}}$), \eqref{eq:energy-ahlf}--\eqref{eq:lower-ahlf} hold uniformly. Let $a_k^\pm$ be the mean rigid motions of $u_k$ on $D^\pm_{\beta_k}$, and define
\[
L_k := \|a_k^+ - a_k^-\|_{L^2(D^+_{1/4})}, \qquad v_k := \frac{u_k - a_k^-}{L_k} \in LD(B_1 \setminus K_k).
\]
By Lemma~\ref{lem:affine-norm}, $L_k \ge c_N \|a_k^+ - a_k^-\|_{L^\infty(B_1)} \ge c_N J_k \to +\infty$. Hence $\|e(v_k)\|_{L^2(B_1 \setminus K_k)} \le L_k^{-1} \bar{C}_{\mathrm{Ahlf}}^{1/2} \to 0$. By Korn--Poincar\'e on $D^\pm_{\beta_k} \supset D^\pm_{\eps_{\mathrm{hole}}}$, we have $v_k \to 0$ strongly in $H^1(D^-_{\eps_{\mathrm{hole}}})$, and along a subsequence $(a_k^+ - a_k^-)/L_k \to a_\infty$ uniformly on $\overline{B_1}$ to a nonzero rigid motion $a_\infty$ with $\|a_\infty\|_{L^2(D^+_{1/4})} = 1$, so $v_k \to a_\infty$ strongly in $H^1(D^+_{\eps_{\mathrm{hole}}})$.

Passing to a further subsequence:
\begin{itemize}
\item $K_k \to K_\infty$ in local Hausdorff distance in $B_1$, with $K_\infty \subset \{|x_N| \le \eps_{\mathrm{hole}}\}$ relatively closed in $B_1$;
\item $\nu_k := \HH^{N-1}\llcorner (K_k \cap B_1) \rightharpoonup^* \nu_\infty$ and $\mu_k := |e(u_k)|^2 \LL^N \llcorner (B_1 \setminus K_k) \rightharpoonup^* \mu_\infty$ as finite Radon measures on $B_1$ (with $\mu_\infty(B_1) \le \bar{C}_{\mathrm{Ahlf}}$);
\item Note that $v_k \in GSBD^2(B_1)$ with $e(v_k) = L_k^{-1} e(u_k)$ a.e.\ on $B_1 \setminus K_k$ and $\HH^{N-1}(J_{v_k} \setminus K_k) = 0$ without assuming rectifiability of $K_k$: by the Eilenberg inequality~\cite[Theorem~7.7]{Mat95}, for every unit $\xi \in S^{N-1}$ and every Borel set $B \subset B_1$, $\int_{\xi^\perp} \HH^0(K_k \cap B \cap (y + \R\xi))\,dy \le \HH^{N-1}(K_k \cap B) < \infty$. Hence $\HH^{N-1}$-a.e.\ line slice $y + \R\xi$ meets $K_k$ finitely often; on each of the finitely many intervening open intervals, the 1D slice $(v_k \cdot \xi)(y + t\xi)$ lies in $W^{1,2}_{\mathrm{loc}}$ with derivative bounded in $L^1$ by $|e(v_k)|$ (hence finite one-sided limits at the endpoints). Thus for every Borel $B \subset B_1$ and every $1$-Lipschitz $\tau \in C^1(\R)$ with $|\tau| \le 1$, the slice variation satisfies $\int_{\xi^\perp} |D(\tau(v_k \cdot \xi))|(B_y^\xi)\,dy \le \int_{B \setminus K_k} |e(v_k)|\,dx + 2\HH^{N-1}(K_k \cap B)$, giving a single finite Radon controlling measure independent of $\xi$ and $\tau$. By~\cite[Definitions~4.1 \& 4.2]{DM13}, $v_k \in GSBD^2(B_1)$ with $J_{v_k} \subset K_k$ up to an $\HH^{N-1}$-null set. By Chambolle--Crismale $GSBD^2$ compactness~\cite[Theorem~1.1]{CC21} (applied globally and localized to any open $U \subset B_1$ along a $\liminf$-realizing subsequence on $U$), there exist a set of finite perimeter $A_\infty \subset B_1$ and $v_\infty \in GSBD^2(B_1)$ with $v_\infty = 0$ on $A_\infty$ such that $|v_k| \to \infty$ a.e.\ on $A_\infty$, $v_k \to v_\infty$ a.e.\ on $B_1 \setminus A_\infty$, $e(v_\infty) = 0$ a.e., and for every open $U \subset B_1$,
\begin{equation}\label{eq:cc-lsc}
\HH^{N-1}\big((J_{v_\infty} \cup \partial^* A_\infty) \cap U\big) \le \liminf_{k \to \infty} \HH^{N-1}(K_k \cap U).
\end{equation}
\end{itemize}
By~\eqref{eq:lower-ahlf} and Hausdorff convergence $K_k \to K_\infty$, the Radon measure $\nu_\infty$ satisfies $\spt(\nu_\infty) = K_\infty$ and two-sided Ahlfors bounds $2^{1-N} C_{\mathrm{Ahlf}}^{-1} r^{N-1} \le \nu_\infty(B(x, r)) \le 2^{N-1} C_{\mathrm{Ahlf}} r^{N-1}$ for all $x \in K_\infty$ and $B(x, 2r) \subset B_1$; in particular $\HH^{N-1}(K_\infty \cap B_1) < \infty$.

Let $(U_m)_{m \ge 1}$ be the at most countable connected components of $B_1 \setminus K_\infty$. On every connected open Lipschitz domain $V \Subset U_m$, $V \cap K_k = \emptyset$ for large $k$ and $\|e(v_k)\|_{L^2(V)} \to 0$, so Korn--Poincar\'e on a connected Lipschitz exhaustion of $U_m$ implies that either $U_m \subset A_\infty$ a.e., or $v_k \to a_m$ in $H^1_{\mathrm{loc}}(U_m)$ for a unique rigid motion $a_m$ (so $v_\infty = a_m$ a.e.\ on $U_m$). Since $\partial U_m \cap B_1 \subset K_\infty$ and $\HH^{N-1}(K_\infty) < \infty$, Federer's criterion~\cite[Proposition~3.62]{AFP00} implies that each $U_m$ has finite perimeter in $B_1$ with $\partial^* U_m \cap B_1 \subset K_\infty$; because every point of $\partial^* U_m$ has Lebesgue density $1/2$ for $U_m$, each $x \in K_\infty$ belongs to $\partial^* U_m$ for at most two indices $m$, whence $\sum_m P(U_m; B_1) \le 2\HH^{N-1}(K_\infty) < \infty$. Thus $(U_m)_{m \ge 1}$ is a Caccioppoli partition of $B_1$.

Set $P_+ := \bigcup\{U_m : v_\infty = a_\infty \text{ a.e.\ on } U_m\}$ and $\Sigma_\infty := \partial^* P_+ \cap B_1 \subset K_\infty$. Then $D^+_{\eps_{\mathrm{hole}}} \subset P_+ \subset B_1 \setminus D^-_{\eps_{\mathrm{hole}}}$. By~\cite[Theorem~4.17]{AFP00}, $\HH^{N-1}$-a.e.\ $x \in \Sigma_\infty$ lies in $\partial^* U_m \cap \partial^* U_\ell$ for unique indices with $U_m \subset P_+$ and $U_\ell \cap P_+ = \emptyset$. Either $U_\ell \subset A_\infty$ (so $x \in \partial^* A_\infty$), or $v_\infty = a_\ell \ne a_\infty$ on $U_\ell$. Since any nonzero skew-symmetric matrix has even rank $\ge 2$, for each $\ell$ with $a_\ell \ne a_\infty$ the zero set $Z(a_\infty - a_\ell) := \{y \in \R^N : a_\infty(y) = a_\ell(y)\}$ is either empty or an affine subspace of dimension at most $N - 2$, so $\HH^{N-1}(\bigcup_{\ell : a_\ell \ne a_\infty} Z(a_\infty - a_\ell)) = 0$. Hence $\HH^{N-1}$-a.e.\ $x \in \Sigma_\infty$ belongs to $J_{v_\infty} \cup \partial^* A_\infty$. By~\eqref{eq:cc-lsc}, for every open $U \Subset B_1$ (so $\overline{U} \subset B_1$ is compact),
\begin{equation}\label{eq:sigma-lsc}
\HH^{N-1}(\Sigma_\infty \cap U) \le \liminf_{k \to \infty} \nu_k(U) \le \nu_\infty(\overline{U}),
\end{equation}
and therefore (by inner regularity on $B_1$) $\HH^{N-1}\llcorner \Sigma_\infty \le \nu_\infty$.

\medskip\noindent\textbf{Step 2: Exact multiplicity-one convergence and vanishing flatness on $\Sigma_\infty$.}
Write the Radon--Nikodym decomposition $\nu_\infty = \vartheta\,\HH^{N-1}\llcorner \Sigma_\infty + \nu_\infty^\perp$, where $1 \le \vartheta \le 2^{N-1} C_{\mathrm{Ahlf}} / \omega_{N-1}$ a.e.\ on $\Sigma_\infty$. Since $\Sigma_\infty \subset K_\infty$, the finite measure $\tilde{\mu}_\infty := \mu_\infty \llcorner (B_1 \setminus K_\infty)$ and $\nu_\infty^\perp$ are both mutually singular with $\HH^{N-1}\llcorner \Sigma_\infty$. By rectifiability of $\Sigma_\infty$ and Besicovitch differentiation~\cite[Theorem~2.22]{AFP00}, for $\HH^{N-1}$-a.e.\ $x_0 \in \Sigma_\infty$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Sigma_\infty$ has approximate tangent hyperplane $H_{x_0} = x_0 + \nu_{x_0}^\perp$ (with $\nu_{x_0}$ pointing into $P_+$) and $\lim_{r \to 0} \frac{\HH^{N-1}(\Sigma_\infty \cap B(x_0, r))}{\omega_{N-1} r^{N-1}} = 1$;
\item $\lim_{r \to 0} \frac{\nu_\infty(B(x_0, r))}{\omega_{N-1} r^{N-1}} = \vartheta(x_0)$ and $\lim_{r \to 0} r^{1-N} \nu_\infty^\perp(B(x_0, r)) = 0$;
\item $\lim_{r \to 0} r^{1-N} \mu_\infty(B(x_0, r) \setminus K_\infty) = 0$.
\end{enumerate}

First, we show that $K_\infty$ is asymptotically flat around the actual tangent hyperplane $H_{x_0}$, i.e., $r^{-1} \sup_{y \in K_\infty \cap B(x_0, r)} |(y - x_0)\cdot \nu_{x_0}| \to 0$ as $r \to 0^+$ (in particular $\lim_{r \to 0} \beta_{K_\infty}(x_0, r) = 0$). Fix $\eps \in (0, 1/4)$. By (i)--(ii) and boundedness of $\vartheta$, $\nu_\infty(B(x_0, 2r) \cap \{|(x - x_0)\cdot\nu_{x_0}| > \frac{1}{2}\eps r\}) = o(r^{N-1})$. If there existed $y \in K_\infty \cap B(x_0, r)$ with $|(y - x_0)\cdot\nu_{x_0}| > \eps r$, then $B(y, \frac{1}{2}\eps r) \subset B(x_0, 2r) \cap \{|(x - x_0)\cdot\nu_{x_0}| > \frac{1}{2}\eps r\}$ would give $\nu_\infty(B(x_0, 2r) \cap \{|(x - x_0)\cdot\nu_{x_0}| > \frac{1}{2}\eps r\}) \ge 2^{1-N} C_{\mathrm{Ahlf}}^{-1}(\frac{1}{2}\eps r)^{N-1}$, contradicting $o(r^{N-1})$ for small $r$.

Second, we show $\vartheta(x_0) = 1$. Fix $\eps \in (0, 1/30)$ and choose coordinates with $x_0 = 0$ and $\nu_{x_0} = e_N$ (so $H_{x_0} = \{x_N = 0\}$). For small $r > 0$ with $B(0, 2r) \Subset B_1$, applying the tangent-slab flatness just proved on $B(0, \frac{5}{4} r)$ gives $K_\infty \cap \overline{B(0, r)} \subset \{|x_N| < \frac{1}{4}\eps r'\}$, where $r' := (1 - 10\eps) r$. Set $Q_\eps := D_{r'} \times (-\eps r', \eps r')$ and $S_\eps := \overline{D_{r'}} \times ([-3\eps r', -\eps r'] \cup [\eps r', 3\eps r'])$. Since $(1 - 10\eps)^2(1 + 9\eps^2) < 1$, we have $Q_\eps \cup S_\eps \Subset B(0, r)$, and $S_\eps \subset B(0, r) \setminus K_\infty$. By local Hausdorff convergence $K_k \to K_\infty$ in $B_1$ (every convergent sequence of points of $K_k \cap \overline{B(0, r)}$ limits into $K_\infty \cap \overline{B(0, r)} \subset \{|x_N| < \frac{1}{4}\eps r'\}$), for all sufficiently large $k$ we have $K_k \cap \overline{B(0, r)} \subset \{|x_N| < \frac{1}{2}\eps r'\}$, so $K_k \cap S_\eps = \emptyset$ and $K_k \cap B(0, (1 - 11\eps) r) \subset K_k \cap Q_\eps$.

Define a competitor $(\tilde{u}_k, \tilde{K}_k)$ in $B(0, r)$ by setting
\[
\tilde{K}_k := (K_k \setminus Q_\eps) \cup (\overline{D_{r'}} \times \{0\}) \cup (\partial D_{r'} \times [-\eps r', \eps r']),
\]
$\tilde{u}_k := u_k$ on $B_1 \setminus (Q_\eps \cup \tilde{K}_k)$, and defining $\tilde{u}_k$ on $D_{r'} \times (0, \eps r')$ and $D_{r'} \times (-\eps r', 0)$ by the Nitsche-type two-term reflection (Lemma~\ref{lem:nitsche}) across $x_N = \pm \eps r'$ from the crack-free slabs $D_{r'} \times (\eps r', 3\eps r')$ and $D_{r'} \times (-3\eps r', -\eps r')$. By Lemma~\ref{lem:nitsche}, $\tilde{u}_k \in W^{1,2}_{\mathrm{loc}}(B_1 \setminus \tilde{K}_k; \R^N)$, so almost-minimality~\eqref{eq:almost-min} yields
\[
\HH^{N-1}(K_k \cap Q_\eps) \le 82 C_0 \int_{S_\eps} |e(u_k)|^2\,dx + \big(1 + 2(N - 1)\eps\big)\omega_{N-1}(r')^{N-1} + h_k(r) r^{N-1}.
\]
Letting $k \to \infty$ (using weak* l.s.c.\ on $B(0, (1 - 11\eps)r)$, weak* u.s.c.\ on the compact set $S_\eps \subset B(0, r) \setminus K_\infty$, and $h_k(r) \to 0$) gives
\[
\nu_\infty\big(B(0, (1 - 11\eps) r)\big) \le 82 C_0 \mu_\infty(B(0, r) \setminus K_\infty) + \big(1 + 2(N - 1)\eps\big)\omega_{N-1} r^{N-1}.
\]
Dividing by $\omega_{N-1} r^{N-1}$, letting $r \to 0^+$ via (ii)--(iii), and then sending $\eps \to 0^+$ yields $\vartheta(x_0) \le 1$, hence $\vartheta(x_0) = 1$.

\medskip\noindent\textbf{Step 3: Uniform parameters, single Vitali cover, and unified renormalization.}
Set $C_N^{\mathrm{flat}} := 1 + 12 \cdot 16^{N-1}$ (bounding $C_{\mathrm{cone}}(N, 1/4, 1/2)$ in Lemma~\ref{lem:radial-flat} for $\beta \le 1/8$) and $C_{\mathrm{vit}}(N) := 2(16/7)^{N-1}\omega_{N-1}^{-1}$. Consider the unit sphere of affine rigid motions $\mathcal{A}_1 := \{a(x) = A x + b : A \in \R^{N \times N}_{\skewm},\, \|a\|_{L^2(B_1)} = 1\}$. By Lemma~\ref{lem:affine-norm} (with $U = B_1$), there is a uniform constant $L_a(N) > 0$ such that $|\nabla a| = |A| \le L_a(N)$ for all $a \in \mathcal{A}_1$. To avoid screw-motion degenerations in dimensions $N \ge 3$ (where $a$ has no zeros yet attains arbitrarily small values), we bound $|a(y, 0)|$ explicitly away from a single hyperplane $Z_a \subset \R^{N-1}$: write $A = \begin{pmatrix} A' & v \\ -v^T & 0 \end{pmatrix}$ and $A_0 := \begin{pmatrix} A' \\ -v^T \end{pmatrix} : \R^{N-1} \to \R^N$ so that $a(y, 0) = A_0 y + b$. By skew-symmetry, $|A|^2 = |A'|^2 + 2|v|^2 \le 2|A_0|^2$, while $1 = \|a\|_{L^2(B_1)} \le \sqrt{\omega_N}(|A| + |b|)$.
\begin{itemize}
\item If $|A| \le \frac{1}{4\sqrt{\omega_N}}$, then $|b| \ge \frac{3}{4\sqrt{\omega_N}}$, so $|a(y, 0)| \ge |b| - |A||y| \ge \frac{1}{2\sqrt{\omega_N}}$ for every $y \in D_{1/2}$; set $Z_a := \emptyset$.
\item If $|A| > \frac{1}{4\sqrt{\omega_N}}$, then $\sigma_1 := \|A_0\|_{\mathrm{op}} \ge \frac{|A_0|}{\sqrt{N-1}} > \frac{1}{4\sqrt{2(N-1)\omega_N}} =: \sigma_*(N)$. Let $e \in S^{N-2}$ attain $|A_0 e| = \sigma_1$ (so $A_0^T A_0 e = \sigma_1^2 e$) and put $u := \sigma_1^{-1} A_0 e \in S^{N-1}$. Then $A_0^T u = \sigma_1 e$, so for every $y \in \R^{N-1}$,
\[
|a(y, 0)| \ge |a(y, 0) \cdot u| = |\sigma_1 (y \cdot e) + b \cdot u| = \sigma_1 \dist(y, H_a),
\]
where $H_a := \{y \in \R^{N-1} : y \cdot e + \frac{b \cdot u}{\sigma_1} = 0\}$ is a hyperplane in $\R^{N-1}$; set $Z_a := H_a$.
\end{itemize}
With $N_t(Z) := \{y \in \R^{N-1} : \dist(y, Z) < t\}$ (and $N_t(\emptyset) := \emptyset$, $\omega_0 := 1$), every $a \in \mathcal{A}_1$ and every $\delta \in (0, 1/32)$ satisfy $\HH^{N-1}(D_{7/16} \cap N_{2\delta}(Z_a)) \le 4\omega_{N-2}\delta$ and $|a(y, 0)| \ge c_1(\delta, N) := \min\!\left(\frac{1}{2\sqrt{\omega_N}},\, \sigma_*(N)\delta\right) > 0$ for all $y \in D_{1/2} \setminus N_\delta(Z_a)$.

Before we choose a cover, we fix the parameters in the following order:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Choose $\delta = \delta(\kappa, N, C_{\mathrm{Ahlf}}) \in (0, 1/32)$ so small that
\[
4\omega_{N-2}\delta \le \frac{\kappa}{100 C_N^{\mathrm{flat}} C_{\mathrm{vit}}(N) C_{\mathrm{Ahlf}}},
\]
whence $\HH^{N-1}(D_{7/16} \cap N_{2\delta}(Z_a)) \le \frac{\kappa}{100 C_N^{\mathrm{flat}} C_{\mathrm{vit}}(N) C_{\mathrm{Ahlf}}}$ for every $a \in \mathcal{A}_1$.
\item Set $c_1 = c_1(\delta, N) := \min\!\left(\frac{1}{2\sqrt{\omega_N}},\, \sigma_*(N)\delta\right) > 0$, so $|a(y, 0)| \ge c_1$ for all $a \in \mathcal{A}_1$ and $y \in D_{1/2} \setminus N_\delta(Z_a)$.
\item Set $\rho_1 := \min\!\left(\frac{1}{4}, \frac{c_1(\delta, N)}{200 L_a(N)}\right)$ and cube side length $s := \min\!\left(\frac{\rho_1}{4\sqrt{N}}, \frac{\delta}{2\sqrt{N}}\right)$. Let $L_{\max} \le C_N s^{-(N-1)}$ bound the number of cubes in a standard grid of side $s$ intersecting $D_{7/16}$.
\item Apply Theorem~\ref{thm:local-sep} with parameters $(c_1(\delta, N), \theta_*)$, where
\[
\theta_* := \frac{\kappa}{100 C_N^{\mathrm{flat}} C_{\mathrm{vit}}(N) C_{\mathrm{Ahlf}} L_{\max} \rho_1^{N-1}},
\]
to obtain thresholds $\eps_*, \eta_*, \delta_* > 0$.
\item Fix
\[
\eps_{\mathrm{flat}} := \frac{1}{10}\min\!\left(\eps_* \rho_1,\; \frac{\eta_* \rho_1^{N-1}}{8(N - 1)},\; \frac{\kappa s}{100 C_N^{\mathrm{flat}} C_N' C_{\mathrm{vit}}(N) C_{\mathrm{Ahlf}}}\right), \qquad \eta_{\mathrm{flat}} := \frac{1}{2}\eta_* \rho_1^{N-1},
\]
where $C_N'$ is a dimensional constant bounding the cube-wall and equatorial-belt area factors below.
\end{enumerate}

By Steps 1--2 and Vitali's covering theorem for $\HH^{N-1}\llcorner \Sigma_\infty$, extract finitely many balls $B_i = B(x_i, r_i)$ ($i = 1, \dots, M$, $r_i \in (0, 1/100)$) centered at typical two-phase points $x_i \in \Sigma_\infty \cap \partial^* U_{m_i} \cap \partial^* U_{\ell_i}$ (with $U_{m_i} \subset P_+$, $U_{\ell_i} \cap P_+ = \emptyset$, and approximate unit normal $\nu_i$ pointing into $P_+$) with $B(x_i, 2 r_i) \Subset B_1$ and $\nu_\infty(\partial B_i) = 0$, whose shrunk balls $B_i' := B(x_i, \frac{7}{16} r_i) \Subset B_1 \setminus (D^+_{1/8} \cup D^-_{1/8})$ are pairwise disjoint, with $\HH^{N-1}(\Sigma_\infty \cap B_i') \ge \frac{1}{2}\omega_{N-1}(\frac{7}{16} r_i)^{N-1}$, such that
\begin{equation}\label{eq:vitali-sum}
\HH^{N-1}\!\left(\Sigma_\infty \setminus \bigcup_{i=1}^M B_i'\right) \le \frac{\kappa}{20 C_N^{\mathrm{flat}}}, \qquad \sum_{i=1}^M r_i^{N-1} \le C_{\mathrm{vit}}(N)\HH^{N-1}(\Sigma_\infty) \le C_{\mathrm{vit}}(N) C_{\mathrm{Ahlf}},
\end{equation}
and on each $B_i$: $K_\infty \cap \overline{B(x_i, 2 r_i)} \subset \{|(x - x_i)\cdot \nu_i| < \frac{1}{2}\eps_{\mathrm{flat}} r_i\}$ (using the tangent-slab flatness from Step~2 at a slightly enlarged scale), the two-phase blow-up densities of $P_+$ and $U_{\ell_i}$ on the upper and lower half-balls at $x_i$ converge to $1$ (so by connectedness of the crack-free caps, $B_i^+ := B(x_i, \frac{7}{8} r_i) \cap \{(x - x_i)\cdot\nu_i > 2\eps_{\mathrm{flat}} r_i\} \subset P_+$ and $B_i^- := B(x_i, \frac{7}{8} r_i) \cap \{(x - x_i)\cdot\nu_i < -2\eps_{\mathrm{flat}} r_i\} \subset U_{\ell_i}$), and $\nu_\infty(B_i) \le (1 + \frac{1}{2}\eta_{\mathrm{flat}})\omega_{N-1} r_i^{N-1}$.

Fix $i \in \{1, \dots, M\}$, rotate and translate so $x_i = 0$ and $\nu_i = e_N$, and rescale $B_i$ to $B_1$. For all sufficiently large $k$, $K_k \cap B_1 \subset \{|z| \le \eps_{\mathrm{flat}}\}$, $\HH^{N-1}(K_k \cap B_1) \le (1 + \eta_{\mathrm{flat}})\omega_{N-1}$, and the compactly contained caps $B_{7/8}^\pm := B_{7/8} \cap \{\pm z > 2\eps_{\mathrm{flat}}\} \Subset B_1 \setminus K_\infty$ are crack-free Lipschitz domains disjoint from $K_k$. On $B_{7/8}^+$, $v_k \to a_\infty$ in $H^1(B_{7/8}^+)$. On $B_{7/8}^-$, Korn's inequality provides rigid motions $a_{i,k}^-$ with $\|v_k - a_{i,k}^-\|_{H^1(B_{7/8}^-)} \le C_N \|e(v_k)\|_{L^2(B_{7/8}^-)} \to 0$. Since $x_i \in \partial^* P_+$, $\liminf_k \|a_\infty - a_{i,k}^-\|_{L^2(B_1)} > 0$ (both when $U_{\ell_i} \not\subset A_\infty$ and when $U_{\ell_i} \subset A_\infty$, in which case $\|a_{i,k}^-\|_{L^2(B_1)} \to \infty$). Setting
\[
\tilde{v}_{i,k} := \frac{v_k - a_{i,k}^-}{\|a_\infty - a_{i,k}^-\|_{L^2(B_1)}}
\]
and passing to a single subsequence in $k$ across the finitely many $i = 1, \dots, M$, we obtain rigid motions $\tilde{a}_i^+ \in \mathcal{A}_1$ ($\|\tilde{a}_i^+\|_{L^2(B_1)} = 1$) such that simultaneously for all $i = 1, \dots, M$,
\[
\|e(\tilde{v}_{i,k})\|_{L^2(B_1 \setminus K_k)} \to 0, \qquad \|\tilde{v}_{i,k} - \tilde{a}_i^+\|_{H^1(B_{7/8}^+)} \to 0, \qquad \|\tilde{v}_{i,k}\|_{H^1(B_{7/8}^-)} \to 0.
\]

\medskip\noindent\textbf{Step 4: Cube tiling, local multiplicity-one transfer, and application of Theorem~\ref{thm:local-sep}.}
Still in the rescaled unit ball $B_1$ corresponding to $B_i$, tile $\R^{N-1}$ by the standard cubic grid of side length $s = \min(\frac{\rho_1}{4\sqrt{N}}, \frac{\delta}{2\sqrt{N}})$, and let $\mathcal{Q}_i = \{Q_{i,m}\}_{m=1}^{L_i}$ ($L_i \le L_{\max}$) be the open grid cubes that intersect $D_{7/16}$ and are \emph{disjoint} from $N_\delta(Z_{\tilde{a}_i^+})$. Every $Q_{i,m} \in \mathcal{Q}_i$ has center $y_{i,m} \in D_{1/2} \setminus N_\delta(Z_{\tilde{a}_i^+})$, so the ball $B_{i,m} := B((y_{i,m}, 0), \rho_1)$ satisfies $B_{i,m} \subset B_{3/4} \Subset B_{7/8}$ (since $|y_{i,m}| + \rho_1 \le \frac{1}{2} + \frac{1}{4} = \frac{3}{4}$). Then:
\begin{itemize}
\item $|\tilde{a}_i^+(y_{i,m}, 0)| \ge c_1(\delta, N)$ and $|\tilde{a}_i^+(x) - \tilde{a}_i^+(y_{i,m}, 0)| \le L_a(N) \rho_1 \le \frac{c_1(\delta, N)}{200}$ on $B_{i,m}$;
\item $B_{i,m} \cap \{\pm z > 2\eps_{\mathrm{flat}}\} \subset B_{7/8}^\pm$, so the $L^2$-cap convergence of $\tilde{v}_{i,k}$ carries over to $B_{i,m}$;
\item On the open complement $U_{i,m} := B_1 \setminus \overline{B_{i,m}}$, for $\LL^{N-1}$-a.e.\ $y \in D_{1 - 4\eps_{\mathrm{flat}}} \setminus \overline{D(y_{i,m}, \rho_1)}$ the vertical segment $\{y\} \times [-2.5\eps_{\mathrm{flat}}, 2.5\eps_{\mathrm{flat}}] \subset U_{i,m}$ (since $(1 - 4\eps_{\mathrm{flat}})^2 + (2.5\eps_{\mathrm{flat}})^2 < 1$) joins $B_1 \cap \{z < -2\eps_{\mathrm{flat}}\} \subset B_1 \setminus P_+$ to $B_1 \cap \{z > 2\eps_{\mathrm{flat}}\} \subset P_+$, hence meets $\Sigma_\infty \cap U_{i,m}$. By 1D $BV$ slicing and~\eqref{eq:sigma-lsc} (applied to open $U \Subset U_{i,m}$),
\[
\liminf_{k \to \infty} \HH^{N-1}(K_k \cap U_{i,m}) \ge \HH^{N-1}(\Sigma_\infty \cap U_{i,m}) \ge \omega_{N-1}\big((1 - 4\eps_{\mathrm{flat}})^{N-1} - \rho_1^{N-1}\big).
\]
Subtracting from $\limsup_k \HH^{N-1}(K_k \cap B_1) \le (1 + \eta_{\mathrm{flat}})\omega_{N-1}$ and using our choice of $\eps_{\mathrm{flat}}, \eta_{\mathrm{flat}}$ gives
\[
\limsup_{k \to \infty} \rho_1^{1-N} \HH^{N-1}(K_k \cap B_{i,m}) \le \omega_{N-1}\left(1 + \frac{4(N-1)\eps_{\mathrm{flat}} + \eta_{\mathrm{flat}}}{\rho_1^{N-1}}\right) \le (1 + \eta_*)\omega_{N-1}.
\]
\end{itemize}
Therefore, for all sufficiently large $k$, every rescaled ball $B_{i,m}$ satisfies all hypotheses of Theorem~\ref{thm:local-sep} (with flatness $\eps_{\mathrm{flat}}/\rho_1 \le \eps_*$), yielding a closed sheared Lipschitz graph $\Gamma_{i,m} \subset \{|z| \le \eps_{\mathrm{flat}}\}$ and epigraph $E_{i,m}^+$ on $B((y_{i,m}, 0), \frac{7}{16}\rho_1)$ with $P(E_{i,m}^+; B((y_{i,m}, 0), \frac{7}{16}\rho_1) \setminus K_k) \le \HH^{N-1}(\Gamma_{i,m} \setminus K_k) \le \theta_* \rho_1^{N-1}$.

For every $(y, z) \in \overline{Q_{i,m}} \times (-\rho_1/4, \rho_1/4)$, we have $|(y, z) - (y_{i,m}, 0)| \le \sqrt{s^2(N-1)/4 + \rho_1^2/16} < \frac{7}{16}\rho_1$, so $E_{i,m}^+$ is defined on all of $Q_{i,m} \times (-\rho_1/4, \rho_1/4)$ and agrees with $\{z > 0\}$ for $\eps_{\mathrm{flat}} < |z| < \rho_1/4$. We extend $E_{i,m}^+$ to the full column $Q_{i,m} \times \R$ by setting it equal to $\{z > 0\}$ for $|z| \ge \rho_1/4$ (creating zero additional perimeter since it already coincides with $\{z > 0\}$ on $|z| \in (\eps_{\mathrm{flat}}, \rho_1/4)$). Moreover, because each grid cube has diameter at most $s\sqrt{N} \le \delta/2$, the uncovered set $U_i := D_{7/16} \setminus \bigcup_{Q \in \mathcal{Q}_i} \overline{Q}$ lies strictly inside $D_{7/16} \cap N_{2\delta}(Z_{\tilde{a}_i^+})$ and satisfies $\partial U_i \cap D_{7/16} \subset \bigcup_{Q \in \mathcal{Q}_i} \partial Q$ (with no extra boundary along $\partial N_\delta(Z_{\tilde{a}_i^+})$). Define a Caccioppoli set $\widetilde{E}_{i,k}^+ \subset B_{7/16}$ by setting $\widetilde{E}_{i,k}^+ := E_{i,m}^+$ on $(Q_{i,m} \times \R) \cap B_{7/16}$ for $Q_{i,m} \in \mathcal{Q}_i$, and $\widetilde{E}_{i,k}^+ := \{z > 0\}$ on $(U_i \times \R) \cap B_{7/16}$. All vertical jumps across $\partial Q_{i,m}$ are confined to $\partial Q_{i,m} \times [-\eps_{\mathrm{flat}}, \eps_{\mathrm{flat}}]$ (total area at most $C_N' \eps_{\mathrm{flat}}/s$). Rescaling back to $B_i' = B(x_i, \frac{7}{16} r_i)$ and summing over $i = 1, \dots, M$ using~\eqref{eq:vitali-sum} and (a)--(e) yields Caccioppoli sets $E_{i,k}^+ \subset B_i'$ matching $P_+$ outside $\{|(x - x_i)\cdot\nu_i| \le \eps_{\mathrm{flat}} r_i\}$ with
\begin{equation}\label{eq:local-glued-sum}
\sum_{i=1}^M P(E_{i,k}^+; B_i' \setminus K_k) \le \sum_{i=1}^M r_i^{N-1}\left(L_{\max} \theta_* \rho_1^{N-1} + C_N' \frac{\eps_{\mathrm{flat}}}{s} + \frac{\kappa}{100 C_N^{\mathrm{flat}} C_{\mathrm{vit}}(N) C_{\mathrm{Ahlf}}}\right) \le \frac{3\kappa}{100 C_N^{\mathrm{flat}}}.
\end{equation}

\medskip\noindent\textbf{Step 5: Global gluing, radial-cone $BV$ flattening, and contradiction.}
Define the Caccioppoli set
\[
Q_k := \left(P_+ \setminus \bigcup_{i=1}^M B_i'\right) \cup \bigcup_{i=1}^M E_{i,k}^+ \subset B_1.
\]
Since every $\overline{B_i'} \subset B_1 \setminus (D^+_{1/8} \cup D^-_{1/8})$, we have $D^+_{1/8} \subset Q_k \subset B_1 \setminus D^-_{1/8}$ (in particular $B(\pm\frac{1}{2} e_N, \frac{1}{4}) \subset D^\pm_{1/8}$). On each sphere $\partial B_i'$, both $P_+$ and $E_{i,k}^+$ have trace $1$ where $(x - x_i)\cdot\nu_i > 2\eps_{\mathrm{flat}} r_i$ and trace $0$ where $(x - x_i)\cdot\nu_i < -2\eps_{\mathrm{flat}} r_i$, so $\partial^* Q_k \cap \partial B_i'$ is contained in the equatorial belt $Z_i := \partial B_i' \cap \{|(x - x_i)\cdot\nu_i| \le 2\eps_{\mathrm{flat}} r_i\}$, whose total area satisfies $\sum_{i=1}^M \HH^{N-1}(Z_i) \le C_N' \eps_{\mathrm{flat}} \sum_{i=1}^M r_i^{N-1} \le \frac{\kappa}{100 C_N^{\mathrm{flat}}}$. Combining with~\eqref{eq:vitali-sum} and~\eqref{eq:local-glued-sum},
\[
P(Q_k; B_1 \setminus K_k) \le \frac{\kappa}{20 C_N^{\mathrm{flat}}} + \frac{3\kappa}{100 C_N^{\mathrm{flat}}} + \frac{\kappa}{100 C_N^{\mathrm{flat}}} = \frac{9\kappa}{100 C_N^{\mathrm{flat}}}.
\]
Applying Lemma~\ref{lem:radial-flat} to $Q_k$ with $s = 1/2$, $c = 1/4$, and $\beta = \beta_k \le 1/100$ produces $\widetilde{Q}_k := (Q_k \cup D^+_{\beta_k}) \setminus D^-_{\beta_k} \in \mathcal{O}(K_k; B_1; \{x_N = 0\})$ satisfying
\[
P(\widetilde{Q}_k; B_1 \setminus K_k) \le C_N^{\mathrm{flat}} P(Q_k; B_1 \setminus K_k) \le \frac{9\kappa}{100}.
\]
By Theorem~\ref{thm:min-sep}(3), $\eta_{K_k}(0, 1) \le P(\widetilde{Q}_k; B_1 \setminus K_k) \le \frac{9\kappa}{100} < \kappa$, contradicting $\eta_{K_k}(0, 1) > \kappa$.
\end{proof}

\section{Flatness, Separation, Scaling of \texorpdfstring{$\eta_K$}{eta\_K}, and Jump Control in \texorpdfstring{$\R^N$}{R\^{}N}}\label{sec:scaling}

We collect the $N$-dimensional geometric and rigid-motion estimates governing flatness, separation, hole scaling, and normalized jump (extending the 2D framework of~\cite{FLS25reg} to all $N \ge 2$).

\begin{lemma}[Reifenberg flatness implies separation]\label{lem:reif-sep}
There exists $\eps_{\mathrm{Reif}} = \eps_{\mathrm{Reif}}(N) \in (0, 1/100)$ such that if $K \subset B(x_0, r_0)$ is relatively closed with $x_0 \in K$ and $\beta^{\bil}_K(x, r) \le \eps_{\mathrm{Reif}}$ for all $x \in K \cap B(x_0, r_0/2)$ and $0 < r \le r_0/2$, then $K$ separates $B(x_0, r_0/40)$.
\end{lemma}

\begin{proof}
Apply the Reifenberg Topological Disk Theorem~\cite{Rei60} in the quantitative form of~\cite[Theorem~1.1]{DT12} at scale $R := r_0/20$ (using $10 R = r_0/2$): for $\eps_{\mathrm{Reif}}(N)$ sufficiently small, there exists a bi-H\"older homeomorphism $\Phi : \R^N \to \R^N$ with $|\Phi(y) - y| \le \frac{r_0}{1000}$ everywhere such that $K \cap B(x_0, r_0/20) = \Phi(P) \cap B(x_0, r_0/20)$, where $P$ is an optimal hyperplane for $\beta^{\bil}_K(x_0, r_0/2)$ with unit normal $\nu_P$. Let $P'$ be an optimal hyperplane for $\beta_K(x_0, r_0/40)$ with unit normal $\nu_{P'}$ oriented so $\nu_P \cdot \nu_{P'} \ge 0$. Every point $w \in P \cap \partial B(x_0, r_0/50)$ satisfies $\dist(w, K) \le \frac{1}{2}\eps_{\mathrm{Reif}} r_0$, so picking $z \in K \cap B(x_0, r_0/40)$ with $|z - w| \le \frac{1}{2}\eps_{\mathrm{Reif}} r_0$ gives $|(w - x_0)\cdot \nu_{P'}| \le |w - z| + |(z - x_0)\cdot \nu_{P'}| \le (\frac{1}{2} + \frac{1}{2})\eps_{\mathrm{Reif}} r_0 = \eps_{\mathrm{Reif}} r_0$, whence $|\nu_P - \nu_{P'}| \le 100\eps_{\mathrm{Reif}} < 1/10$ (for $\eps_{\mathrm{Reif}} < 10^{-3}$). Thus every $y \in D^\pm_{r_0/80}(x_0, r_0/40; P') \subset D^\pm_{\beta_K r_0/40}(x_0, r_0/40; P')$ satisfies $\pm(y - x_0)\cdot\nu_P > \frac{r_0}{80} - \frac{r_0}{400} = \frac{r_0}{100} > \frac{r_0}{1000}$, so $\Phi^{-1}(D^\pm_{r_0/80}(x_0, r_0/40; P'))$ lie in opposite open half-spaces of $P$. Any continuous curve in $B(x_0, r_0/40) \setminus K$ joining $D^+_{r_0/80}$ to $D^-_{r_0/80}$ maps via $\Phi^{-1}$ to a curve in $\R^N \setminus P$ crossing $P$ inside $B(x_0, r_0/20)$, which is impossible.
\end{proof}

\begin{lemma}[Separation in smaller balls]\label{lem:sep-small}
Let $E \subset B(x_0, r_0)$ be relatively closed with $x_0 \in E$ separating $B(x_0, r_0)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Unilateral adaptation of~\cite[Lemma~2.1]{LL23})} For all $x \in E \cap B(x_0, r_0)$ and $\gamma > 0$ with $B(x, \gamma r_0) \subset B(x_0, r_0)$ and $\beta_E(x_0, r_0) \le \gamma/4$, $E$ separates $B(x, \gamma r_0)$.
\item If $\beta_E(x_0, r_0) \le 1/100$, $x \in E \cap B(x_0, 9r_0/10)$, $r_0^x \ge r_0/10$ with $B(x, r_0^x) \subset B(x_0, r_0)$, and $0 < r \le r_0^x$ satisfies $\beta_E(x, t) \le 1/8$ for all $t \in [r, r_0^x]$, then $E$ separates $B(x, r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows directly from the strip-containment proof of~\cite[Lemma~2.1]{LL23} (which uses only unilateral flatness $\beta_E(x_0, r_0) \le \gamma/4$, translating an optimal plane through $x$ to give a strip of half-width $\le 2\beta_E r_0 \le \gamma r_0 / 2$). For~(2), apply~(1) with $\gamma = r_0^x/r_0 \ge 1/10$ (noting $\beta_E(x_0, r_0) \le 1/100 < \gamma/4$) to see that $E$ separates $B(x, r_0^x)$. Iterating~(1) with $\gamma = 1/2$ (using $\beta_E(x, t) \le 1/8 = \gamma/4$) down to $t_k := 2^{-k} r_0^x \in [r, 2r)$ shows that $E$ separates $B(x, t_k)$, and one final application of~(1) with $\gamma = r/t_k \in (1/2, 1]$ (using $\beta_E(x, t_k) \le 1/8 < \gamma/4$) shows that $E$ separates $B(x, r)$.
\end{proof}

\begin{lemma}[Unilateral flatness and $\eta_K$ control bilateral flatness]\label{lem:bilat}
Let $K \subset E \subset B(x_0, r_0)$ be relatively closed with $x_0 \in K$ and $E$ separating $B(x_0, r_0)$. Then
\begin{equation}\label{eq:bilat}
\beta^{\bil}_K(x_0, r_0) \le 4 \max\!\left(\beta_E(x_0, r_0),\; \big(\omega_{N-1}^{-1} r_0^{1-N} \HH^{N-1}(E \setminus K)\big)^{\frac{1}{N-1}}\right).
\end{equation}
In particular, if $K$ separates $B(x_0, r_0)$, then $\beta^{\bil}_K(x_0, r_0) \le 2 \beta_K(x_0, r_0)$ (\cite[Remark~2.9]{LL23}).
\end{lemma}

\begin{proof}
Let $\eps := \max(\beta_E(x_0, r_0), (\omega_{N-1}^{-1} r_0^{1-N} \HH^{N-1}(E \setminus K))^{1/(N-1)})$. If $\eps \ge 1/4$, \eqref{eq:bilat} is trivial. Assume $\eps < 1/4$, fix any $\eps' \in (\eps, 1/4)$, and let $P$ be an optimal hyperplane for $\beta_E(x_0, r_0) \le \eps < \eps'$ with unit normal $\nu_P$, so $E \subset S := \{z \in B(x_0, r_0) : \dist(z, P) \le \eps' r_0\}$. If some $y \in P \cap B(x_0, (1 - 2\eps')r_0)$ satisfied $B(y, 2\eps' r_0) \cap K = \emptyset$, then for every $z \in P \cap B(y, \frac{3}{2}\eps' r_0)$ the normal segment $z + [-\frac{5}{4}\eps' r_0, \frac{5}{4}\eps' r_0]\nu_P$ lies inside $B(y, 2\eps' r_0) \subset B(x_0, r_0)$ (since $(3/2)^2 + (5/4)^2 = 61/16 < 4$) and joins the two sides of $B(x_0, r_0) \setminus S$ (since $\frac{5}{4}\eps' > \eps'$), hence meets $E \cap B(y, 2\eps' r_0) = (E \setminus K) \cap B(y, 2\eps' r_0)$. Since orthogonal projection onto $P$ is $1$-Lipschitz, $\HH^{N-1}(E \setminus K) \ge \omega_{N-1}(\frac{3}{2}\eps' r_0)^{N-1} > \omega_{N-1}(\eps r_0)^{N-1}$, a contradiction. Thus $\dist(y, K) \le 2\eps' r_0$ on $P \cap B(x_0, (1 - 2\eps')r_0)$, and hence $\le 4\eps' r_0$ on all of $P \cap B(x_0, r_0)$. Letting $\eps' \searrow \eps$ yields~\eqref{eq:bilat}.
\end{proof}

\begin{lemma}[Scaling and shifting of $\eta_K$ in $\R^N$]\label{lem:eta-scale}
There exists a universal constant $C_{\mathrm{flat}, N} \ge 2$ depending only on $N$ such that if $K \subset \Omega$ is relatively closed and coral with $x_0 \in K$, $B(x_0, r_0) \subset \Omega$, $\beta_K(x_0, r_0) \le 1/100$, and $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$, $E$ is a minimal separating extension of $K$ in $B(x_0, r_0)$, $x \in K \cap B(x_0, 9r_0/10)$, $r_0^x \ge r_0/10$ with $B(x, r_0^x) \subset B(x_0, r_0)$, and $0 < r \le r_0^x$ satisfies $\beta_E(x, t) \le 1/8$ for all $t \in [r, r_0^x]$, then
\begin{equation}\label{eq:eta-scale}
\eta_K(x, r) \le C_{\mathrm{flat}, N} \left(\frac{r_0}{r}\right)^{N-1} \eta_K(x_0, r_0).
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sep-small}(2), $E$ separates $B(x, r)$. Rescale $B(x, r)$ to $B_1$, and let $\nu_E, \nu_K \in S^{N-1}$ be unit normals to optimal hyperplanes $P_E, P_K$ for $\beta_E(x, r) \le 1/8$ and $\beta_K(x, r) \le \beta_E(x, r) \le 1/8$, oriented with $\nu_E \cdot \nu_K \ge 0$. Let $\Omega^E_+$ be the connected component of $B_1 \setminus E$ containing $\{y \in B_1 : y \cdot \nu_E > 1/8\}$; by Federer's criterion, $\Omega^E_+$ has finite perimeter in $B_1$ with $P(\Omega^E_+; B_1 \setminus K) \le \HH^{N-1}((E \setminus K) \cap B_1)$.

\emph{Case 1 ($\nu_E \cdot \nu_K \ge 3/4$).} Rotate so $\nu_K = e_N$ (so $P_K = \{x_N = 0\}$), and set $B^\pm := B(\pm \frac{3}{4} e_N, \frac{1}{8}) \subset D^\pm_{\beta_K(x, r)}(0, 1; P_K)$. For every $y \in B^+$, $y \cdot \nu_E \ge \frac{3}{4}(\nu_K \cdot \nu_E) - \frac{1}{8} \ge \frac{7}{16} > \frac{1}{8} \ge \beta_E(x, r)$, so $B^+ \subset \Omega^E_+ \cap D^+_{\beta_K}(P_K)$; symmetrically $B^- \subset (B_1 \setminus \Omega^E_+) \cap D^-_{\beta_K}(P_K)$. Applying Lemma~\ref{lem:radial-flat} with $s = 3/4$ and $c = 1/8$ produces $\widetilde{\Omega} := (\Omega^E_+ \cup D^+_{\beta_K}(P_K)) \setminus D^-_{\beta_K}(P_K) \in \mathcal{O}(K; B_1; P_K)$ with $P(\widetilde{\Omega}; B_1 \setminus K) \le C_{\mathrm{cone}}(N, 1/8, 3/4) \HH^{N-1}((E \setminus K) \cap B_1)$. Theorem~\ref{thm:min-sep}(3) then yields $\eta_K(x, r) \le C_{\mathrm{cone}}(N, 1/8, 3/4)(r_0/r)^{N-1}\eta_K(x_0, r_0)$.

\emph{Case 2 ($\nu_E \cdot \nu_K < 3/4$).} Write $\sin\vartheta := \sqrt{1 - (\nu_E \cdot \nu_K)^2} > \frac{\sqrt{7}}{4} > 0.66$. On $P_E \cap B(0, 3/4)$, the linear functional $y \mapsto y \cdot \nu_K$ has supremum $\frac{3}{4}\sin\vartheta > 0.495 > \frac{5}{16}$, so $W' := \{y \in P_E \cap B(0, 3/4) : |y \cdot \nu_K| > \frac{5}{16}\}$ satisfies $\HH^{N-1}(W') \ge c_0(N) > 0$. For every $y \in W'$, the segment $y + [-\frac{3}{16}, \frac{3}{16}]\nu_E \subset B_1$ (as $(3/4)^2 + (3/16)^2 = 153/256 < 1$) joins opposite sides of $\{|z \cdot \nu_E| \le 1/8\}$, hence hits $E$ at some $z \in E \cap B_1$. Because $|z \cdot \nu_E| \le \beta_E(x, r) \le 1/8$, we have $|z - y| \le 1/8$, so $|z \cdot \nu_K| \ge |y \cdot \nu_K| - |z - y| > \frac{5}{16} - \frac{1}{8} = \frac{3}{16} > \frac{1}{8} \ge \beta_K(x, r)$, whence $z \in (E \setminus K) \cap B_1$. Since orthogonal projection onto $P_E$ is $1$-Lipschitz, $\HH^{N-1}((E \setminus K) \cap B_1) \ge \HH^{N-1}(W') \ge c_0(N)$. Together with the trivial bound $\eta_K(x, r) \le \omega_{N-1}$, this yields $\eta_K(x, r) \le \frac{\omega_{N-1}}{c_0(N)} (r_0/r)^{N-1} \eta_K(x_0, r_0)$.

Setting $C_{\mathrm{flat}, N} := \max(C_{\mathrm{cone}}(N, 1/8, 3/4), \omega_{N-1}/c_0(N))$ gives~\eqref{eq:eta-scale}.
\end{proof}

\begin{lemma}[Rigid-motion stability across scales in $\R^N$]\label{lem:jump-stab}
Let $(u, K)$ be a Griffith local almost-minimizer in $\Omega \subset \R^N$ with $B(x_0, r_0) \subset \Omega$ and $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and let $\gamma \in (0, 1)$. Suppose $\beta_K(x_0, t) \le 1/8$ for all $t \in [\gamma r_0, r_0]$. For any $r \in [\gamma r_0, r_0]$, letting $k \ge 0$ satisfy $r \in [2^{-(k+1)} r_0, 2^{-k} r_0]$ and orienting the optimal unit normals consistently along the comparison chain ($\nu(x_0, 2^{-(j+1)} r_0)\cdot\nu(x_0, 2^{-j} r_0) \ge 0$ for $0 \le j < k$ and $\nu(x_0, r)\cdot\nu(x_0, 2^{-k} r_0) \ge 0$), there exists $C = C(N, \C) \ge 1$ such that for all $y \in B(x_0, r)$,
\begin{equation}\label{eq:jump-stab-scale}
\big|a^\pm_{x_0, r_0}(y) - a^\pm_{x_0, r}(y)\big| \le C r_0^{1/2} \omega_u(x_0, r_0)^{\frac{1}{4(N-1)}}.
\end{equation}
Moreover, if $x \in K \cap B(x_0, r_0/4)$ and $\beta_K(x_0, r_0) \le 1/64$, then for all $y \in B(x, r_0/2)$ (with $\nu(x, r_0/2)\cdot\nu(x_0, r_0) \ge 0$),
\begin{equation}\label{eq:jump-stab-shift}
\big|a^\pm_{x_0, r_0}(y) - a^\pm_{x, r_0/2}(y)\big| \le C_*' r_0^{1/2} \omega_u(x_0, r_0)^{\frac{1}{4(N-1)}}.
\end{equation}
\end{lemma}

\begin{proof}
First take $r \in [r_0/2, r_0]$ with $\beta_K(x_0, r), \beta_K(x_0, r_0) \le 1/8$, and set $\nu_1 := \nu(x_0, r)$, $\nu_2 := \nu(x_0, r_0)$ ($\nu_1 \cdot \nu_2 \ge 0$) and $w := (\nu_1 + \nu_2)/|\nu_1 + \nu_2|$ (so $w \cdot \nu_1 = w \cdot \nu_2 \ge 1/\sqrt{2}$). For every $z \in B(x_0 + \frac{3r}{4} w, \frac{r}{8}) \subset B(x_0, r)$,
\[
(z - x_0)\cdot \nu_1 \ge \Big(\frac{3}{4\sqrt{2}} - \frac{1}{8}\Big) r > 0.405 r > \frac{r}{8}, \qquad (z - x_0)\cdot \nu_2 > 0.405 r \ge 0.202 r_0 > \frac{r_0}{8}.
\]
Thus $D^+ := D^+_{\beta_K(x_0, r) r}(x_0, r) \cap D^+_{\beta_K(x_0, r_0) r_0}(x_0, r_0)$ (and symmetrically $D^-$) contains a ball of radius $r/8 \ge r_0/16$. By Korn--Poincar\'e on the uniformly Lipschitz caps $D^\pm_{\beta r}$ and $D^\pm_{\beta r_0}$,
\[
\int_{D^\pm} |a^\pm_{x_0, r} - a^\pm_{x_0, r_0}|^2\,dx \le 2\int_{D^\pm}\big(|u - a^\pm_{x_0, r}|^2 + |u - a^\pm_{x_0, r_0}|^2\big)\,dx \le C_N r_0^2 \cdot r_0^{N-1}\omega_u(x_0, r_0).
\]
Lemma~\ref{lem:affine-norm} then gives $|a^\pm_{x_0, r}(y) - a^\pm_{x_0, r_0}(y)| \le C_N r_0^{1/2}\omega_u(x_0, r_0)^{1/2}$ for all $y \in B(x_0, r_0)$.

For general $r \in [\gamma r_0, r_0]$, pick $k \ge 0$ with $r \in [2^{-(k+1)} r_0, 2^{-k} r_0]$ and set $\vartheta := \frac{1}{4(N-1)} \in (0, 1/4]$. Using both $\omega_u(x_0, 2^{-i} r_0) \le \bar{C}_{\mathrm{Ahlf}}$ (by~\eqref{eq:energy-ahlf}) and $\omega_u(x_0, 2^{-i} r_0) \le (2^{-i})^{1-N}\omega_u(x_0, r_0)$, for each $0 \le i \le k - 1$ and $y \in B(x_0, r)$,
\begin{align*}
\big|a^\pm_{x_0, 2^{-(i+1)}r_0}(y) - a^\pm_{x_0, 2^{-i}r_0}(y)\big|
&\le C_N (2^{-i} r_0)^{1/2} \omega_u(x_0, 2^{-i} r_0)^{\vartheta} \omega_u(x_0, 2^{-i} r_0)^{\frac{1}{2}-\vartheta} \\
&\le C_N \bar{C}_{\mathrm{Ahlf}}^{\frac{1}{2}-\vartheta} r_0^{1/2} (2^{-i})^{\frac{1}{2} - (N-1)\vartheta} \omega_u(x_0, r_0)^{\vartheta} \\
&= C(N, \C) r_0^{1/2} (2^{-i})^{1/4} \omega_u(x_0, r_0)^{\frac{1}{4(N-1)}}.
\end{align*}
The identical bound holds for $|a^\pm_{x_0, r}(y) - a^\pm_{x_0, 2^{-k}r_0}(y)|$. Summing the geometric series $\sum_{i=0}^\infty (2^{-i})^{1/4}$ gives~\eqref{eq:jump-stab-scale}.

For~\eqref{eq:jump-stab-shift}, $\beta_K(x_0, r_0) \le 1/64$ implies $\beta_K(x, r_0/2) \le 4\beta_K(x_0, r_0) \le 1/16$. Putting $w := (\nu_x + \nu_0)/|\nu_x + \nu_0|$, every $z \in B(x + \frac{3r_0}{8} w, \frac{r_0}{16}) \subset B(x, r_0/2) \subset B(x_0, r_0)$ satisfies $(z - x)\cdot\nu_x > 0.20 r_0 > \frac{r_0}{32}$ and $(z - x_0)\cdot\nu_0 > 0.20 r_0 - \frac{r_0}{64} > \frac{r_0}{64}$, so the overlap has volume $\ge \omega_N(r_0/16)^N$; Korn--Poincar\'e, Lemma~\ref{lem:affine-norm}, and $\omega_u(x_0, r_0) \le \bar{C}_{\mathrm{Ahlf}}$ give~\eqref{eq:jump-stab-shift}.
\end{proof}

\begin{proposition}[Jump scaling and shifting]\label{prop:jump-scale}
Let $\lambda > 0$ and $\gamma \in (0, 1]$. Set $\eps^\gamma_{\mathrm{jump}} := \min(\gamma/16, 1/64)$ and $\eps^\lambda_{\mathrm{jump}} := \big(\frac{\lambda}{4\max(C, C_*')}\big)^{4(N-1)}$, where $C, C_*'$ are from Lemma~\ref{lem:jump-stab}. For any Griffith local almost-minimizer with $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, $J_u(x_0, r_0) \ge \lambda$, $\beta_K(x_0, r_0) \le \eps^\gamma_{\mathrm{jump}}$, and $\omega_u(x_0, r_0) \le \eps^\lambda_{\mathrm{jump}}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $J_u(x_0, b r_0) \ge \frac{1}{2} b^{-1/2} J_u(x_0, r_0)$ for all $b \in [\gamma, 1]$;
\item when $\lambda = 1$ and $\gamma = 1/2$, $J_u(x, r_0/2) \ge 2^{-1/2} J_u(x_0, r_0)$ for every $x \in K \cap B(x_0, r_0/4)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Immediate from~\eqref{eq:jump-stab-scale}--\eqref{eq:jump-stab-shift} and the triangle inequality: for $y \in K \cap B(x_0, b r_0)$, $|a^+_{x_0, b r_0}(y) - a^-_{x_0, b r_0}(y)| \ge J_u(x_0, r_0) r_0^{1/2} - 2 C r_0^{1/2}\omega_u(x_0, r_0)^{\frac{1}{4(N-1)}} \ge \frac{1}{2} J_u(x_0, r_0) r_0^{1/2}$, and dividing by $(b r_0)^{1/2}$ yields~(1); identically~\eqref{eq:jump-stab-shift} yields~(2).
\end{proof}

\section{Stopping Time, Good Radii, and Competitor Transfer in \texorpdfstring{$\R^N$}{R\^{}N}}\label{sec:stopping}

Adapting the stopping-time argument of~\cite{LL23,FLS25reg} to arbitrary dimension $N \ge 2$, let $\eps_* \in (0, 1)$ and $C_* \ge 1$ be the universal constants from Allard's theorem for minimal sets in $\R^N$ with exponent $1/2$ as stated in~\cite[Theorem~4.1]{LL23}. Fix the universal constants
\begin{gather}
\tau := \min\!\left(\frac{\eps_*}{8},\; 10^{-10}\right), \qquad A_0 := (64 C_*)^2, \qquad U := 10^5, \qquad M := U A_0, \label{eq:stop-const1}\\
\tau_1 := \min\!\left(\frac{c_{\mathrm{ext}, N}}{2^N},\; \omega_{N-1}\right)\tau^{N-1}, \qquad \bar{\eps}_{\mathrm{flat}} := \min\!\left(\frac{\tau}{400 M},\; \tau_1 (200 M)^{1-N}\right). \label{eq:stop-const2}
\end{gather}
Given a relatively closed, coral set $K \subset \Omega$ with $x_0 \in K$, $B(x_0, r_0) \subset \Omega$, $\beta_K(x_0, r_0) \le 1/2$, $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$, and a minimal separating extension $E = E(x_0, r_0)$, we call a ball $B(x, t)$ ($x \in K \cap B(x_0, 9r_0/10)$, $t \in (0, r_0/10]$) \emph{good} if
\begin{equation}\label{eq:good-ball}
\beta_K(x, t) \le \tau \qquad \text{and} \qquad t^{1-N} \HH^{N-1}\big((E \cap B(x, t)) \setminus K\big) \le \tau_1.
\end{equation}
Define the stopping-time radius $\sigma(x) := \inf\{r \in (0, r_0/10] : B(x, t) \text{ is good for all } t \in [r, r_0/10]\}$ (with the convention $\inf\emptyset := r_0/10$; whenever~\eqref{eq:sigma-bound} holds below, $B(x, r_0/10)$ is good so the set is nonempty), the bad centers $\mathcal{R}(x_0, r_0) := \{x \in K \cap B(x_0, 9r_0/10) : \sigma(x) > 0\}$, the bad region $R(x_0, r_0) := B(x_0, r_0) \cap \bigcup_{x \in \mathcal{R}(x_0, r_0)} B(x, M\sigma(x))$, and the \emph{normalized bad mass}
\[
m_K(x_0, r_0) := r_0^{1-N} \HH^{N-1}\big(K \cap R(x_0, r_0)\big).
\]
Whenever $\beta_K(x_0, r_0) + \eta_K(x_0, r_0) \le \bar{\eps}_{\mathrm{flat}}$, \eqref{eq:stop-const2} gives for every $x \in K \cap B(x_0, 9r_0/10)$,
\begin{equation}\label{eq:sigma-bound}
\sigma(x) \le \max\!\left(2\tau^{-1}\beta_K(x_0, r_0),\; \tau_1^{-\frac{1}{N-1}}\eta_K(x_0, r_0)^{\frac{1}{N-1}}\right) r_0 \le \frac{r_0}{200 M}.
\end{equation}
By greedy Vitali selection (at each step choosing a ball disjoint from previously chosen balls with radius $> \frac{2}{3}$ of the remaining supremum, so any intersecting ball of radius $\le \frac{3}{2} r_i^\sigma$ lies in $4 B_i^\sigma$), extract a countable pairwise disjoint subfamily $B_i^\sigma := B(x_i^\sigma, r_i^\sigma)$ ($i \in I$, $r_i^\sigma := M\sigma(x_i^\sigma) \le r_0/200$, $10 B_i^\sigma \Subset B(x_0, r_0)$) such that $\bigcup_{i\in I} B_i^\sigma \subset R(x_0, r_0) \subset \bigcup_{i\in I} 4 B_i^\sigma$. Following~\cite{FLS25reg}, partition $I = I_{\mathrm{flat}} \sqcup I_{\mathrm{sep}}$ according to failure along a sequence approaching $\sigma(x_i^\sigma)$ from below: put $i \in I_{\mathrm{flat}}$ if there exists a sequence $t_n \nearrow \sigma(x_i^\sigma)$ with $\beta_K(x_i^\sigma, t_n) > \tau$ (monotonicity of $t \mapsto t\beta_K(x, t)$ then implies $\beta_K(x_i^\sigma, \sigma(x_i^\sigma)) \ge \tau$), and put $i \in I_{\mathrm{sep}} := I \setminus I_{\mathrm{flat}}$ otherwise (in which case there exists $t_n \nearrow \sigma(x_i^\sigma)$ with $t_n^{1-N}\HH^{N-1}((E \cap B(x_i^\sigma, t_n))\setminus K) > \tau_1$, and passing to the limit gives $\sigma(x_i^\sigma)^{1-N}\HH^{N-1}((E \cap B(x_i^\sigma, \sigma(x_i^\sigma)))\setminus K) \ge \tau_1$).

\begin{lemma}[Vanishing of $\eta_K$ and $m_K$]\label{lem:vanishing}
There exists $\eps_{\mathrm{van}} = \eps_{\mathrm{van}}(N) > 0$ such that if $K \subset \Omega$ is relatively closed and coral with $x_0 \in K$, $B(x_0, r_0) \subset \Omega$, $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$, and $\beta_K(x, r) + \eta_K(x, r) \le \eps_{\mathrm{van}}$ for all $x \in K \cap B(x_0, r_0/2)$ and $0 < r \le r_0/2$, then $m_K(x, r) = \eta_K(x, r) = 0$ for all $x \in K \cap B(x_0, r_0/80)$ and $0 < r \le r_0/80$.
\end{lemma}

\begin{proof}
Choose $\eps_{\mathrm{van}}(N) \le \min(1/100, \tau)$ small enough that~\eqref{eq:bilat} yields $\beta^{\bil}_K(x, r) \le \eps_{\mathrm{Reif}}(N)$. Lemma~\ref{lem:reif-sep} implies that $K$ separates $B(x_0, r_0/40)$, and Lemma~\ref{lem:sep-small}(2) implies that $K$ separates $B(x, r)$ (so $\eta_K(x, r) = 0$ and $E(x, r) = K \cap B(x, r)$) for all $x \in K \cap B(x_0, r_0/80)$ and $0 < r \le r_0/80$. Since also $\beta_K \le \tau$ at all smaller scales, $\sigma \equiv 0$ and $m_K(x, r) = 0$.
\end{proof}

\begin{lemma}[Stopping time controls $\beta_E$ and geometric function $\delta$]\label{lem:geom-fn}
Assume $K \subset \Omega$ is relatively closed and coral with $x_0 \in K$, $B(x_0, r_0) \subset \Omega$, $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$, and $\beta_K(x_0, r_0) + \eta_K(x_0, r_0) \le \bar{\eps}_{\mathrm{flat}}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $x \in K \cap B(x_0, 9r_0/10)$ and $t \in (\sigma(x), r_0/10]$, we have $\beta_K(x, t) \le \tau$ and $\beta_E(x, t) \le 4\tau$.
\item Define the $1$-Lipschitz function $\delta : \R^N \to [0, r_0/4]$ by setting $\delta \equiv 0$ if $I = \emptyset$, and otherwise
\[
\delta(x) := \min\!\left\{\inf_{i \in I}\big(|x - x_i^\sigma| + r_i^\sigma\big),\; \dist\!\left(x, \R^N \setminus \bigcup_{i\in I} 9 B_i^\sigma\right)\right\}.
\]
Its restriction to the closed ball $E \cap \overline{B(x_0, 3r_0/4)}$ satisfies $\delta(x_i^\sigma) = r_i^\sigma$ (for $x_i^\sigma \in \overline{B(x_0, 3r_0/4)}$), $\delta(x) \le \sup_{i \in I} (10 r_i^\sigma) \le r_0/4$, and $\beta^{\bil}_E(x, r) \le 2\beta_E(x, r) \le 32\tau$ for all $x \in E \cap \overline{B(x_0, 3r_0/4)}$ and $r \in (\delta(x), r_0/4]$. Thus $\delta$ is a geometric function for $E$ with parameters $(\rho, 32\tau)$ for every $\rho \in [r_0/2, 3r_0/4]$ in the sense of~\cite[Definition~2.4]{LL23} (and $32\tau \le 10^{-8}$, so~\cite[Lemma~3.1]{LL23} applies).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $t \ge r_0/20$, then $\beta_E(x, t) \le (2r_0/t)\beta_E(x_0, r_0) \le 40\beta_K(x_0, r_0) \le 4\tau$. If $\sigma(x) < t \le r_0/20$, then $B(x, 2t)$ is good. For any $y \in E \cap B(x, t)$ and $\rho > 0$ with $B(y, \rho) \cap K = \emptyset$, we have $\rho < t$ and $B(y, \rho) \subset B(x, 2t)$; Theorem~\ref{thm:min-sep}(2)--(3) and~\eqref{eq:stop-const2}--\eqref{eq:good-ball} give
\[
c_{\mathrm{ext}, N} \rho^{N-1} \le \HH^{N-1}(E \cap B(y, \rho)) \le \tau_1 (2t)^{N-1} \le \frac{1}{2} c_{\mathrm{ext}, N} (\tau t)^{N-1} \implies \rho < \tau t.
\]
Hence $\dist(y, K) \le \tau t$, attained in $K \cap B(x, 2t)$, which lies within $2\tau t$ of a hyperplane through $x$; thus $\beta_E(x, t) \le 3\tau \le 4\tau$.

(2) First we verify that every $x \in (E \setminus K) \cap \overline{B(x_0, 3r_0/4)}$ lies in $\bigcup_{i \in I} 4 B_i^\sigma$. Put $\rho := \min(\dist(x, K), r_0/5)$, so $B(x, \rho) \subset B(x_0, 19r_0/20) \setminus K$. By Theorem~\ref{thm:min-sep}(2)--(3) and~\eqref{eq:stop-const2},
\[
c_{\mathrm{ext}, N} \rho^{N-1} \le \HH^{N-1}\big((E \setminus K) \cap B(x, \rho)\big) \le \bar{\eps}_{\mathrm{flat}} r_0^{N-1} \le c_{\mathrm{ext}, N} (r_0/20)^{N-1},
\]
so $\rho = \dist(x, K) \le r_0/20$. Pick $z \in K \cap B(x_0, 9r_0/10)$ with $|x - z| = \rho$. Then $\HH^{N-1}((E \cap B(z, 2\rho))\setminus K) \ge \HH^{N-1}((E \setminus K)\cap B(x, \rho)) \ge c_{\mathrm{ext}, N} \rho^{N-1} > \tau_1 (2\rho)^{N-1}$, so $B(z, 2\rho)$ is not good, forcing $\sigma(z) \ge 2\rho$ and $x \in B(z, \sigma(z)) \subset R(x_0, r_0) \subset \bigcup_{i \in I} 4 B_i^\sigma$.

Now fix $x \in E \cap \overline{B(x_0, 3r_0/4)}$ and $r \in (\delta(x), r_0/4]$. If $r \ge r_0/20$, then we immediately have $\beta_E(x, r) \le (2r_0/r)\beta_E(x_0, r_0) \le 40\bar{\eps}_{\mathrm{flat}} \le 4\tau$. Assume $r < r_0/20$. If $x \notin \bigcup_{i \in I} 4 B_i^\sigma$, then $x \in K \setminus R(x_0, r_0)$ (and $|x - x_0| \le 3r_0/4 < 9r_0/10$), so $\sigma(x) = 0 < r$ and~(1) gives $\beta_E(x, r) \le 4\tau$. If instead $x \in 4 B_k^\sigma$ for some $k \in I$, then $\dist\big(x, \R^N \setminus \bigcup_{i\in I} 9 B_i^\sigma\big) \ge 5 r_k^\sigma \ge |x - x_k^\sigma| + r_k^\sigma$, so $\delta(x) = \inf_{i \in I}(|x - x_i^\sigma| + r_i^\sigma)$ (and in particular $\delta(x_k^\sigma) = r_k^\sigma$ by disjointness of $(B_i^\sigma)$). Picking $i \in I$ with $|x - x_i^\sigma| + r_i^\sigma < r$, we have $B(x, r) \subset B(x_i^\sigma, 2r)$ with $\sigma(x_i^\sigma) < r_i^\sigma < 2r \le r_0/10$, so~(1) yields $\beta_E(x, r) \le 4\beta_E(x_i^\sigma, 2r) \le 16\tau$ (adapting~\cite[Lemma~5.1]{LL23}). Finally, since $\beta_E(x, r) \le 16\tau \le 1/8$ for all $r \in (\delta(x), r_0/4]$ and $8\beta^{\bil}_E(x_0, r_0) \le 16\bar{\eps}_{\mathrm{flat}} \le 32\tau$, Lemma~\ref{lem:sep-small}(2) implies that $E$ separates $B(x, r)$ and Lemma~\ref{lem:bilat} gives $\beta^{\bil}_E(x, r) \le 2\beta_E(x, r) \le 32\tau$.
\end{proof}

\begin{lemma}[Good radii and linear-in-$\eta$ wall bound in $\R^N$]\label{lem:good-radii}
There exists $C_0 = C_0(N, \C) \ge 1$ such that if $(u, K)$ is a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h$, and if $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and $\beta_K(x_0, r_0) + \eta_K(x_0, r_0) \le \bar{\eps}_{\mathrm{flat}}$, then there exists a measurable set $\Xi \subset [r_0/2, 3r_0/4]$ with $\LL^1([r_0/2, 3r_0/4] \setminus \Xi) \le r_0/8$ such that for every $\rho \in \Xi$, letting $I(\rho) := \{i \in I : 10 B_i^\sigma \cap \partial B(x_0, \rho) \ne \emptyset\}$,
\begin{equation}\label{eq:good-radii}
\sum_{i \in I(\rho)} (r_i^\sigma)^{N-1} \le C_0 \big(\beta_K(x_0, r_0) m_K(x_0, r_0) + \eta_K(x_0, r_0)\big) r_0^{N-1}.
\end{equation}
Moreover, setting $r_x := \delta(x)/U$, the wall set
\[
Z_\delta := \bigcup\big\{B(x, 10 r_x) : x \in E \cap \overline{B(x_0, \rho)},\, B(x, 50 r_x) \cap \partial B(x_0, \rho) \ne \emptyset\big\}
\]
of~\cite[Lemma~3.1]{LL23} satisfies $Z_\delta \subset \bigcup_{i \in I(\rho)} 10 B_i^\sigma$, and $\Gamma := \bigcup_{i \in I(\rho)} \partial(10 B_i^\sigma)$ satisfies $\overline{\Gamma} \setminus \Gamma \subset \partial B(x_0, \rho) \cap K$.
\end{lemma}

\begin{proof}
By Markov's inequality, the set
\[
\Xi := \left\{\rho \in [r_0/2, 3r_0/4] : \sum_{i \in I(\rho)} (r_i^\sigma)^{N-1} \le 2\fint_{r_0/2}^{3r_0/4} \sum_{i \in I(t)} (r_i^\sigma)^{N-1}\,dt\right\}
\]
satisfies $\LL^1([r_0/2, 3r_0/4] \setminus \Xi) \le r_0/8$. Since $\{t : i \in I(t)\}$ has length at most $20 r_i^\sigma$, Fubini's theorem and the disjoint split $I = I_{\mathrm{flat}} \sqcup I_{\mathrm{sep}}$ yield
\[
\int_{r_0/2}^{3r_0/4} \sum_{i \in I(t)} (r_i^\sigma)^{N-1}\,dt \le 20 \sum_{i \in I_{\mathrm{flat}}} (r_i^\sigma)^N + 20 \sum_{i \in I_{\mathrm{sep}}} (r_i^\sigma)^N.
\]
\begin{itemize}
\item On $I_{\mathrm{flat}}$, flatness stops at $x_i^\sigma$, so $\tau \le \beta_K(x_i^\sigma, \sigma(x_i^\sigma)) \le \frac{2r_0}{\sigma(x_i^\sigma)}\beta_K(x_0, r_0)$, whence $r_i^\sigma = M\sigma(x_i^\sigma) \le 2 M \tau^{-1} \beta_K(x_0, r_0) r_0$ (with no $\eta^{1/(N-1)}$ term). By disjointness of $(B_i^\sigma)$ and~\eqref{eq:lower-ahlf},
\[
\sum_{i \in I_{\mathrm{flat}}} (r_i^\sigma)^N \le 2 M \tau^{-1} \beta_K(x_0, r_0) r_0 \sum_{i \in I} (r_i^\sigma)^{N-1} \le 2 M \tau^{-1} C_{\mathrm{Ahlf}}\, \beta_K(x_0, r_0) m_K(x_0, r_0) r_0^N.
\]
\item On $I_{\mathrm{sep}}$, separation stops at $x_i^\sigma$, so $(r_i^\sigma)^{N-1} \le M^{N-1}\tau_1^{-1}\HH^{N-1}((E \cap B(x_i^\sigma, \sigma(x_i^\sigma))) \setminus K)$. Since $r_i^\sigma \le r_0$ and the balls $(B_i^\sigma)_{i \in I_{\mathrm{sep}}}$ are disjoint inside $B(x_0, r_0)$,
\[
\sum_{i \in I_{\mathrm{sep}}} (r_i^\sigma)^N \le r_0 \frac{M^{N-1}}{\tau_1} \sum_{i \in I_{\mathrm{sep}}} \HH^{N-1}\big((E \cap B(x_i^\sigma, \sigma(x_i^\sigma))) \setminus K\big) \le \frac{M^{N-1}}{\tau_1} \eta_K(x_0, r_0) r_0^N.
\]
\end{itemize}
Dividing by $r_0/4$ gives~\eqref{eq:good-radii}. The wall inclusion $Z_\delta \subset \bigcup_{i \in I(\rho)} 10 B_i^\sigma$ and closure relation $\overline{\Gamma}\setminus\Gamma \subset \partial B(x_0, \rho) \cap K$ follow verbatim as in~\cite[pp.~29--30]{LL23} using $U = 10^5$ and disjointness of $(B_i^\sigma)$.
\end{proof}

\begin{lemma}[Competitor transfer $(u, K) \leftrightarrow (u, E)$ in $\R^N$]\label{lem:comp-transfer}
Let $(u, K)$ be a Griffith local almost-minimizer in $\Omega \subset \R^N$ with gauge $h$, $B(x_0, r_0) \subset \Omega$, $\beta_K(x_0, r_0) \le 1/2$, $\HH^{N-1}(K \cap B(x_0, r_0)) < \infty$, and let $E$ be a minimal separating extension of $K$ in $B(x_0, r_0)$. Let $(v, G)$ be an admissible pair in $B(x_0, r_0)$ satisfying
\[
v = u \text{ a.e.\ in } B(x_0, r_0) \setminus \big(E \cup B(x_0, 9r_0/10)\big), \qquad G \setminus B(x_0, 9r_0/10) = E \setminus B(x_0, 9r_0/10).
\]
Then
\begin{equation}\label{eq:comp-transfer}
\begin{aligned}
\int_{B(x_0, r_0)\setminus E} \C e(u) : e(u)\,dx + \HH^{N-1}(E)
&\le \int_{B(x_0, r_0)\setminus G} \C e(v) : e(v)\,dx + \HH^{N-1}(G) \\
&\quad + \eta_K(x_0, r_0) r_0^{N-1} + h(r_0) r_0^{N-1}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
If $\HH^{N-1}(G \cap B(x_0, r_0)) = \infty$, \eqref{eq:comp-transfer} is trivial; assume $\HH^{N-1}(G \cap B(x_0, r_0)) < \infty$, whence $\LL^N(G) = 0$. Since $\HH^{N-1}(E \cap B(x_0, r_0)) < \infty$ and the spheres $\{\partial B(x_0, r^*)\}_{r^* \in (9r_0/10, r_0)}$ are pairwise disjoint, there exists $r^* \in (9r_0/10, r_0)$ with $\HH^{N-1}(E \cap \partial B(x_0, r^*)) = 0$. Define
\[
\widetilde{G} := \big(G \cap \overline{B(x_0, r^*)}\big) \cup \big(K \setminus B(x_0, r^*)\big), \qquad \tilde{v} := \begin{cases} v & \text{in } B(x_0, r^*) \setminus \widetilde{G}, \\ u & \text{in } \Omega \setminus (\overline{B(x_0, r^*)} \cup \widetilde{G}). \end{cases}
\]
Both $G \cap \overline{B(x_0, r^*)}$ and $K \setminus B(x_0, r^*)$ are relatively closed in $\Omega$, so $\widetilde{G}$ is relatively closed in $\Omega$ and agrees with $K$ outside $\overline{B(x_0, r^*)}$. If $y \in \partial B(x_0, r^*) \setminus \widetilde{G}$, then $y \notin G \cap \partial B(x_0, r^*) = E \cap \partial B(x_0, r^*)$, so a small ball $B(y, \delta) \Subset B(x_0, r_0) \setminus (E \cup B(x_0, 9r_0/10))$ satisfies $v = u$ a.e.\ on $B(y, \delta)$, giving $\tilde{v} = u \in W^{1,2}_{\mathrm{loc}}(B(y, \delta))$. Hence $(\tilde{v}, \widetilde{G})$ is a valid competitor of $(u, K)$ in $B(x_0, \rho)$ for every $\rho \in (r^*, r_0)$. Moreover, since $\HH^{N-1}(G \cap \partial B(x_0, r^*)) = \HH^{N-1}(E \cap \partial B(x_0, r^*)) = 0$ and $K \subset E = G$ on $B(x_0, r_0) \setminus \overline{B(x_0, r^*)}$, we have $\HH^{N-1}(\widetilde{G} \cap B(x_0, r_0)) \le \HH^{N-1}(G \cap B(x_0, r_0))$. Applying~\eqref{eq:almost-min} in $B(x_0, \rho)$, letting $\rho \nearrow r_0$, using $\LL^N(E) = \LL^N(G) = 0$, and adding $\HH^{N-1}(E \setminus K) = \eta_K(x_0, r_0) r_0^{N-1}$ to both sides yields~\eqref{eq:comp-transfer}.
\end{proof}

\section{Minimality Defect, Bad-Mass Decay, and Elastic Energy Decay}\label{sec:decay}

We now establish the three decay propositions in arbitrary dimension $N \ge 2$ (extending the framework of~\cite{LL23,FLS25reg}) by combining Lemma~\ref{lem:geom-fn}, Lemma~\ref{lem:good-radii}, and Lemma~\ref{lem:comp-transfer} with the $N$-dimensional Extension Lemma~\cite[Lemma~3.1]{LL23} and Allard--Labourie compactness~\cite[Lemma~4.1]{LL23}.

\begin{proposition}[Minimality defect of $E$ in $\R^N$]\label{prop:defect}
Set $\kappa_0 := 10^{-6}$ and $\eps_{\mathrm{flat}} := \frac{1}{2}\bar{\eps}_{\mathrm{flat}}$. There exists $C_{\mathrm{def}} = C_{\mathrm{def}}(N, \C) \ge 1$ such that if $(u, K)$ is a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h$, and if $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and $\beta_K(x_0, r_0) \le \eps_{\mathrm{flat}}$, then for every minimal separating extension $E$ of $K$ in $B(x_0, r_0)$ and every deformation competitor $L = f(E)$ of $E$ in $B(x_0, \kappa_0 r_0)$ (\cite[Definition~4.1]{LL23}),
\begin{equation}\label{eq:defect}
\begin{aligned}
\HH^{N-1}(E \cap B(x_0, \kappa_0 r_0)) &- \HH^{N-1}(L \cap B(x_0, \kappa_0 r_0)) \\
&\le C_{\mathrm{def}} \big[\omega_u(x_0, r_0) + \beta_K(x_0, r_0) m_K(x_0, r_0) + \eta_K(x_0, r_0) + h(r_0)\big] r_0^{N-1}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
If $\eta_K(x_0, r_0) > \eps_{\mathrm{flat}}$, \eqref{eq:defect} holds trivially by Lemma~\ref{lem:ext-ahlfors}(2) once $C_{\mathrm{def}} \ge C_{\mathrm{ext}} \eps_{\mathrm{flat}}^{-1}$. Assume $\eta_K(x_0, r_0) \le \eps_{\mathrm{flat}}$, so $\beta_K + \eta_K \le \bar{\eps}_{\mathrm{flat}}$. Define the enlarged $1$-Lipschitz geometric function $\delta_1(x) := \max\{r_0/4 - |x - x_0|, \delta(x)\}$ on $E \cap \overline{B(x_0, 3r_0/4)}$ (parameters $(\rho, 32\tau)$ for every $\rho \in [r_0/2, 3r_0/4]$ by Lemma~\ref{lem:geom-fn}, with $\delta_1(x_0) = r_0/4$, so $D := B(x_0, \kappa_0 r_0) \subset B(x_0, \delta_1(x_0)/U) \subset W$).

Let $\Omega^E_\pm$ be the connected components of $B(x_0, r_0) \setminus E$ containing $D^\pm_{r_0/2}(x_0, r_0; P)$ (for an optimal plane $P$ of $E$). Define $\mathcal{U}^L_+$ (resp.\ $\mathcal{U}^L_-$) to be the union of all connected components of $B(x_0, r_0) \setminus L$ that intersect $\Omega^E_+ \setminus D$ (resp.\ $\Omega^E_- \setminus D$). Because $f = \id$ outside $D$ and $f(D) \subset D$, for every pair of points $p \in \Omega^E_+ \setminus D$ and $q \in \Omega^E_- \setminus D$ we have $p, q \notin [x, f(x)]$ for all $x \in E$; Borsuk's map theorem~\cite[Remark~4.1]{LL23} implies that $L = f(E)$ still separates $p$ and $q$ in $B(x_0, r_0)$. Thus no connected component of $B(x_0, r_0) \setminus L$ can meet both $\Omega^E_+ \setminus D$ and $\Omega^E_- \setminus D$, nor can a component meeting $\Omega^E_\pm \setminus D$ also meet any other component of $B(x_0, r_0) \setminus E$ outside $D$ (components meeting neither $\Omega^E_+ \setminus D$ nor $\Omega^E_- \setminus D$ are handled separately below). Consequently $\mathcal{U}^L_+$ and $\mathcal{U}^L_-$ are disjoint open sets satisfying $\mathcal{U}^L_\pm \subset \Omega^E_\pm \cup D \subset \Omega^E_\pm \cup W = V_\pm$ and the identity $\mathcal{U}^L_\pm \setminus D = \Omega^E_\pm \setminus D$ (in particular $\mathcal{U}^L_\pm \setminus B(x_0, r_0/2) = \Omega^E_\pm \setminus B(x_0, r_0/2)$ even if $L$ splits a channel).

Pick a good radius $\rho \in \Xi \subset [r_0/2, 3r_0/4]$ by Lemma~\ref{lem:good-radii}, set $G := L \cup \bigcup_{i \in I(\rho)} \partial(10 B_i^\sigma)$ (relatively closed by Lemma~\ref{lem:good-radii}, with $\bigcup_{i \in I(\rho)} 10 B_i^\sigma \Subset B(x_0, 9r_0/10)$ since $\max_i r_i^\sigma \le r_0/200$), and apply~\cite[Lemma~3.1 \& Remark~3.1]{LL23} to $(u, E)$ with $\delta_1$ and $\rho$, yielding $v_\pm \in LD_{\mathrm{loc}}(V_\pm)$ with $v_\pm = u$ in $V_\pm \setminus (B(x_0, \rho) \cup Z_{\delta_1})$ and $\int_{V_\pm \setminus Z_{\delta_1}} |e(v_\pm)|^2 \le C_N \int_{B(x_0, r_0) \setminus E} |e(u)|^2$. Because every $x \in E \cap \overline{B(x_0, \rho)}$ with $B(x, 50\delta_1(x)/U) \cap \partial B(x_0, \rho) \ne \emptyset$ satisfies $|x - x_0| > r_0/4$, we have $\delta_1(x) = \delta(x)$ there, so $Z_{\delta_1} = Z_\delta \subset \bigcup_{i \in I(\rho)} 10 B_i^\sigma$.

To handle any remaining unlabeled components, observe that no connected component $U$ of $B(x_0, r_0) \setminus (G \cup \overline{\bigcup_{i \in I(\rho)} 10 B_i^\sigma})$ disjoint from $\mathcal{U}^L_+ \cup \mathcal{U}^L_-$ can intersect $\partial B(x_0, \rho)$: if $y \in U \cap \partial B(x_0, \rho)$ and $z_m \in U \cap B(x_0, \rho)$ satisfy $z_m \to y$, then $y \notin E \cup \overline{Z_{\delta_1}}$ forces $z_m \notin W$ for large $m$, so~\cite[Lemma~3.3]{LL23} ($B(x_0, \rho) \setminus (E \cup \Omega^E_+ \cup \Omega^E_-) \subset W$) gives $z_m \in \Omega^E_+ \cup \Omega^E_-$ and hence $y \in (\Omega^E_+ \cup \Omega^E_-) \setminus B(x_0, r_0/2) = (\mathcal{U}^L_+ \cup \mathcal{U}^L_-) \setminus B(x_0, r_0/2)$, a contradiction. We therefore define $v \in LD(B(x_0, r_0) \setminus G)$ on each connected component $U$ of $B(x_0, r_0) \setminus (G \cup \overline{\bigcup_{i \in I(\rho)} 10 B_i^\sigma})$ by setting $v := v_\pm$ if $U \subset \mathcal{U}^L_\pm$, $v := 0$ if $U \subset B(x_0, \rho)$ is disjoint from $\mathcal{U}^L_+ \cup \mathcal{U}^L_-$, and $v := u$ if $U \subset B(x_0, r_0) \setminus \overline{B(x_0, \rho)}$ is disjoint from $\mathcal{U}^L_+ \cup \mathcal{U}^L_-$ (in which case $U \cap D = \emptyset$ and hence $U \cap E = \emptyset$), together with $v := 0$ on $\bigcup_{i \in I(\rho)} 10 B_i^\sigma$. Then $(v, G)$ satisfies Lemma~\ref{lem:comp-transfer}, and applying~\eqref{eq:comp-transfer} together with~\eqref{eq:ellipticity} and~\eqref{eq:good-radii} yields~\eqref{eq:defect}.
\end{proof}

\begin{lemma}[Bad-mass scaling and favorable deformations]\label{lem:bad-mass-aux}
Let $(u, K)$ be a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $\gamma \in (0, 1]$, set $\eps^{(0)}_{\mathrm{mass}}(N, \gamma) := \frac{\bar{\eps}_{\mathrm{flat}}}{2\gamma^{-1} + C_{\mathrm{flat}, N}\gamma^{1-N}} \in (0, \bar{\eps}_{\mathrm{flat}}]$. There exists $C = C(N, \C) \ge 1$ such that if $B(x_0, r_0) \subset \Omega$, $\beta_K(x_0, r_0) + \eta_K(x_0, r_0) \le \eps^{(0)}_{\mathrm{mass}}(N, \gamma)$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, $x \in K \cap B(x_0, 9r_0/10)$, and $r \ge \gamma r_0$ with $B(x, 9r/10) \subset B(x_0, 9r_0/10)$, then
\begin{equation}\label{eq:mass-scale}
m_K(x, r) \le C \left(\frac{r_0}{r}\right)^{N-1}\big(m_K(x_0, r_0) + \eta_K(x_0, r_0)\big).
\end{equation}
\item Let $I_1 := \{i \in I_{\mathrm{flat}} : 4 B_i^\sigma \cap B(x_0, r_0/4) \ne \emptyset\}$. Under $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and $\beta_K(x_0, r_0) + \eta_K(x_0, r_0) \le \eps^{(0)}_{\mathrm{mass}}(N, 1/4)$, there exist $\theta_0 = \theta_0(N, \C) \in (0, 1)$ and $C = C(N, \C) \ge 1$ such that for every $i \in I_1$, setting $D_i^\sigma := B(x_i^\sigma, A_0 \sigma(x_i^\sigma))$, there is a deformation competitor $L_i^\sigma = f_i(E)$ of $E$ in $D_i^\sigma$ satisfying
\begin{equation}\label{eq:fav-def}
\HH^{N-1}(E \cap D_i^\sigma) - \HH^{N-1}(L_i^\sigma \cap D_i^\sigma) \ge \theta_0 (r_i^\sigma)^{N-1},
\end{equation}
and
\begin{equation}\label{eq:mass-I1}
m_K(x_0, r_0/4) \le C \left(r_0^{1-N} \sum_{i \in I_1} (r_i^\sigma)^{N-1} + \eta_K(x_0, r_0)\right).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Setting $r_0^x := \max(r, r_0/10)$ (so $B(x, r_0^x) \subset B(x_0, r_0)$ and $\beta_E(x, t) \le \frac{2r_0}{t}\beta_K(x_0, r_0) \le 1/8$ for all $t \in [r, r_0^x]$), Lemma~\ref{lem:eta-scale} and the choice of $\eps^{(0)}_{\mathrm{mass}}(N, \gamma)$ give $\beta_K(x, r) + \eta_K(x, r) \le \bar{\eps}_{\mathrm{flat}}$. Split $R(x, r) = R_1(x, r) \cup R_2(x, r)$ into flatness-stopped and separation-stopped balls for $F = E(x, r)$ (using the sequence-below-$\sigma$ classification of Section~\ref{sec:stopping}). Since flatness stopping depends only on $K$ and $r \le r_0$, $R_1(x, r) \subset R(x_0, r_0) \cap B(x, r)$. On $R_2(x, r)$, Vitali covering by disjoint $B(z_j, M\sigma_F(z_j))$ together with~\eqref{eq:lower-ahlf} and Lemma~\ref{lem:eta-scale} gives
\begin{align*}
\HH^{N-1}(K \cap R_2(x, r))
&\le C_{\mathrm{Ahlf}} \sum_j (4 M \sigma_F(z_j))^{N-1} \\
&\le \frac{C_{\mathrm{Ahlf}} (4M)^{N-1}}{\tau_1}\HH^{N-1}((F \setminus K)\cap B(x, r)) \le C r_0^{N-1}\eta_K(x_0, r_0),
\end{align*}
proving~\eqref{eq:mass-scale}.

(2) Fix $i \in I_1$. By~\eqref{eq:sigma-bound}, $A_0 \sigma(x_i^\sigma) \le r_0/200 < r_0/10$, so by Lemmas~\ref{lem:sep-small}(2), \ref{lem:bilat}, and~\ref{lem:geom-fn}(1), $E$ separates $D_i^\sigma$ and $\beta^{\bil}_E(x_i^\sigma, A_0 \sigma(x_i^\sigma)) \le 2\beta_E(x_i^\sigma, A_0\sigma(x_i^\sigma)) \le 8\tau \le \eps_*$. Meanwhile $\beta^{\bil}_E(x_i^\sigma, \sigma(x_i^\sigma)) \ge \beta_K(x_i^\sigma, \sigma(x_i^\sigma)) \ge \tau$, whereas $4 C_* A_0^{-1/2}(8\tau) = \frac{1}{2}\tau < \tau$ by~\eqref{eq:stop-const1}. Applying~\cite[Lemma~4.1]{LL23} in $D_i^\sigma$ with $\eps = 8\tau$, $a = A_0^{-1}$, and Ahlfors constant $C_{\mathrm{ext}}$ (Lemma~\ref{lem:ext-ahlfors}(2)) yields $\lambda > 0$ and a deformation competitor $L_i^\sigma = f_i(E)$ in $D_i^\sigma$ with
\[
\HH^{N-1}(E \cap D_i^\sigma) - \HH^{N-1}(L_i^\sigma \cap D_i^\sigma) \ge \lambda (A_0\sigma(x_i^\sigma))^{N-1} = \lambda U^{1-N}(r_i^\sigma)^{N-1},
\]
giving~\eqref{eq:fav-def} with $\theta_0 := \lambda U^{1-N}$. For~\eqref{eq:mass-I1}, note from the proof of~(1) at $(x_0, r_0/4)$ that $R_1(x_0, r_0/4) \subset R(x_0, r_0) \cap B(x_0, r_0/4) \subset \bigcup_{i \in I_1} 4 B_i^\sigma \cup \bigcup_{i \in I_{\mathrm{sep}}} 4 B_i^\sigma$; bounding $\HH^{N-1}(K \cap 4 B_i^\sigma) \le C_{\mathrm{Ahlf}}(4 r_i^\sigma)^{N-1}$ and using the disjointness bound on $I_{\mathrm{sep}}$ together with the $R_2(x_0, r_0/4)$ estimate from~(1) gives~\eqref{eq:mass-I1}.
\end{proof}

\begin{proposition}[Decay of the bad mass]\label{prop:mass-decay}
For every $\gamma \in (0, 1]$, set
\[
\eps_{\mathrm{mass}}(N, \gamma) := \frac{\eps^{(0)}_{\mathrm{mass}}(N, \min(\gamma, 1/4))}{4 + 4^{N-1} C_{\mathrm{flat}, N}}.
\]
There exists $C_{\mathrm{mass}} = C_{\mathrm{mass}}(N, \C) \ge 1$ such that if $(u, K)$ is a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h$, and if $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and $\beta_K(x_0, r_0) + \eta_K(x_0, r_0) \le \eps_{\mathrm{mass}}(N, \gamma)$, then
\begin{equation}\label{eq:mass-decay}
m_K(x_0, r_0/4) \le C_{\mathrm{mass}} \big[\omega_u(x_0, r_0) + \beta_K(x_0, r_0) m_K(x_0, r_0) + \eta_K(x_0, r_0) + h(r_0)\big],
\end{equation}
and for all $b \in [\gamma/4, 1/4]$, $m_K(x_0, b r_0) \le C_{\mathrm{mass}} b^{1-N}\big(m_K(x_0, r_0/4) + \eta_K(x_0, r_0)\big)$.
\end{proposition}

\begin{proof}
Select a finite subset $\tilde{I}_1 \subset I_1$ retaining~\eqref{eq:mass-I1} with factor $2C$, and glue the deformations $f_i$ from Lemma~\ref{lem:bad-mass-aux}(2) on the pairwise disjoint balls $D_i^\sigma = B(x_i^\sigma, \delta(x_i^\sigma)/U) \subset B(x_0, r_0/2)$ into a single deformation $f$ of $E$ in $D := \bigcup_{i \in \tilde{I}_1} D_i^\sigma \subset B(x_0, r_0/2)$, setting $L := f(E)$. Defining $\mathcal{U}^L_\pm$ as the union of all connected components of $B(x_0, r_0) \setminus L$ meeting $\Omega^E_\pm \setminus D$, Borsuk's map theorem~\cite[Remark~4.1]{LL23} applied to pairs outside $D$ gives disjoint open sets $\mathcal{U}^L_\pm \subset \Omega^E_\pm \cup D \subset \Omega^E_\pm \cup W = V_\pm$ with $\mathcal{U}^L_\pm \setminus D = \Omega^E_\pm \setminus D$ (hence $\mathcal{U}^L_\pm \setminus B(x_0, r_0/2) = \Omega^E_\pm \setminus B(x_0, r_0/2)$). Selecting $\rho \in \Xi \subset [r_0/2, 3r_0/4]$ by Lemma~\ref{lem:good-radii}, applying~\cite[Lemma~3.1 \& Remark~3.1]{LL23} with $\delta$ (Lemma~\ref{lem:geom-fn}), defining $(v, G)$ componentwise exactly as in Proposition~\ref{prop:defect}, and applying Lemma~\ref{lem:comp-transfer} together with~\eqref{eq:fav-def}--\eqref{eq:mass-I1} and~\eqref{eq:good-radii} yields~\eqref{eq:mass-decay}. Since $\beta_K(x_0, r_0/4) + \eta_K(x_0, r_0/4) \le (4 + 4^{N-1} C_{\mathrm{flat}, N})\eps_{\mathrm{mass}}(N, \gamma) \le \eps^{(0)}_{\mathrm{mass}}(N, \gamma)$, applying~\eqref{eq:mass-scale} on $B(x_0, r_0/4)$ at radius $b r_0 = (4b)(r_0/4)$ with $4b \ge \gamma$ and Lemma~\ref{lem:eta-scale} yields the second estimate.
\end{proof}

\begin{proposition}[Decay of the elastic energy]\label{prop:energy-decay}
For every $b \in (0, 1]$, there exist $C_{\mathrm{el}} = C_{\mathrm{el}}(N, \C) \ge 1$ (independent of $b$) and $C_{\mathrm{el}}^b \ge 1$, $\eps_{\mathrm{el}} > 0$ (depending on $N, \C, b$) such that whenever $(u, K)$ is a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h$, $B(x_0, r_0) \subset \Omega$, $h(r_0) \le \eps_{\mathrm{Ahlf}}$, and $\beta_K(x_0, r_0) \le \eps_{\mathrm{el}}$,
\begin{equation}\label{eq:energy-decay}
\omega_u(x_0, b r_0) \le C_{\mathrm{el}} b\,\omega_u(x_0, r_0) + C_{\mathrm{el}}^b\big[\beta_K(x_0, r_0) m_K(x_0, r_0) + \eta_K(x_0, r_0) + h(r_0)\big].
\end{equation}
\end{proposition}

\begin{proof}
For $b \in [1/2, 1]$, \eqref{eq:energy-decay} is immediate from $\omega_u(x_0, b r_0) \le b^{1-N}\omega_u(x_0, r_0)$. For $b \in (0, 1/2)$, adapting~\cite[Proposition~5.3]{LL23} and~\cite[Section~4.9]{FLS25reg}, suppose for contradiction that for a large constant $C_{\mathrm{el}} = C_{\mathrm{el}}(N, \C)$ (chosen below) there exist Griffith local almost-minimizers $(u_n, K_n)$ rescaled to $B_1$ (with normalized energy $\omega_n := \omega_{u_n}(0, 1) > 0$, $\tilde{u}_n := \omega_n^{-1/2} u_n$ satisfying $\int_{B_1 \setminus K_n} |e(\tilde{u}_n)|^2 = 1$ and $\int_{B_b \setminus K_n} |e(\tilde{u}_n)|^2 > C_{\mathrm{el}} b^N$) such that $\beta_n := \beta_{K_n}(0, 1) \to 0$, $\eta_n := \eta_{K_n}(0, 1) \to 0$, and $\omega_n^{-1}(\beta_n m_n + \eta_n + h_n(1)) \to 0$. For each $n$, let $E_n \in \mathcal{C}_{\mathrm{sep}}(K_n; B_1; P_n)$ be a minimal separating extension of $K_n$ in $B_1$ with an optimal hyperplane $P_n \in \mathcal{P}_{\mathrm{opt}}(K_n; 0, 1)$ for $E_n$ (unit normal $\nu_n \in S^{N-1}$). Passing to a subsequence so $\nu_n \to \nu_0 \in S^{N-1}$, rotate coordinates once so that $\nu_0 = e_N$ and $P_0 := \nu_0^\perp = \{x_N = 0\}$, replacing $\C$ by the rotated constant elasticity tensor (still denoted $\C$, preserving~\eqref{eq:ellipticity} and major/minor symmetry). Then $E_n \subset \{x \in B_1 : |x_N| \le \tau_n\}$ with slab half-width $\tau_n := \beta_n + |\nu_n - e_N| \to 0$.

\emph{Step 1 (Weak limit and elliptic system).} Fix mean rigid motions $a_n^\pm$ of $\tilde{u}_n$ on the strictly interior caps $D^\pm_{1/4}(0, 3/4) \Subset B_1 \setminus P_0$. By Korn--Poincar\'e on $D^\pm_t(0, 1 - t)$ ($t > 0$) and diagonalization, $\tilde{u}_n - a_n^\pm \rightharpoonup u$ weakly in $H^1_{\mathrm{loc}}(B_1 \setminus P_0; \R^N)$ and strongly in $L^2_{\mathrm{loc}}(B_1 \setminus P_0; \R^N)$, with $\int_{B_1 \setminus P_0} |e(u)|^2\,dx \le 1$. Let $\Omega^n_\pm$ be the connected components of $B_1 \setminus E_n$ containing $D^\pm_{1/2}(0, 1; P_0)$ (for large $n$ where $\tau_n < 1/4$). For any $\varphi \in H^1(B_1 \setminus P_0; \R^N)$ vanishing outside $B_{9/10}$, define $\varphi_n(x) := \varphi(x', |x_N|)$ on $\Omega^n_+$, $\varphi(x', -|x_N|)$ on $\Omega^n_-$, and $0$ elsewhere. Because $E_n \subset \{|x_N| \le \tau_n\}$ and $\tau_n \to 0$, the slab $\{|x_N| \le \tau_n\}$ has vanishing $\LL^N$-measure, so $e(\varphi_n) \to e(\varphi)$ strongly in $L^2(B_1 \setminus P_0)$. Applying Lemma~\ref{lem:comp-transfer} to $(u_n + t \omega_n^{1/2} \varphi_n, E_n)$ ($t \in \R$), dividing by $\omega_n$, letting $n \to \infty$ (using $\omega_n^{-1}(\eta_n + h_n(1)) \to 0$), and differentiating at $t = 0$ (using major symmetry of $\C$) gives $\int_{B_1 \setminus P_0} \C e(u) : e(\varphi)\,dx = 0$.

On each flat half-ball $B^\pm_{9/10}$, subtracting the mean rigid motion $a^\pm$ of $u$ on $B^\pm_{7/8}$ (so $\hat{u} := u - a^\pm$ satisfies $\|\hat{u}\|_{H^1(B^\pm_{7/8})} \le C_N \|e(u)\|_{L^2(B^\pm_{7/8})} \le C_N$ by Korn--Poincar\'e and leaves $e(u)$ unchanged), $\hat{u}$ solves the constant-coefficient linear elasticity system $\divg(\C e(\hat{u})) = 0$ with homogeneous traction-free Neumann condition $\C e(\hat{u}) e_N = 0$ on $P_0$. For any $1 \le j \le N - 1$, testing with tangential difference quotients $D^{-h}_j(\eta^2 D^h_j \hat{u})$ (for fixed cutoffs $\eta \in C_c^\infty(B_{7/8})$ and small shifts $|h|$) and applying Korn's inequality with zero Dirichlet data on the curved boundary $(\partial B_{7/8})^\pm$ yields uniform $L^2$ bounds on all tangential derivatives $D^\alpha_{\mathrm{tan}} \nabla \hat{u}$ on $B^\pm_{3/4}$; by~\eqref{eq:ellipticity}, the acoustic tensor $A_{ij} := \C_{iNjN}$ is strictly positive-definite (since $A v \cdot v = \C(v \odot e_N) : (v \odot e_N) \ge \frac{c_0}{2}|v|^2$), so the PDE
\[
\C_{iNjN}\partial_{NN} \hat{u}^j = -\sum_{(\alpha,\beta) \ne (N,N)} \C_{i\alpha j\beta}\partial_{\alpha\beta} \hat{u}^j
\]
inductively recovers all normal derivatives $\partial_N^k \hat{u}$ in $L^2(B^\pm_{5/8})$ up to order $k = \lfloor N/2 \rfloor + 2$. Sobolev embedding (cf.~\cite[Theorem~4.11 \& Remark~4.13]{GM12}) then yields
\[
\|e(u)\|_{L^\infty(B_{1/2} \setminus P_0)}^2 \le C_1(N, \C)\int_{B_1 \setminus P_0} |e(u)|^2\,dx \le C_1(N, \C),
\]
whence $\int_{B_b \setminus P_0} |e(u)|^2\,dx \le C_1(N, \C)\omega_N b^N$.

\emph{Step 2 (No energy concentration on $P_0$).} Pass to a subsequence so $\mu_n := |e(\tilde{u}_n)|^2 \LL^N \llcorner (B_1 \setminus K_n) \rightharpoonup^* \mu$ on $B_1$ (with $\mu(B_1) \le 1$). Standard interior cut-off competitors $\varphi(u + a_n^\pm) + (1 - \varphi)\tilde{u}_n$ on balls compactly inside $B_1 \setminus P_0$ (evaluated in the $\C$-quadratic norm and using~\eqref{eq:ellipticity}, as in~\cite[Proposition~5.3, Step~3]{LL23}) show $\mu \llcorner (B_1 \setminus P_0) = |e(u)|^2 \LL^N$. To show $\mu(P_0 \cap B_{1/2}) = 0$, fix $\eps > 0$, choose an integer $K > 10/\eps$, and partition $[1/2, 3/4]$ into $K$ equal subintervals $J_1, \dots, J_K$. Since adjacent closed annuli share at most one boundary sphere, we have $\sum_{j=1}^K \mu(\{x : |x| \in \overline{J_j}\}) \le 2\mu(B_1) \le 2$, so at most $2/\eps < K/5$ of the closed annuli $\{x : |x| \in \overline{J_j}\}$ can have $\mu$-measure $\ge \eps$, whereas the good-radius set $\Xi_n \subset [1/2, 3/4]$ of Lemma~\ref{lem:good-radii} satisfies $\LL^1(\Xi_n) \ge \frac{1}{2}\LL^1([1/2, 3/4])$. By pigeonhole, passing to a subsequence there exists a fixed index $j_*$ with $\mu(\{x : |x| \in \overline{J_{j_*}}\}) \le \eps$ and radii $\rho_n \in \Xi_n \cap J_{j_*}$ converging to $\rho_\infty \in \overline{J_{j_*}}$; in particular $\mu(\partial B_{\rho_\infty}) \le \eps$.

Adapting~\cite[Proposition~5.3, Step~3, pp.~38--41]{LL23} to $E_n$, fix $a \in (0, 1/16)$ and enlarge $\delta_n$ on $E_n \cap \overline{B_{3/4}}$ to the $1$-Lipschitz geometric function $\tilde{\delta}_n(x) := \max\{\delta_n(x),\, \min(a, (\rho_n - |x|)_+)\}$. Since $\max_i r_i^{\sigma_n} \to 0$ as $\beta_n + \eta_n \to 0$ by~\eqref{eq:sigma-bound}, for large $n$ we have $\tilde{\delta}_n \le a$ everywhere, $\tilde{\delta}_n(x) = a$ on $E_n \cap B_{\rho_n - a}$, and whenever $x \in E_n \cap \overline{B_{\rho_n}}$ satisfies $B(x, 50\tilde{\delta}_n(x)/U) \cap \partial B_{\rho_n} \ne \emptyset$, the strict inequality $\frac{50}{U}(\rho_n - |x|) < \rho_n - |x|$ for $|x| < \rho_n$ (and $(\rho_n - |x|)_+ = 0$ on $\partial B_{\rho_n}$) forces $\tilde{\delta}_n(x) = \delta_n(x)$ (and conversely $\tilde{\delta}_n \ge \delta_n$), so $Z_{\tilde{\delta}_n} = Z_{\delta_n} \subset \bigcup_{i \in I(\rho_n)} 10 B_i^{\sigma_n}$ is unchanged. Apply~\cite[Lemma~3.1 \& Remark~3.2]{LL23} to $(\tilde{u}_n, E_n)$ with $\tilde{\delta}_n$ and $\rho_n$ to obtain extensions $v_n^\pm \in LD_{\mathrm{loc}}(V_n^\pm)$ and relatively closed sets $W(\tilde{\delta}_n) \subset S_n^\pm \subset W_{10}(\tilde{\delta}_n)$ with $v_n^\pm = \tilde{u}_n$ on $V_n^\pm \setminus S_n^\pm$ and
\[
\sum_{\pm} \int_{S_n^\pm \setminus Z_{\delta_n}} |e(v_n^\pm)|^2\,dx \le C_N \int_{\mathcal{D}_n} |e(\tilde{u}_n)|^2\,dx,
\]
where $\mathcal{D}_n := B_{\rho_n} \cap \bigcup_{x \in E_n \cap \overline{B_{\rho_n}}} \{y \in B(x, 50\tilde{\delta}_n(x)/U) : \dist(y, E_n) \ge \tilde{\delta}_n(x)/U\}$. By bilateral convergence $E_n \to P_0$, for large $n$ the inner tube $T_a := B_{\rho_n - 2a} \cap \{|x_N| < a/(2U)\}$ lies inside $W(\tilde{\delta}_n)$ (every point of $T_a$ is within $\frac{3a}{4U}$ of $E_n \cap B_{\rho_n - a}$), while every $y \in \mathcal{D}_n$ satisfies $|y_N| \le 2a$ and, if $|y| < \rho_n - 2a$, $\dist(y, E_n) \ge a/U$ (so $y \notin T_a$). Thus $\mathcal{D}_n \subset \big((B_{\rho_n} \cap \{|x_N| \le 2a\}) \setminus T_a\big) \cup (B_{\rho_n} \setminus B_{\rho_n - 2a})$. Keep the crack $G_n := E_n \cup \bigcup_{i \in I(\rho_n)} \partial(10 B_i^{\sigma_n})$ and define $v_n := v_n^\pm$ on $\Omega^n_\pm \setminus \bigcup_{i \in I(\rho_n)} 10 B_i^{\sigma_n}$, $v_n := 0$ on $\bigcup_{i \in I(\rho_n)} 10 B_i^{\sigma_n}$ and on every component of $B_{\rho_n} \setminus (G_n \cup \Omega^n_+ \cup \Omega^n_-)$, and $v_n := \tilde{u}_n$ elsewhere. Restoring the factor $\omega_n^{1/2}$, applying Lemma~\ref{lem:comp-transfer} (canceling the identical $\C$-energy where $v_n = \tilde{u}_n$ before using~\eqref{eq:ellipticity}), dividing by $\omega_n$, and noting that the wall and transfer errors $\omega_n^{-1}(\beta_n m_n + \eta_n + h_n(1)) \to 0$ vanish as $n \to \infty$, we obtain
\begin{align*}
\int_{T_a \setminus K_n} |e(\tilde{u}_n)|^2\,dx
&\le C(N, \C) \int_{(B_{\rho_n} \cap \{|x_N| \le 2a\}) \setminus T_a} |e(\tilde{u}_n)|^2\,dx \\
&\quad + C(N, \C) \int_{B_{\rho_n} \setminus B_{\rho_n - 2a}} |e(\tilde{u}_n)|^2\,dx + o(1).
\end{align*}
Since $|\rho_n - \rho_\infty| < a$ for all large $n$, we have $B_{\rho_n} \setminus B_{\rho_n - 2a} \subset \overline{B_{\rho_\infty + a}} \setminus B_{\rho_\infty - 3a}$ and $T_a' := B_{\rho_\infty - 3a} \cap \{|x_N| < a/(3U)\} \subset T_a$. Passing to $n \to \infty$ (via lower semicontinuity on the open tube $T_a'$ and upper semicontinuity on the compactly contained closed sets in $B_1$) yields
\begin{align*}
\mu(P_0 \cap B_{\rho_\infty - 3a})
&\le C(N, \C)\,\mu\big((\overline{B_{\rho_\infty + a}} \cap \{|x_N| \le 2a\}) \setminus T_a'\big) \\
&\quad + C(N, \C)\,\mu\big(\overline{B_{\rho_\infty + a}} \setminus B_{\rho_\infty - 3a}\big).
\end{align*}
Let $S_a := (\overline{B_{\rho_\infty + a}} \cap \{|x_N| \le 2a\}) \setminus T_a'$. For every $x \in B_1 \setminus \partial B_{\rho_\infty}$, we have $\mathbf{1}_{S_a}(x) = 0$ for all sufficiently small $a > 0$ (if $|x| > \rho_\infty$, take $a < |x| - \rho_\infty$; if $|x| < \rho_\infty$ and $x_N \ne 0$, take $a < |x_N|/2$; if $|x| < \rho_\infty$ and $x_N = 0$, then $x \in T_a'$ for $a < (\rho_\infty - |x|)/3$). Since $\mu(B_1) < \infty$, dominated convergence yields $\limsup_{a \to 0^+} \mu(S_a) \le \mu(\partial B_{\rho_\infty})$, while the nested sets $\overline{B_{\rho_\infty + a}} \setminus B_{\rho_\infty - 3a}$ decrease to $\partial B_{\rho_\infty}$. Letting $a \to 0^+$ therefore gives $\mu(P_0 \cap B_{\rho_\infty}) \le 2 C(N, \C)\,\mu(\partial B_{\rho_\infty}) \le 2 C(N, \C)\eps$. Letting $\eps \to 0$ gives $\mu(P_0 \cap B_{1/2}) = 0$, hence $\lim_{n \to \infty} \int_{B_b \setminus K_n} |e(\tilde{u}_n)|^2\,dx = \int_{B_b \setminus P_0} |e(u)|^2\,dx \le C_1(N, \C)\omega_N b^N$, contradicting $> C_{\mathrm{el}} b^N$ once $C_{\mathrm{el}} > C_1(N, \C)\omega_N$.
\end{proof}

\section{Joint Smallness, Initialization, and Proof of Main Results}\label{sec:main}

Adapting the joint-smallness and initialization scheme of~\cite{FLS25reg} to arbitrary dimension $N \ge 2$ (replacing the 2D $\beta \le C\sqrt{\lambda}$ estimate by Proposition~\ref{prop:defect} and~\cite[Lemma~4.1]{LL23}), we now prove Theorem~\ref{thm:main} and Corollary~\ref{cor:partial-reg}.

\begin{lemma}[Joint smallness at all scales]\label{lem:joint-small}
For every $\eps_1 > 0$, there exists $\eps_2 = \eps_2(N, \C, \eps_1) \in (0, \eps_1]$ such that if $(u, K)$ is a Griffith local almost-minimizer in $\Omega \subset \R^N$ with $B(x_0, r_0) \subset \Omega$ and
\begin{equation}\label{eq:joint-hyp}
\beta_K(x_0, r_0) + \omega_u(x_0, r_0) + m_K(x_0, r_0) + \eta_K(x_0, r_0) + J_u(x_0, r_0)^{-1} + h(r_0) \le \eps_2,
\end{equation}
then for every $0 < r \le r_0$,
\begin{equation}\label{eq:joint-conc}
\beta_K(x_0, r) + \omega_u(x_0, r) + m_K(x_0, r) + \eta_K(x_0, r) + J_u(x_0, r)^{-1} + h(r) \le \eps_1.
\end{equation}
\end{lemma}

\begin{proof}
We fix the constants in the order $b \to \eps^* \to \delta_1 \to \lambda_{\mathrm{LL}} \to \delta_2 \to \delta_3 \to \delta_4 \to \kappa_{\mathrm{hole}} \to \delta_5$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Fix $b = b(N, \C) \in (0, 1)$ with $b \le \kappa_0/2 = \frac{1}{2}10^{-6}$, $8 C_* \kappa_0^{-3/2} \sqrt{b} \le 1$, $C_{\mathrm{el}} b \le 1/4$, and $2 b^{1/2} \le 1$.
\item Fix $\eps^* = \eps^*(N, \C) \in (0, 1/2)$ with
\begin{multline*}
\eps^* \le \min\Big\{\eps_{\mathrm{el}}(b),\; \eps_{\mathrm{hole}}(b),\; \frac{1}{2}\eps_{\mathrm{mass}}(b),\; \frac{1}{2}\eps^{\lambda=1}_{\mathrm{jump}},\; \frac{1}{2}\eps^{\gamma=b}_{\mathrm{jump}},\\
\eps_{\mathrm{flat}},\; \eps_{\mathrm{Ahlf}},\; \frac{\kappa_0 \eps_*}{2},\; \frac{b^{N-1}}{4 C_{\mathrm{mass}}^2},\; \frac{b^{N-1}}{16 C_{\mathrm{mass}}^2 C_{\mathrm{el}}^b}\Big\}.
\end{multline*}
\item Fix $\delta_1 \in (0, \eps^*]$ small enough (depending only on $\eps_1, N, \C$) that the interpolation bounds across $[b^{k+1} r_0, b^k r_0]$ at the end of the proof yield~\eqref{eq:joint-conc}, and let
\[
\lambda_{\mathrm{LL}} := \lambda\big(N, C_{\mathrm{ext}}, 2\kappa_0^{-1}\delta_1, \kappa_0^{-1} b\big) > 0
\]
be the constant from~\cite[Lemma~4.1]{LL23} with $\eps = 2\kappa_0^{-1}\delta_1 \le \eps_*$ and $a = \kappa_0^{-1} b \le 1/2$.
\item Choose $\delta_2 \in (0, \delta_1]$ so that $C_{\mathrm{def}} \delta_1 \delta_2 \le \frac{1}{4}\lambda_{\mathrm{LL}}\kappa_0^{N-1}$ and $C_{\mathrm{def}}\frac{\delta_2 b^{N-1}}{4 C_{\mathrm{mass}}^2} \le \frac{1}{4}\lambda_{\mathrm{LL}}\kappa_0^{N-1}$.
\item Set $\delta_3 := \frac{\delta_2 b^{N-1}}{4 C_{\mathrm{mass}}^2} \le \delta_2$.
\item Choose $\delta_4 \in (0, \delta_3]$ with
\[
\delta_4 \le \min\!\left(\frac{\delta_2 b^{N-1}}{8 C_{\mathrm{mass}}^2},\; \frac{\delta_3}{4 C_{\mathrm{el}}^b},\; \frac{\lambda_{\mathrm{LL}}\kappa_0^{N-1}}{4 C_{\mathrm{def}}}\right).
\]
\item Set $\kappa_{\mathrm{hole}} := \frac{b^{N-1}\delta_4}{2 C_{\mathrm{flat}, N}}$, and choose $\delta_5 \in (0, \delta_4]$ with $\delta_5 \le \delta_{\mathrm{hole}}(N, \C, \kappa_{\mathrm{hole}})$ from Proposition~\ref{prop:hole-filling}.
\end{enumerate}

We verify that the five inequalities $\beta_K \le \delta_1$, $m_K \le \delta_2$, $\omega_u \le \delta_3$, $\eta_K \le \delta_4$, and $J_u^{-1} + h \le \delta_5$ at scale $r_0$ persist at scale $b r_0$:
\begin{itemize}
\item \emph{Bad mass:} By Proposition~\ref{prop:mass-decay},
\[
m_K(x_0, b r_0) \le C_{\mathrm{mass}}^2 b^{1-N}(\delta_3 + \delta_1 \delta_2 + 2\delta_4 + \delta_5) \le \left(\frac{1}{4} + \frac{1}{4} + \frac{1}{4} + \frac{1}{8}\right)\delta_2 < \delta_2.
\]
\item \emph{Energy:} By Proposition~\ref{prop:energy-decay} and $\delta_2 = 4 C_{\mathrm{mass}}^2 b^{1-N} \delta_3$,
\[
\omega_u(x_0, b r_0) \le \frac{1}{4}\delta_3 + C_{\mathrm{el}}^b\big(4 C_{\mathrm{mass}}^2 b^{1-N}\delta_1 \delta_3 + \delta_4 + \delta_5\big) \le \left(\frac{1}{4} + \frac{1}{4} + \frac{1}{4} + \frac{1}{4}\right)\delta_3 = \delta_3.
\]
\item \emph{Flatness:} By Proposition~\ref{prop:defect}, for every deformation competitor $L$ of $E(x_0, r_0)$ in $B(x_0, \kappa_0 r_0)$,
\begin{align*}
\HH^{N-1}(E \cap B(x_0, \kappa_0 r_0)) &- \HH^{N-1}(L \cap B(x_0, \kappa_0 r_0)) \\
&\le C_{\mathrm{def}}(\delta_3 + \delta_1\delta_2 + \delta_4 + \delta_5) r_0^{N-1} \le \lambda_{\mathrm{LL}}(\kappa_0 r_0)^{N-1}.
\end{align*}
Since $E$ separates $B(x_0, \kappa_0 r_0)$ (Lemma~\ref{lem:sep-small}(1)) and $\beta^{\bil}_E(x_0, \kappa_0 r_0) \le 2\kappa_0^{-1}\delta_1 = \eps \le \eps_*$ (Lemma~\ref{lem:bilat}), \cite[Lemma~4.1]{LL23} yields $\beta_K(x_0, b r_0) \le \beta^{\bil}_E(x_0, a\kappa_0 r_0) \le 4 C_* \sqrt{a}\eps = 8 C_* \kappa_0^{-3/2} \sqrt{b}\,\delta_1 \le \delta_1$.
\item \emph{Holes:} By Proposition~\ref{prop:hole-filling}(1)--(2), $\eta_K(x_0, r_0) \le \kappa_{\mathrm{hole}}$ and $\eta_K(x_0, b r_0) \le C_{\mathrm{flat}, N} b^{1-N}\kappa_{\mathrm{hole}} = \frac{1}{2}\delta_4 < \delta_4$.
\item \emph{Jump and gauge:} By Proposition~\ref{prop:jump-scale}(1), $J_u(x_0, b r_0)^{-1} + h(b r_0) \le 2 b^{1/2} J_u(x_0, r_0)^{-1} + h(r_0) \le \delta_5$.
\end{itemize}
Iterating across $b^k r_0$ ($k \ge 0$) and interpolating to every $r \in [b^{k+1} r_0, b^k r_0]$ via the scaling bounds (Lemma~\ref{lem:eta-scale}, Proposition~\ref{prop:jump-scale}, and Lemma~\ref{lem:bad-mass-aux}(1) at $\gamma = b$ on the full interval $[b, 1]$) yields~\eqref{eq:joint-conc} by our choice of $\delta_1$ in~(3) with $\eps_2 := \delta_5$.
\end{proof}

\begin{lemma}[Initialization]\label{lem:init}
For every $\eps_3 > 0$, there exist $\eps_4 = \eps_4(N, \C, \eps_3) \in (0, \eps_3]$ and $\theta = \theta(N, \C, \eps_3) \in (0, 1)$ such that if $(u, K)$ is a Griffith local almost-minimizer in $\Omega \subset \R^N$ with elasticity tensor $\C$ and gauge $h$, $x_0 \in K$, $B(x_0, r_0) \subset \Omega$, and $\beta_K(x_0, r_0) + J_u(x_0, r_0)^{-1} + h(r_0) \le \eps_4$, then
\[
\beta_K(x_0, \theta r_0) + \omega_u(x_0, \theta r_0) + m_K(x_0, \theta r_0) + \eta_K(x_0, \theta r_0) + J_u(x_0, \theta r_0)^{-1} + h(\theta r_0) \le \eps_3.
\]
\end{lemma}

\begin{proof}
Set $\delta_1 := \min(1, \eps_3/6)$, choose $\delta_2 \in (0, \delta_1]$ small enough (depending only on $N, \C, \delta_1$), and put $b := \frac{1}{2}\delta_2 C_{\mathrm{el}}^{-1}\bar{C}_{\mathrm{Ahlf}}^{-1}$ and $\theta := b/4$. Fix $\lambda = \lambda(N, \C) \ge 1$ large enough that $\eps^\lambda_{\mathrm{jump}} \ge \bar{C}_{\mathrm{Ahlf}}$. Choose $\delta_3 > 0$ small enough depending on $N, \C, \delta_2$, and then choose $\eps_4 > 0$ small enough depending on $N, \C, \delta_2, \delta_3$ so that
\begin{multline*}
\eps_4 \le \min\!\Big(1/\lambda,\, \eps_{\mathrm{Ahlf}},\, \eps_{\mathrm{hole}}(b),\, \eps_{\mathrm{el}}(b),\, \eps^{\gamma=\theta}_{\mathrm{jump}},\\
\tfrac{1}{4}b\delta_2,\, \tfrac{1}{4}b\eps_{\mathrm{mass}}(1/4),\, \delta_{\mathrm{hole}}(N, \C, \delta_3 \delta_2^{N-1})\Big)
\end{multline*}
and $C_{\mathrm{el}}^b(2 C_{\mathrm{Ahlf}}\eps_4 + \delta_3\delta_2^{N-1}) \le \frac{1}{2}\delta_2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item By Proposition~\ref{prop:hole-filling}(1), $\eta_K(x_0, r_0) \le \delta_3 \delta_2^{N-1}$.
\item By Proposition~\ref{prop:energy-decay} and~\eqref{eq:energy-ahlf} ($\omega_u \le \bar{C}_{\mathrm{Ahlf}}$, $m_K \le C_{\mathrm{Ahlf}}$), $\omega_u(x_0, b r_0) \le \frac{1}{2}\delta_2 + C_{\mathrm{el}}^b(C_{\mathrm{Ahlf}}\eps_4 + \delta_3\delta_2^{N-1} + \eps_4) \le \delta_2$.
\item By Lemma~\ref{lem:eta-scale},
\[
\eta_K(x_0, b r_0) \le C_{\mathrm{flat}, N} b^{1-N}\delta_3\delta_2^{N-1} = C_{\mathrm{flat}, N}(2 C_{\mathrm{el}}\bar{C}_{\mathrm{Ahlf}})^{N-1}\delta_3 \le \tfrac{1}{4}\min(\delta_2, \eps_{\mathrm{mass}}(1/4));
\]
also $\beta_K(x_0, b r_0) \le b^{-1}\eps_4 \le \frac{1}{4}\min(\delta_2, \eps_{\mathrm{mass}}(1/4))$ and $h(b r_0) \le \eps_4 \le \frac{1}{4}\delta_2$. Proposition~\ref{prop:mass-decay} in $B(x_0, b r_0)$ gives $m_K(x_0, \theta r_0) \le 3 C_{\mathrm{mass}} C_{\mathrm{Ahlf}}\delta_2 \le \delta_1$.
\item At $\theta r_0 = b r_0/4$, scaling yields $\eta_K(x_0, \theta r_0) \le C_{\mathrm{flat}, N} 4^{N-1}\delta_2$, $\omega_u(x_0, \theta r_0) \le 4^{N-1}\delta_2$, $\beta_K(x_0, \theta r_0) \le 4\delta_2$, and $h(\theta r_0) \le \eps_4 \le \delta_1$. Since $J_u(x_0, r_0) \ge \eps_4^{-1} \ge \lambda$, $\beta_K(x_0, r_0) \le \eps^{\gamma=\theta}_{\mathrm{jump}}$, and $\omega_u(x_0, r_0) \le \bar{C}_{\mathrm{Ahlf}} \le \eps^\lambda_{\mathrm{jump}}$, Proposition~\ref{prop:jump-scale}(1) gives $J_u(x_0, \theta r_0)^{-1} \le 2\theta^{1/2}\eps_4 \le \delta_1$. Taking $\delta_2$ small enough makes all six terms $\le \delta_1 \le \eps_3/6$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By translation and rescaling $(x, u) \mapsto (x_0 + r_0 x, r_0^{-1/2} u(x_0 + r_0 x))$ (which replaces the gauge $h(t)$ by $\tilde{h}(t) := h(r_0 t) = h(r_0) t^\alpha$ while preserving $\beta_K$, $J_u$, and $\omega_u$), we assume without loss of generality that $x_0 = 0$ and $r_0 = 1$.

\medskip\noindent\textbf{Step 1: Vanishing $\eta_K, m_K$ and power decay of $\omega_u$.}
Fix $b_1 = b_1(N, \C, \alpha) \in (0, 1/2)$ with $C_{\mathrm{el}} b_1 \le b_1^\alpha / 2$. Choose $\eps_1 > 0$ smaller than $\eps_{\mathrm{Ahlf}}$, $\eps_{\mathrm{van}}$, $\eps_{\mathrm{el}}(b_1)$, $\eps_{\mathrm{flat}}$, $\eps_{\mathrm{hole}}(1/2)$, $\eps_{\mathrm{mass}}(1/2)/2$, $\eps^{\lambda=1}_{\mathrm{jump}}$, $\eps^{\gamma=1/2}_{\mathrm{jump}}$, $b_1^\alpha/(2 C_{\mathrm{el}}^{b_1})$, $\frac{1}{16}10^{-8}$, and small enough for Step~2 below (depending only on $N, \C, \alpha$). Let $\eps_2$ be given by Lemma~\ref{lem:joint-small} for $\eps_1$, set $\eps_3 := \min(\eps_2/(2 C_{\mathrm{shift}}), \eps_1)$ (where $C_{\mathrm{shift}}$ combines the shifting bounds of Lemma~\ref{lem:eta-scale}, Proposition~\ref{prop:jump-scale}(2), and Lemma~\ref{lem:bad-mass-aux}(1) at radius $1/2$), and let $\eps_0 := \eps_4$, $\theta$ be given by Lemma~\ref{lem:init} for $\eps_3$.

Setting $\bar{r}_0 := \theta$ and $r_2 := \bar{r}_0 / 160$, Lemma~\ref{lem:init}, shifting to every $x \in K \cap B(0, \bar{r}_0/4)$, Lemma~\ref{lem:joint-small}, and Lemma~\ref{lem:vanishing} imply that for every $x \in K \cap B(0, r_2)$ and every $0 < r \le r_2$,
\begin{equation}\label{eq:all-small}
m_K(x, r) = \eta_K(x, r) = 0 \quad (\text{so } K \text{ separates } B(x, r)), \qquad \beta_K(x, r) + \omega_u(x, r) + h(r) \le \eps_1,
\end{equation}
and by Lemma~\ref{lem:bilat}, $\beta^{\bil}_K(x, r) \le 2\beta_K(x, r) \le 2\eps_1 \le \frac{1}{8} 10^{-8}$. Applying Proposition~\ref{prop:energy-decay} with $m_K = \eta_K = 0$ gives $\omega_u(x, b_1 r) \le \frac{1}{2} b_1^\alpha \omega_u(x, r) + C_{\mathrm{el}}^{b_1} h(r)$, and induction across $b_1^k r_2$ (as in~\cite[Proposition~6.1]{LL23}) yields
\begin{equation}\label{eq:omega-power}
\omega_u(x, r) \le D \eps_1 \left(\frac{r}{\bar{r}_0}\right)^\alpha \qquad \forall x \in K \cap B(0, r_2), \quad \forall r \in (0, r_2],
\end{equation}
with $D := 160^\alpha b_1^{-(N-1+\alpha)}(1 + 2 C_{\mathrm{el}}^{b_1} b_1^{-\alpha})$ depending only on $N, \C, \alpha$.

\medskip\noindent\textbf{Step 2: Direct perimeter almost-minimality and $C^{1,\alpha/2}$ regularity in all dimensions.}
Let $\Omega^+$ and $\Omega^-$ be the connected components of $B(0, r_2) \setminus K$ containing the polar caps $D^\pm_{2\eps_1 r_2}(0, r_2)$. Because $\beta^{\bil}_K(x, r) \le 2\eps_1$ for all $x \in K \cap B(0, r_2)$ and $0 < r \le r_2$, the constant geometric function $\delta \equiv 0$ (with tolerance $\tau_{\mathrm{LL}} := 16\eps_1 \le 10^{-8}$, matching~\cite[Definition~2.4 \& (3.2)]{LL23}) has empty tube $W = \emptyset$, so~\cite[Lemma~3.3(iii)]{LL23} (whose polar caps of thickness $\tau_{\mathrm{LL}} U r$ lie inside and intersect the larger crack-free caps of thickness $2\eps_1 r$, identifying the two components consistently across any optimal hyperplane choice via~\cite[Remark~2.8]{LL23}) yields two consequences: (a) $B(0, r_2/2) \setminus K = (\Omega^+ \cup \Omega^-) \cap B(0, r_2/2)$, and (b) at every $x \in K \cap B(0, r_2/2)$ and every $r \in (0, r_2/4]$, opposite polar caps of $B(x, r)$ lie in $\Omega^+$ and $\Omega^-$, so both $\Omega^+$ and $B(0, r_2/2) \setminus \Omega^+$ have uniform positive lower Lebesgue density $c_{\mathrm{vol}}(N) > 0$ at $x$, hence $K \cap B(0, r_2/2) \subset \partial^e \Omega^+ \cap B(0, r_2/2)$. Since $\partial \Omega^+ \cap B(0, r_2/2) \subset K$ has finite $\HH^{N-1}$-measure, \cite[Theorem~3.61 \& Proposition~3.62]{AFP00} imply that $\Omega^+$ has finite perimeter in $B(0, r_2/2)$, $\HH^{N-1}((K \setminus \partial^* \Omega^+) \cap B(0, r_2/2)) = 0$, $K \cap B(0, r_2/2) = \spt(\|D\chi_{\Omega^+}\|) \cap B(0, r_2/2)$, and
\begin{equation}\label{eq:perim-eq-K}
P(\Omega^+; V) = \HH^{N-1}(K \cap V) \qquad \text{for every open } V \subset B(0, r_2/2).
\end{equation}

Set $r_* := r_2 / (100 U) = \bar{r}_0 / (16000 U)$. We prove that $\Omega^+$ is a perimeter almost-minimizer in $B(0, r_*)$: for every ball $B(z, r) \subset B(0, r_*)$ and every measurable set $F \subset \R^N$ with $F \triangle \Omega^+ \Subset B(z, r)$,
\begin{equation}\label{eq:tamanini-am}
P(\Omega^+; B(z, r)) \le P(F; B(z, r)) + \Lambda r^{N-1+\alpha}, \qquad \Lambda := C_1(N, \C, \alpha) U^{N-1+\alpha} \eps_1 \bar{r}_0^{-\alpha},
\end{equation}
where $C_1(N, \C, \alpha) := 2 C_0 C_N D \cdot 48^{N-1+\alpha} + 32^{N-1+\alpha}$. If $B(z, r) \cap K = \emptyset$, then $\Omega^+$ is constant on $B(z, r)$, so $P(\Omega^+; B(z, r)) = 0 \le P(F; B(z, r))$ trivially; likewise~\eqref{eq:tamanini-am} is trivial if $P(F; B(z, r)) = \infty$. Assume now $B(z, r) \cap K \ne \emptyset$ and $P(F; B(z, r)) < \infty$, and pick $x \in K \cap B(z, r)$, so $B(z, 2r) \subset B(x, 4r)$. Set $R := 48 U r$ and $\rho_{\mathrm{ext}} := 32 U r$ (noting $B(x, R) \Subset B(0, r_2/2)$ since $r \le r_*$ and $|x| + R < r_* + 48 U r_* < 0.49 r_2 < r_2/2$). Let $\Omega^\pm_x$ be the connected components of $B(x, R) \setminus K$ containing the polar caps of $B(x, R)$; because both $\Omega^+$ and $\Omega^-$ meet arbitrarily small balls around $x \in K$ while $\Omega^\pm_x$ exhaust $B(x, \rho_{\mathrm{ext}}) \setminus K$ (by~\cite[Lemma~3.3(iii)]{LL23} with $\delta \equiv 0$), the two local components carry distinct global labels, so we may orient them with $\Omega^\pm_x \cap B(x, \rho_{\mathrm{ext}}) = \Omega^\pm \cap B(x, \rho_{\mathrm{ext}})$. Define the $1$-Lipschitz geometric function $\delta_1(w) := \max(8 U r - |w - x|, 0)$ on $K \cap \overline{B(x, 3R/4)}$ (tolerance $\tau_{\mathrm{LL}} = 16\eps_1 \le 10^{-8}$). Because $\delta_1 \equiv 0$ outside $B(x, 8 U r)$, we have $B(x, 8 U r + 50\cdot 8r) \Subset B(x, \rho_{\mathrm{ext}})$, so the wall set $Z_{\delta_1} = \emptyset$ is empty, while $W(\delta_1) \supset B(x, \delta_1(x)/U) = B(x, 8r) \supset B(z, 2r)$ and $W_{10}(\delta_1) \Subset B(x, \rho_{\mathrm{ext}})$. Applying~\cite[Lemma~3.1 \& Remark~3.1]{LL23} on $B(x, R)$ with $\delta_1$ and $\rho_{\mathrm{ext}}$ produces $v_\pm \in LD_{\mathrm{loc}}(\Omega^\pm_x \cup W(\delta_1))$ such that $v_\pm = u$ on $\Omega^\pm_x \setminus B(x, 9 U r)$ and
\[
\int_{\Omega^\pm_x \cup W(\delta_1)} |e(v_\pm)|^2\,dw \le C_N \int_{B(x, R) \setminus K} |e(u)|^2\,dw \le C_N \omega_u(x, R) R^{N-1}.
\]

Replacing $F$ outside $B(z, r)$ by $\Omega^+ \cap B(0, r_2/2)$ so that $F$ has finite perimeter in $\R^N$, strict approximation of finite-perimeter sets~\cite[Theorem~13.8]{Mag12} yields smooth open sets $F_j \subset \R^N$ such that $\chi_{F_j} \to \chi_F$ in $L^1(\R^N)$ and $P(F_j; \R^N) \to P(F; \R^N)$ (hence $P(F_j; B(z, s)) \to P(F; B(z, s))$ whenever $P(F; \partial B(z, s)) = 0$). By Fatou's lemma and the coarea formula on $s \in (r, 2r)$, passing to a subsequence we may choose a radius $s \in (r, 2r)$ such that $\HH^{N-1}(K \cap \partial B(z, s)) = 0$, $P(F; \partial B(z, s)) = 0$, every smooth hypersurface $\partial F_j$ intersects $\partial B(z, s)$ transversely (whence $\HH^{N-1}(\partial F_j \cap \partial B(z, s)) = 0$), and $\int_{\partial B(z, s)} |\chi_{F_j} - \chi_{\Omega^+}|\,d\HH^{N-1} = \int_{\partial B(z, s)} |\chi_{F_j} - \chi_F|\,d\HH^{N-1} \to 0$ as $j \to \infty$. Define the closed mismatch set on $\partial B(z, s)$ by
\[
M_j := \overline{\big(\partial B(z, s) \setminus K\big) \cap (F_j \triangle \Omega^+)} \subset \partial B(z, s).
\]
Because $F_j$ is smooth and $\Omega^+ \cap (\partial B(z, s) \setminus K)$ is relatively clopen in $\partial B(z, s) \setminus K$, the relative boundary of $(\partial B(z, s) \setminus K) \cap (F_j \triangle \Omega^+)$ in $\partial B(z, s)$ is contained in $(K \cup \partial F_j) \cap \partial B(z, s)$, which is $\HH^{N-1}$-null; hence $\HH^{N-1}(M_j) = \int_{\partial B(z, s)} |\chi_{F_j} - \chi_{\Omega^+}|\,d\HH^{N-1} \to 0$. Set
\[
L_j := \big(K \setminus B(z, s)\big) \cup \big(\partial F_j \cap \overline{B(z, s)}\big) \cup M_j,
\]
and define $v_j$ on $\Omega \setminus L_j$ by setting $v_j := v_+$ on $\big((F_j \cap B(z, s)) \cup (\Omega^+ \cap B(x, \rho_{\mathrm{ext}}) \setminus \overline{B(z, s)})\big) \setminus L_j$, $v_j := v_-$ on $\big((B(z, s) \setminus \overline{F_j}) \cup (\Omega^- \cap B(x, \rho_{\mathrm{ext}}) \setminus \overline{B(z, s)})\big) \setminus L_j$, and $v_j := u$ on $\Omega \setminus (B(x, \rho_{\mathrm{ext}}) \cup K)$. Every point $y \in \partial B(z, s) \setminus L_j$ avoids $K \cup \partial F_j \cup M_j$ and thus lies in the same phase on both sides of $\partial B(z, s)$, so $v_j \in W^{1,2}_{\mathrm{loc}}(\Omega \setminus L_j; \R^N)$, and $v_j = u$ outside $B(x, \rho_{\mathrm{ext}})$ (as $v_\pm = u$ on $B(x, \rho_{\mathrm{ext}}) \setminus \overline{B(x, 9 U r)}$). Comparing $(u, K)$ with $(v_j, L_j)$ in $B(x, \rho_{\mathrm{ext}})$ via~\eqref{eq:almost-min} (canceling $K \setminus B(z, s)$) gives
\[
\HH^{N-1}(K \cap B(z, s)) \le P(F_j; B(z, s)) + \HH^{N-1}(M_j) + 2 C_0 C_N \omega_u(x, R) R^{N-1} + h(\rho_{\mathrm{ext}}) \rho_{\mathrm{ext}}^{N-1}.
\]
Letting $j \to \infty$ (using $P(F_j; B(z, s)) \to P(F; B(z, s))$ since $P(F; \partial B(z, s)) = 0$, and $\HH^{N-1}(M_j) \to 0$), using~\eqref{eq:perim-eq-K} and $P(\Omega^+; B(z, s) \setminus B(z, r)) = P(F; B(z, s) \setminus B(z, r))$, and substituting~\eqref{eq:omega-power} and $h(\rho_{\mathrm{ext}}) \le \eps_1 (\rho_{\mathrm{ext}}/\bar{r}_0)^\alpha$ yields~\eqref{eq:tamanini-am}.

Rescale $B(0, r_*)$ to $B_1$, rotating so that an optimal hyperplane $P$ for $\beta_K(0, r_*)$ is $\{x_N = 0\}$ with unit normal $e_N$ oriented toward $\Omega^+$ (so $\widetilde{\Omega}^+ := r_*^{-1}\Omega^+$ contains $D^+_{2\eps_1}(0, 1)$ and $\widetilde{\Omega}^- := r_*^{-1}\Omega^-$ contains $D^-_{2\eps_1}(0, 1)$), and set $\widetilde{K} := r_*^{-1} K$. The rescaled almost-minimality constant is
\[
\widetilde{\Lambda} := \Lambda r_*^\alpha = C_1(N, \C, \alpha) U^{N-1+\alpha} \eps_1 \bar{r}_0^{-\alpha} \left(\frac{\bar{r}_0}{16000 U}\right)^\alpha = C_2(N, \C, \alpha)\,\eps_1,
\]
independent of $\bar{r}_0$. In particular, for every ball $B(x, 2r) \subset B_1$, every interior sub-ball $B(y, s) \Subset B(x, 2r)$, and every measurable set $F$ with $F \triangle \widetilde{\Omega}^+ \subset B(y, s)$, choosing $s' > s$ with $B(y, s') \Subset B(x, 2r)$ (so $F \triangle \widetilde{\Omega}^+ \Subset B(y, s')$), applying~\eqref{eq:tamanini-am} on $B(y, s')$, adding the identical perimeter $P(\widetilde{\Omega}^+; B(x, 2r) \setminus B(y, s')) = P(F; B(x, 2r) \setminus B(y, s'))$, and letting $s' \downarrow s$ yields
\[
P(\widetilde{\Omega}^+; B(x, 2r)) \le P(F; B(x, 2r)) + \widetilde{\Lambda} s^{N-1+\alpha} \le P(F; B(x, 2r)) + \Lambda_r s^{N-1},
\]
where $\Lambda_r := \widetilde{\Lambda}(2r)^\alpha = 2^\alpha C_2 \eps_1 r^\alpha$ (equivalently $P(\widetilde{\Omega}^+; \overline{B(y, s)}) \le P(F; \overline{B(y, s)}) + \Lambda_r s^{N-1}$, accounting for any jump of $F$ on $\partial B(y, s)$). Thus $\widetilde{\Omega}^+$ satisfies the localized interior version of the isotropic ($\ell = 0$) $(\Lambda_r, 2r)$-minimality inequality~\cite[(1.1)]{GNR22} on $B(x, 2r)$. Moreover, picking $s \in (1/2, 3/4)$ with $P(\widetilde{\Omega}^+; \partial B_s) = 0$ and testing~\eqref{eq:tamanini-am} on $B_{7/8}$ against the flat-disk replacement $F := (\widetilde{\Omega}^+ \setminus B_s) \cup (B_s \cap \{x_N > 0\})$ (for which $F \triangle \widetilde{\Omega}^+ \Subset B_{7/8}$ and whose perimeter jump on $\partial B_s$ lies inside the equatorial collar $\{|x_N| \le 2\eps_1\}$ of area $\le C_N \eps_1$) yields $P(\widetilde{\Omega}^+; B_s) \le \omega_{N-1} s^{N-1} + C_N \eps_1 + \widetilde{\Lambda}$. Meanwhile, denoting by $\nu_{\widetilde{\Omega}^+}$ the measure-theoretic inner unit normal ($D\chi_{\widetilde{\Omega}^+} = \nu_{\widetilde{\Omega}^+} \HH^{N-1} \llcorner \partial^* \widetilde{\Omega}^+$, opposite to the outward normal $-\nu_{\widetilde{\Omega}^+}$ of~\cite{GNR22}, leaving cylinders and excess invariant), the divergence theorem on $\widetilde{\Omega}^+ \cap B_s$ (whose trace on $\partial B_s$ agrees with $\{x_N > 0\}$ outside $\{|x_N| \le 2\eps_1\}$) yields $\int_{\partial^* \widetilde{\Omega}^+ \cap B_s} \nu_{\widetilde{\Omega}^+} \cdot e_N\,d\HH^{N-1} \ge \omega_{N-1} s^{N-1} - C_N \eps_1$. Hence the spherical tilt-excess
\[
\mathbf{e}(\widetilde{\Omega}^+; x, r, \nu) := r^{1-N} \frac{1}{2} \int_{\partial^* \widetilde{\Omega}^+ \cap B(x, r)} |\nu_{\widetilde{\Omega}^+} - \nu|^2\,d\HH^{N-1}, \qquad \mathrm{Exc}(\widetilde{\Omega}^+, x, r) := \min_{\nu \in S^{N-1}} \mathbf{e}(\widetilde{\Omega}^+; x, r, \nu)
\]
satisfies $\mathbf{e}(\widetilde{\Omega}^+; 0, 1/2, e_N) \le C_3(N, \C, \alpha)\,\eps_1$, and therefore $\mathrm{Exc}(\widetilde{\Omega}^+, x, 1/4) \le 2^{N-1} C_3 \eps_1$ for every $x \in \widetilde{K} \cap B_{1/4}$.

We now deduce quantitative $C^{1,\alpha/2}$ graph regularity directly via the Tilt Lemma of Goldman--Novaga--Ruffini~\cite[Lemma~4.6 \& (4.14)]{GNR22} (cf.\ Tamanini~\cite{Tam82}). Although~\cite[(1.1)]{GNR22} is stated globally on $\R^N$, every competitor used in the proof of~\cite[Lemma~4.6]{GNR22} (for isotropic perimeter $\ell = 0$: density comparisons in~\cite[Proposition~3.1]{GNR22}, Lipschitz approximation~\cite[Proposition~4.4]{GNR22}, localized first-variation deformation~\cite[(4.5)]{GNR22}, and the reverse Poincar\'e/Caccioppoli inequality on interior cylinders as in~\cite[Lemma~24.9]{Mag12}, all evaluated via the localized total-perimeter inequality on $B(x, 2r)$ proved above) is an interior perturbation supported strictly inside $B(x, 2r)$ once we begin the auxiliary cylindrical approximation at a fixed dimensional fraction of $r$ (e.g., radius $r/(16\sqrt{2})$, so that all enlarged cylinders of relative radius up to $16$ stay strictly inside $B(x, r) \Subset B(x, 2r)$; the fixed dimensional contraction multiplies the initial cylindrical excess by a dimensional constant absorbed into $C_{\mathrm{gnr}}(N)$ and $C_{\theta_{\mathrm{t}}}(N, \theta_{\mathrm{t}})$ without affecting the $\theta_{\mathrm{t}}^2$ factor). Therefore, for every $\theta_{\mathrm{t}} \in (0, 1/4)$ small enough there exist $\eps_{\mathrm{it}}(\theta_{\mathrm{t}}, N) > 0$, $C_{\mathrm{gnr}}(N) \ge 1$ (independent of $\theta_{\mathrm{t}}$), and $C_{\theta_{\mathrm{t}}}(N, \theta_{\mathrm{t}}) \ge 1$ such that whenever $B(x, 2r) \subset B_1$ and $\mathrm{Exc}(\widetilde{\Omega}^+, x, r) + \Lambda_r \le \eps_{\mathrm{it}}$,
\[
\mathrm{Exc}(\widetilde{\Omega}^+, x, \theta_{\mathrm{t}} r) \le C_{\mathrm{gnr}} \theta_{\mathrm{t}}^2\,\mathrm{Exc}(\widetilde{\Omega}^+, x, r) + C_{\theta_{\mathrm{t}}} \Lambda_r.
\]
Fix $\theta_{\mathrm{t}} = \theta_{\mathrm{t}}(N, \alpha) \in (0, 1/4)$ so that $C_{\mathrm{gnr}} \theta_{\mathrm{t}}^2 \le \frac{1}{2}\theta_{\mathrm{t}}^\alpha$, and put $M_0 := \max(4^\alpha 2^{N-1} C_3,\, 2^{1+\alpha} C_{\theta_{\mathrm{t}}} \theta_{\mathrm{t}}^{-\alpha} C_2)$. Choosing $\eps_1 = \eps_1(N, \C, \alpha)$ small enough that $(M_0 + 2^\alpha C_2)\eps_1$ lies below $\eps_{\mathrm{it}}(\theta_{\mathrm{t}}, N)$ and the universal density threshold of~\cite[Proposition~3.1]{GNR22}, induction across $r_k := \theta_{\mathrm{t}}^k / 4$ ($k \ge 0$) yields $\mathrm{Exc}(\widetilde{\Omega}^+, x, r_k) \le M_0 \eps_1 r_k^\alpha$ for all $k \ge 0$ and $x \in \widetilde{K} \cap B_{1/4}$, and interpolation gives
\[
\mathrm{Exc}(\widetilde{\Omega}^+, x, r) \le C_4 \eps_1 r^\alpha \qquad \forall x \in \widetilde{K} \cap B_{1/4}, \quad \forall r \in (0, 1/4].
\]
Let $\nu(x, r) \in S^{N-1}$ attain $\mathrm{Exc}(\widetilde{\Omega}^+, x, r)$. By lower Ahlfors regularity~\eqref{eq:lower-ahlf}, for every $r \in (0, 1/4]$ and every comparable radius $s \in [r/2, r]$, $P(\widetilde{\Omega}^+; B(x, s)) \ge C_{\mathrm{Ahlf}}^{-1}(r/2)^{N-1}$, so averaging over $\partial^* \widetilde{\Omega}^+ \cap B(x, s)$ yields $|\nu(x, r) - \nu(x, s)| \le C_5 \sqrt{\eps_1}\, r^{\alpha/2}$. Summing over dyadic scales together with this comparable-radius bound gives a unique limit unit normal $\nu(x) := \lim_{r \to 0^+} \nu(x, r) \in S^{N-1}$ (along all real $r \downarrow 0$) at every $x \in \widetilde{K} \cap B_{1/4}$ with $|\nu(x) - \nu(x, r)| \le C_6 \sqrt{\eps_1}\, r^{\alpha/2}$ and $\mathbf{e}(\widetilde{\Omega}^+; x, r, \nu(x)) \le C_7 \eps_1 r^\alpha$. Comparing $\nu(x, 1/4)$ with $e_N$ on $B(x, 1/4) \subset B_{1/2}$ yields $|\nu(x) - e_N| \le C_8 \sqrt{\eps_1} \le 1/20$ (for small $\eps_1$). For any $x, y \in \widetilde{K} \cap B_{1/4}$, if $|x - y| \le 1/8$ (so $2|x - y| \le 1/4$), comparing $\nu(x, 2|x - y|)$ with $\nu(y, 2|x - y|)$ on $B(x, |x - y|)$ gives $|\nu(x) - \nu(y)| \le C_9 \sqrt{\eps_1}\, |x - y|^{\alpha/2}$, while if $|x - y| > 1/8$ the triangle inequality via $|\nu(\cdot) - e_N| \le C_8 \sqrt{\eps_1}$ gives the same bound after increasing $C_9$.

Now let $x, y \in \widetilde{K} \cap B_{1/40}$ be distinct and put $r := |y - x| < 1/20$ (so $5r < 1/4$). Then $y$ lies in the cylinder $C_{\nu(x)}(x, \frac{3}{2} r)$ and $C_{\nu(x)}(x, 3r) \subset B(x, 5r) \subset B_{1/2}$, where the cylindrical excess satisfies $\mathrm{Exc}_{\nu(x)}(\widetilde{\Omega}^+, x, 3r) \le (5/3)^{N-1}\mathbf{e}(\widetilde{\Omega}^+; x, 5r, \nu(x)) \le C_{10}\eps_1 r^\alpha$. We claim that for $\eps_1 = \eps_1(N, \C, \alpha)$ sufficiently small, $|(y - x)\cdot\nu(x)| \le \frac{3}{20}|y - x|$ (cf.~\cite[Proposition~4.2]{GNR22} with $\delta = 1/10$ and radius $\frac{3}{2}r$). Indeed, by translation, rotation ($\nu(x) = e_N$), and rescaling by $r^{-1}$, if no such threshold $\eps_1$ existed, there would be sets of finite perimeter $E_k$ in $C_{e_N}(0, 3)$ satisfying the uniform two-phase volume density bounds $|E_k \cap B(z, \rho)|, |B(z, \rho) \setminus E_k| \ge c_{\mathrm{vol}}(N)\rho^N$ for every $z \in \spt(\|D\chi_{E_k}\|) \cap C_{e_N}(0, 3)$ and $B(z, \rho) \subset C_{e_N}(0, 3)$ together with uniform upper perimeter bounds~\eqref{eq:lower-ahlf}, such that $0 \in \spt(\|D\chi_{E_k}\|)$, $\mathrm{Exc}_{e_N}(E_k, 0, 3) \to 0$, and yet there exist $y_k \in \spt(\|D\chi_{E_k}\|) \cap C_{e_N}(0, 3/2)$ with $|(y_k)_N| > \frac{3}{20}$. By $BV$ compactness~\cite[Theorem~12.26]{Mag12}, along a subsequence $\chi_{E_k} \to \chi_{E_\infty}$ in $L^1(C_{e_N}(0, 3))$ and $y_k \to y_\infty \in \overline{C_{e_N}(0, 3/2)}$ with $|(y_\infty)_N| \ge \frac{3}{20}$. Lower semicontinuity of $\int (1 - \nu_{E_k}\cdot e_N)\,d\|D\chi_{E_k}\|$ (since $\mathrm{Exc}_{e_N}(E_k, 0, 3) \to 0$) forces $D\chi_{E_\infty} = e_N \|D\chi_{E_\infty}\|$ on $C_{e_N}(0, 3)$, so $\chi_{E_\infty}$ depends only on $x_N$ and is non-decreasing in $x_N$; since $0 \in \spt(\|D\chi_{E_k}\|)$ has uniform two-phase density $c_{\mathrm{vol}}(N)$ on every ball $B_\rho$, $E_\infty$ cannot be constant and its sole jump hyperplane must be $\{x_N = 0\}$, i.e., $E_\infty = \{x_N > 0\} \cap C_{e_N}(0, 3)$ a.e. However, $B(y_\infty, 1/20) \Subset C_{e_N}(0, 3) \setminus \{x_N = 0\}$ lies strictly inside one phase of $E_\infty$, contradicting the uniform two-phase volume density $c_{\mathrm{vol}}(N)$ on $B(y_k, 1/40) \subset B(y_\infty, 1/20)$ for large $k$. Thus $|(y - x)\cdot \nu(x)| \le \frac{3}{20}|y - x|$. Combined with $|\nu(x) - e_N| \le 1/20$, this gives $|y_N - x_N| \le \frac{1}{5}|y - x|$, whence $|y_N - x_N| < \frac{1}{4}|y' - x'|$ for all $x, y \in \widetilde{K} \cap B_{1/40}$. Since $D_{1/64} \times (-1/64, 1/64) \subset B_{1/40}$ and $\widetilde{K}$ separates $D^+_{2\eps_1}(0, 1)$ from $D^-_{2\eps_1}(0, 1)$ in $B_1$ (with $2\eps_1 < 1/128$), every vertical segment $\{x'\} \times (-1/64, 1/64)$ ($x' \in D_{1/64}$) meets $\widetilde{K} \cap B_{1/40}$ exactly once. Thus $\widetilde{K} \cap (D_{1/64} \times (-1/64, 1/64)) = \operatorname{graph}(g)$ for a unique $\frac{1}{4}$-Lipschitz function $g : D_{1/64} \to (-2\eps_1, 2\eps_1)$ with $g(0) = 0$ and $\widetilde{\Omega}^+ \cap B_{1/64} = \{x_N > g(x')\} \cap B_{1/64}$. By Rademacher's theorem and Lebesgue differentiation of $\nu_{\widetilde{\Omega}^+}$ on $\partial^* \widetilde{\Omega}^+$ (using $\mathbf{e}(\widetilde{\Omega}^+; x, r, \nu(x)) \to 0$), we have $\nabla g(x') = -\nu'(x', g(x'))/\nu_N(x', g(x'))$ for $\LL^{N-1}$-a.e.\ $x' \in D_{1/64}$. Since the right-hand side lies in $C^{0,\alpha/2}(D_{1/64})$ (with $\nu_N \ge 19/20$ and $|\nu'|/\nu_N < 1/4$), it follows that $g \in C^{1,\alpha/2}(D_{1/64})$ everywhere. Rescaling back to $B(0, r_*)$, we conclude that $K \cap B(0, c)$ is a $C^{1,\alpha/2}$ graph over $P$ with uniform radius $c = c(N, \C, \alpha) := r_*/64 = \theta / (1024000 U)$. This proves~(1).

\medskip\noindent\textbf{Step 3: Point-local upgrade to $C^{1,1/2}$ for Griffith minimizers ($h \equiv 0$).}
Suppose $h \equiv 0$. By Step~2 (for the given $\alpha \in (0, 1)$), $K \cap B(0, c)$ is an embedded $C^{1,\gamma}$ hypersurface with $\gamma := \alpha/2 \in (0, 1/2)$. Because being a $C^{1,1/2}$ embedded hypersurface is a local property on the open ball $B(0, c)$, it suffices to fix an arbitrary point $x_* \in K \cap B(0, c)$ and show that $K$ is a $C^{1,1/2}$ graph in some neighborhood of $x_*$. Translating $x_*$ to $0$ and rotating so that the tangent hyperplane to $K$ at $x_*$ is $\{x_N = 0\}$ (replacing $\C$ by the rotated constant elasticity tensor and orienting $e_N$ into $\Omega^+$), there exists a small radius $\rho_* > 0$ (depending on $x_*$ and $K$) such that $B(0, 100 U \rho_*) \Subset B(0, r_*)$ (in the original coordinates, i.e., $B(x_*, 100 U \rho_*) \Subset B(0, r_*)$), $K \cap B_{\rho_*} = \operatorname{graph}(g_*) \cap B_{\rho_*}$ for $g_* \in C^{1,\gamma}(D_{\rho_*})$ with $g_*(0) = 0$, $\nabla g_*(0) = 0$, and $\|\nabla g_*\|_{L^\infty(D_{\rho_*})} \le 1/4$, and $\Omega^+ \cap B_{\rho_*} = \{x_N > g_*(x')\} \cap B_{\rho_*}$.

First we show $\nabla u \in L^\infty$ up to $K$ on both sides near $0$ (adapting the 2D zero-gauge upgrade of~\cite{FLS25reg} to all $N \ge 2$). Because $\int_{B_{\rho_*}\setminus K} |e(u)|^2\,dx < \infty$ and $\{x_N > g_*(x')\} \cap B_{\rho_*}$ (resp.\ $\{x_N < g_*(x')\} \cap B_{\rho_*}$) is a Lipschitz domain, Korn's inequality implies $u \in H^1$ up to $K$ on each side. Straightening $K$ locally via the $C^{1,\gamma}$ diffeomorphism $\Phi(y', y_N) := (y', y_N + g_*(y'))$ (with $D\Phi(0) = \id$) transforms the local equilibrium system $\divg(\C e(u)) = 0$ with traction-free condition $\C e(u)\nu = 0$ on $K$ into a divergence-form system $\divg(\widetilde{\C}(y)\nabla \tilde{u}) = 0$ on a flat half-ball $B^+_\rho$ ($\rho \in (0, \rho_*/2]$) with $\tilde{u} \in H^1(B^+_\rho; \R^N)$, $C^{0,\gamma}$ coefficients $\widetilde{\C}(y)$ satisfying $\widetilde{\C}(0) = \C$, and homogeneous conormal boundary condition $\widetilde{\C}(y)\nabla\tilde{u}\cdot e_N = 0$ on $\{y_N = 0\}$.

We record the constant-coefficient half-ball Campanato decay for the full gradient for any constant fourth-order tensor $\widetilde{\C}_0$ sufficiently close to $\C$ (specifically, all frozen tensors $\widetilde{\C}_0 = \widetilde{\C}(y_0)$ for $y_0 \in B_\rho \cap \{y_N = 0\}$ with $\rho$ small, which need not retain minor symmetry but satisfy two open conditions near $\widetilde{\C}(0) = \C$: uniform mixed-boundary coercivity $\int_{B^+_R(y_0)} \widetilde{\C}_0 \nabla\psi : \nabla\psi \ge c_0' \int_{B^+_R(y_0)} |\nabla\psi|^2$ for all $\psi \in H^1(B^+_R(y_0); \R^N)$ vanishing on the curved spherical cap $(\partial B_R(y_0))^+$, and invertibility of the normal block $(\widetilde{A}_0)_{ij} := (\widetilde{\C}_0)_{iNjN}$). If $v \in H^1(B^+_R(y_0); \R^N)$ ($y_0 \in \{y_N = 0\}$) solves $\divg(\widetilde{\C}_0 \nabla v) = 0$ in $B^+_R(y_0)$ with $\widetilde{\C}_0 \nabla v \cdot e_N = 0$ on $B_R(y_0) \cap \{y_N = 0\}$, set $M := (\nabla v)_{B^+_R(y_0)}$ and $v_0(y) := v(y) - M y$. Then $v_0$ solves $\divg(\widetilde{\C}_0 \nabla v_0) = 0$ with \emph{constant} boundary traction $\tau_0 := -\widetilde{\C}_0 M \cdot e_N$ on $\{y_N = 0\}$. Fixing a cutoff $\eta \in C_c^\infty(B_{3R/4}(y_0))$ with $\eta \equiv 1$ on $B_{R/2}(y_0)$ and $|\nabla \eta| \le 8/R$, for every tangential direction $1 \le j \le N - 1$ and shift $|h| < R/8$, testing the weak formulation for $v_0$ with $\psi = D^{-h}_j(\eta^2 D^h_j v_0)$ annihilates the constant traction ($\int_{\{y_N=0\}} \tau_0 \cdot D^{-h}_j(\eta^2 D^h_j v_0) = 0$), and mixed-boundary coercivity on $B^+_R(y_0)$ gives
\[
\int_{B^+_R(y_0)} |\nabla(\eta D^h_j v_0)|^2\,dy \le C R^{-2} \int_{B^+_R(y_0)} |\nabla v_0|^2\,dy.
\]
Recovering $\partial_{NN} v_0$ via the invertible normal block $\widetilde{A}_0$, iterating $k = \lfloor N/2 \rfloor + 2$ times on concentric half-balls, and applying Sobolev embedding yields
\[
\|\nabla^2 v\|_{L^\infty(B^+_{R/2}(y_0))}^2 \le C R^{-(N+2)} \int_{B^+_R(y_0)} |\nabla v - (\nabla v)_{B^+_R(y_0)}|^2\,dy.
\]
Integrating over $B^+_r(y_0)$ ($0 < r \le R/2$) yields both
\begin{align*}
\int_{B^+_r(y_0)} |\nabla v - (\nabla v)_{B^+_r(y_0)}|^2\,dy &\le C \left(\frac{r}{R}\right)^{N+2} \int_{B^+_R(y_0)} |\nabla v - (\nabla v)_{B^+_R(y_0)}|^2\,dy, \\
\int_{B^+_r(y_0)} |\nabla v|^2\,dy &\le C \left(\frac{r}{R}\right)^N \int_{B^+_R(y_0)} |\nabla v|^2\,dy.
\end{align*}
Now freeze coefficients at any $y_0 \in B_{\rho/2} \cap \{y_N = 0\}$ on $B^+_R(y_0)$: let $v \in H^1(B^+_R(y_0); \R^N)$ solve the constant-coefficient problem $\divg(\widetilde{\C}(y_0)\nabla v) = 0$ with $v = \tilde{u}$ on $(\partial B_R(y_0))^+$ and conormal condition $\widetilde{\C}(y_0)\nabla v\cdot e_N = 0$ on $\{y_N = 0\}$. Then $w := \tilde{u} - v$ vanishes on $(\partial B_R(y_0))^+$ and satisfies $\int_{B^+_R(y_0)} \widetilde{\C}(y_0)\nabla w : \nabla w = \int_{B^+_R(y_0)} (\widetilde{\C}(y_0) - \widetilde{\C}(y))\nabla \tilde{u} : \nabla w$. Applying mixed-boundary coercivity of $\widetilde{\C}(y_0)$ and $[\widetilde{\C}]_{C^{0,\gamma}} < \infty$ yields $\int_{B^+_R(y_0)} |\nabla w|^2 \le C R^{2\gamma} \int_{B^+_R(y_0)} |\nabla \tilde{u}|^2$. Combining with the constant-coefficient energy decay above and Giaquinta's Iteration Lemma~\cite[Ch.~III, Lemma~2.1]{Gia83} gives Morrey growth $\int_{B^+_R(y_0)} |\nabla \tilde{u}|^2 \le C R^{N - \gamma}$; substituting this into the frozen mean-oscillation inequality gives
\begin{multline*}
\int_{B^+_r(y_0)} |\nabla \tilde{u} - (\nabla \tilde{u})_{B^+_r(y_0)}|^2\,dy \\
\le C \left(\frac{r}{R}\right)^{N+2} \int_{B^+_R(y_0)} |\nabla \tilde{u} - (\nabla \tilde{u})_{B^+_R(y_0)}|^2\,dy + C R^{N + \gamma}.
\end{multline*}
A second application of~\cite[Ch.~III, Lemma~2.1 \& Theorem~1.2]{Gia83} (combined with standard interior Schauder estimates away from $\{y_N = 0\}$) yields $\nabla \tilde{u} \in C^{0,\gamma/2}_{\mathrm{loc}}(B^+_{\rho/2} \cup (B_{\rho/2} \cap \{y_N = 0\}))$, and symmetrically on the lower side. Hence $\nabla u$ is bounded up to $K$ on both sides in a ball $B_{\rho_1}$ ($\rho_1 \in (0, \rho/4]$), giving $\omega_u(x, R) \le C_* R$ for all $x \in K \cap B_{\rho_1/2}$ and $R \in (0, \rho_1/2]$ (with a possibly solution-dependent constant $C_* < \infty$).

Repeating the smooth phase comparison of Step~2 on every ball $B(z, r) \subset B_{\rho_1/(200 U)}$ (so that $B(x, 48 U r) \Subset B_{\rho_1/2}$ remains inside the $\nabla u \in L^\infty$ patch, and $h \equiv 0$) yields~\eqref{eq:tamanini-am} with $\alpha = 1$ and constant $\Lambda_1 := 2 C_0 C_N (48 U)^N C_*$ on $B_{\rho_1/(200 U)}$. Put $r_2' := \rho_1 / (800 U)$. For every disk $D(x', r) \Subset D_{r_2'}$, set $A(p) := \sqrt{1 + |p|^2}$, $p_* := \fint_{D(x', r)} \nabla g_*$, and let $h_0 \in C^{1,\gamma}(\overline{D(x', r)}) \cap C^\infty(D(x', r))$ solve the constant-coefficient elliptic PDE $\divg(D^2 A(p_*) \nabla h_0) = 0$ in $D(x', r)$ with $h_0 = g_*$ on $\partial D(x', r)$. Rescaling $D(x', r)$ to $D_1$ and applying $C^{1,\gamma}$ boundary Schauder estimates~\cite[Theorem~8.34]{GT01} (see also~\cite[Theorem~5.19]{GM12}) gives $\|\nabla h_0 - p_*\|_{L^\infty(D(x', r))} \le C r^\gamma$ and $\|h_0 - g_*\|_{L^\infty(D(x', r))} \le C r^{1+\gamma} \le r/4$ for small $r$. Extending $h_0 := g_*$ outside $D(x', r)$ and replacing $\Omega^+$ inside $B((x', g_*(x')), 3r) \subset B_{\rho_1/(200 U)}$ by the epigraph $F := \{y_N > h_0(y')\}$ (so $F \triangle \Omega^+ \Subset B((x', g_*(x')), 3r)$ because $|g_*(y') - g_*(x')| \le r/4$ and $|h_0(y') - g_*(y')| \le r/4$ on $D(x', r)$), \eqref{eq:tamanini-am} with $\alpha = 1$ gives
\[
\int_{D(x', r)} \big(A(\nabla g_*) - A(\nabla h_0)\big)\,dy' \le \Lambda_1 (3r)^N.
\]
Expanding $A$ to second order around $p_*$---using the identities $\int_{D(x', r)} DA(p_*)\cdot \nabla(g_* - h_0)\,dy' = 0$ and $\int_{D(x', r)} D^2 A(p_*)(\nabla h_0 - p_*, \nabla(g_* - h_0))\,dy' = 0$, uniform ellipticity of $D^2 A(p_*)$, $|D^3 A| \le C$, and the frozen-coefficient energy minimality $\int_{D(x', r)} |\nabla h_0 - p_*|^2\,dy' \le C \int_{D(x', r)} |\nabla g_* - p_*|^2\,dy'$ to bound the cubic remainder---yields
\[
c_1 \int_{D(x', r)} |\nabla g_* - \nabla h_0|^2\,dy' \le C r^\gamma \int_{D(x', r)} |\nabla g_* - p_*|^2\,dy' + C \Lambda_1 r^N.
\]
Combining with the constant-coefficient Campanato decay
\[
\int_{D(x', \rho)} |\nabla h_0 - (\nabla h_0)_\rho|^2\,dy' \le C_0 \left(\frac{\rho}{r}\right)^{N+1} \int_{D(x', r)} |\nabla h_0 - (\nabla h_0)_r|^2\,dy'
\]
gives, for all $0 < \rho \le r$,
\[
\int_{D(x', \rho)} |\nabla g_* - (\nabla g_*)_\rho|^2\,dy' \le C_2\left[\left(\frac{\rho}{r}\right)^{N+1} + r^\gamma\right] \int_{D(x', r)} |\nabla g_* - (\nabla g_*)_r|^2\,dy' + C_2 \Lambda_1 r^N.
\]
Since $N < N + 1$, Giaquinta's Iteration Lemma~\cite[Ch.~III, Lemma~2.1]{Gia83} and Campanato's characterization~\cite[Ch.~III, Theorem~1.2]{Gia83} yield $\nabla g_* \in C^{0, 1/2}$ near $0$, i.e., $K$ is a $C^{1, 1/2}$ embedded hypersurface in a neighborhood of $x_*$. Since $x_* \in K \cap B(0, c)$ was arbitrary, $K \cap B(0, c)$ is an embedded $C^{1, 1/2}$ hypersurface. This proves~(2).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:partial-reg}]
We verify that~\eqref{eq:main-hyp} (with $h \equiv 0$) holds at $\HH^{N-1}$-a.e.\ $x_0 \in K$ for sufficiently small $r_0 > 0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{$\beta_K(x_0, r) \to 0$:} Since $\HH^{N-1}(K \setminus J_u) = 0$ and $J_u$ is countably $\HH^{N-1}$-rectifiable~\cite[Theorem~6.2]{DM13}, at $\HH^{N-1}$-a.e.\ $x_0 \in K$ the set $K$ admits an approximate tangent hyperplane $H_{x_0} = x_0 + \nu_{x_0}^\perp$, so $\HH^{N-1}(K \cap B(x_0, r) \cap \{|(x - x_0)\cdot\nu_{x_0}| > \eps r\}) = o(r^{N-1})$ for every $\eps > 0$. By lower Ahlfors regularity~\eqref{eq:lower-ahlf} (exactly as in Step~2 of Proposition~\ref{prop:hole-filling}), $\lim_{r \to 0^+} \beta_K(x_0, r) = 0$, and the optimal unit normals satisfy $\nu(x_0, r) \to \pm \nu_{x_0}$ (so after consistent orientation, the rescaled caps $D^\pm_{\beta_K(x_0, r)}(0, 1)$ converge in $L^1(B_1)$ to $B^\pm(0, 1) := \{y \in B_1 : \pm y \cdot \nu_{x_0} > 0\}$).
\item \emph{$\omega_u(x_0, r) \to 0$:} Since $\LL^N(K) = 0$, the finite Radon measure $|e(u)|^2 \LL^N \llcorner (\Omega \setminus K)$ is mutually singular with $\HH^{N-1} \llcorner K$, so Besicovitch differentiation~\cite[Theorem~2.22]{AFP00} gives $\lim_{r \to 0^+} \omega_u(x_0, r) = 0$ for $\HH^{N-1}$-a.e.\ $x_0 \in K$.
\item \emph{$J_u(x_0, r) \to +\infty$:} By~\cite[Theorem~6.2]{DM13}, at $\HH^{N-1}$-a.e.\ $x_0 \in J_u$, $u$ admits distinct one-sided approximate limits $u^+(x_0) \ne u^-(x_0)$ such that $\hat{u}_r(y) := u(x_0 + r y) \to u^\pm(x_0)$ in measure on $B^\pm(0, 1)$. Setting $\hat{a}^\pm_r(y) := a^\pm_{x_0, r}(x_0 + r y)$, Korn--Poincar\'e on $D^\pm_{\beta_r}(0, 1)$ yields
\[
\|\hat{u}_r - \hat{a}^\pm_r\|_{L^2(D^\pm_{\beta_r}(0, 1))}^2 \le C_N \int_{D^\pm_{\beta_r}(0, 1)} |e(\hat{u}_r)|^2\,dy \le C_N r\,\omega_u(x_0, r) \longrightarrow 0.
\]
Since $D^\pm_{\beta_r}(0, 1) \to B^\pm(0, 1)$ in $L^1(B_1)$, we obtain $\hat{a}^\pm_r \to u^\pm(x_0)$ in measure on $B^\pm(0, 1)$. Because $\hat{a}^\pm_r$ are affine maps, convergence in measure on $B^\pm(0, 1)$ implies uniform convergence $\hat{a}^\pm_r \to u^\pm(x_0)$ on $\overline{B_1}$ (by Lemma~\ref{lem:affine-norm} on the sublevel sets $\{|\hat{a}^\pm_r - u^\pm(x_0)| \le \delta\}$). Therefore
\[
J_u(x_0, r) = r^{-1/2} \inf_{z \in r^{-1}(K - x_0) \cap B_1} |\hat{a}^+_r(z) - \hat{a}^-_r(z)| = \big(|u^+(x_0) - u^-(x_0)| + o(1)\big) r^{-1/2} \longrightarrow +\infty.
\]
\end{enumerate}
Hence~\eqref{eq:main-hyp} holds (for $\alpha = 1/2$) at $\HH^{N-1}$-a.e.\ $x_0 \in K$ for sufficiently small $r_0 > 0$, and Theorem~\ref{thm:main}(2) implies that $K$ is locally a $C^{1,1/2}$ embedded hypersurface near every such $x_0$. Letting $K_{\mathrm{reg}} \subset K$ be the relatively open subset of points near which $K$ is a $C^{1,1/2}$ embedded hypersurface, $K_{\mathrm{sing}} := K \setminus K_{\mathrm{reg}}$ is relatively closed in $K$ and satisfies $\HH^{N-1}(K_{\mathrm{sing}}) = 0$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}